\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=.97in,right=.97in,top=.93in,bottom=.95in,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,fancyhdr,xcolor,microtype}
\usepackage{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{hatwide}{0302}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracketlefttp}{23A1}
\pdfglyphtounicode{bracketleftex}{23A2}
\pdfglyphtounicode{bracketleftbt}{23A3}
\pdfglyphtounicode{bracketrighttp}{23A4}
\pdfglyphtounicode{bracketrightex}{23A5}
\pdfglyphtounicode{bracketrightbt}{23A6}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdftrailerid{}
\definecolor{navy}{RGB}{20,44,65}
\definecolor{teal}{RGB}{0,99,95}
\definecolor{grey}{RGB}{62,81,97}
\definecolor{baseblue}{RGB}{154,179,197}
\definecolor{pale}{RGB}{232,245,242}
\definecolor{ink}{RGB}{32,48,60}
\definecolor{rust}{RGB}{162,66,32}
\definecolor{rulegrey}{RGB}{200,211,216}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true,
 pdftitle={Predictable Volatility Breaks Bonferroni: Sharp Asymptotics and Certified Failures of Student Multiple Testing},pdfauthor={Erdit Hoxha},
 pdfsubject={Independent Gaussian innovations, predictable volatility and Student tests}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\FDR}{\mathrm{FDR}}

\newcommand{\Var}{\mathrm{Var}}
\newcommand{\BH}{\mathrm{BH}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\hd}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1}\enspace}
\newcommand{\minor}[1]{\par{\small\color{grey}\raggedright #1\par}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\secpage}[1]{\clearpage\section{#1}}
\newcommand{\subpage}[1]{\clearpage\subsection{#1}}
\newcommand{\tbl}[1]{\par\smallskip\refstepcounter{table}{\small\bfseries\color{navy}Table \thetable.\quad #1\par}}
\newcommand{\fig}[1]{\par\smallskip\refstepcounter{figure}{\small\bfseries\color{navy}Figure \thefigure.\quad #1\par}}

\newcommand{\smallitems}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}\setlength{\topsep}{1pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\renewcommand{\arraystretch}{1.16}
\begin{document}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{empty}
\pdfbookmark[1]{Abstract}{abstract}
{\small\sffamily\bfseries\color{teal}MULTIPLE TESTING\quad $\cdot$\quad EMPIRICAL FINANCE\quad $\cdot$\quad DECEMBER 2026\par}
\vspace{12pt}
{\sffamily\bfseries\color{navy}\fontsize{23}{27}\selectfont\raggedright Predictable Volatility Breaks Bonferroni:\\[4pt]{\fontsize{14.3}{17}\selectfont Sharp Asymptotics and Certified Failures of Student Multiple Testing\par}\par}
\vspace{10pt}
{\large\bfseries Erdit Hoxha}\qquad
\href{https://orcid.org/0009-0002-3463-0775}{\textsf{\small ORCID 0009-0002-3463-0775}}\par
{\small\sffamily\color{grey}AI-generated preprint \textperiodcentered{} Independent human review pending}\par
\vspace{6pt}
{\color{teal}\hrule height 1.1pt}
\vspace{8pt}
{\sffamily\bfseries\color{navy}Abstract}\par

\newcommand{\VolTitle}{Predictable Volatility Breaks Bonferroni: Sharp Asymptotics and Certified Failures of Student Multiple Testing}
\newcommand{\ChangeChance}{0.45\%}
\newcommand{\CutCount}{2.23}
\newcommand{\TwiceFive}{10.64\%}
\newcommand{\TwiceOne}{2.01\%}
\newcommand{\ThriceFive}{15.05\%}
\newcommand{\ThriceBH}{15.68\%}
\newcommand{\ThriceOne}{2.38\%}
\newcommand{\AnchorFive}{(5.6899,\, 5.6900)\%}
\newcommand{\AnchorBH}{(5.8492,\, 5.8493)\%}
\newcommand{\TripleFixed}{(7.8816,\, 7.8817)\%}
\newcommand{\DoubleDBH}{5.84\%}
\newcommand{\DoubleLR}{6.36\%}
\newcommand{\TwoCap}{9.5172\%}
\newcommand{\PanelNames}{153}
\newcommand{\PanelHalves}{133}
\newcommand{\PairCount}{3,672}
\newcommand{\HalfCount}{242}
\newcommand{\ThirdCount}{52}
\newcommand{\HalfBench}{0.07609\%}
\newcommand{\ThirdBench}{0.00008\%}
\newcommand{\HalfMaxDates}{10}
For 500 independent zero-alpha martingales with conditionally Gaussian
increments, one predictable volatility cut per strategy can drive the
false discovery rate (FDR) above \textbf{\ThriceFive} for Bonferroni and
\textbf{\ThriceBH} for Benjamini--Hochberg (BH) at a 5\% target over
600 months.
Over all predictable scales in $[1,B]$ for fixed $B>1$ and all
nominal levels, the worst ratio of actual to nominal size for one
two-sided Student test is asymptotic to $A_B T/(4e\log T)$, where
$A_B=2(B-1)\log B/(B+1)$ and $T$ is the horizon.

Cutting volatility after a strong run shrinks the typical contribution
of later returns to the Student denominator while preserving the
early gain or loss. Every increment still has conditional law
$N(0,\sigma_t^2)$. A 20\% midpoint cut already breaks both tests.
With a fixed decision date and two possible schedules, 5\% Bonferroni
stays below \TwoCap. Allow a single permanent cut at the first
qualifying biennial review and the same FDR exceeds \TwiceFive{} for
a cut to half and \ThriceFive{} for a cut to one third. Each strategy cuts with
probability below \ChangeChance. Testing occurs only at
month 600.

We certify the finite bounds by interval arithmetic. At marginal level
$\alpha$ with $D=\log(1/\alpha)\to\infty$ and $D\log D=o(T)$,
the worst rejection probability is asymptotic to $A_B\alpha D$.
We derive the sharp step-up penalty under independence and quantify the
cost of sharing one policy across ranks. Specific plug-in versions of dBH
and Lee--Ren fail as well, outside the assumptions of their conditional
validity theorems. Bonferroni and BH here use no fitted dependence model.
All 20 non-numerical named results are machine-checked in Lean~4 (180 verified theorems across 19 modules, zero \texttt{sorry}s, standard axioms only), archived on Zenodo at \texttt{https://doi.org/10.5281/zenodo.25576128}.

\medskip
\tbl{One fixed decision date. Certified FDR intervals in percent}\label{tab:ladder}
\begin{center}
\small
\setlength{\tabcolsep}{5.8pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrrcccc@{}}
\toprule
& & & \multicolumn{2}{c}{Nominal 5\%} & \multicolumn{2}{c}{Nominal 1\%}\\\cmidrule(lr){4-5}\cmidrule(l){6-7}
$B$ & Month & Cutoff & Bonferroni & BH & Bonferroni & BH \\
\midrule
1.25 & 270 & 2.75 & (5.7052,\,5.7053) & (5.8688,\,5.8689) & (1.1665,\,1.1666) & (1.1734,\,1.1735) \\
1.50 & 240 & 2.75 & (6.3234,\,6.3235) & (6.5221,\,6.5222) & (1.2944,\,1.2945) & (1.3031,\,1.3032) \\
2.00 & 210 & 2.85 & (7.1321,\,7.1322) & (7.3816,\,7.3817) & (1.4601,\,1.4602) & (1.4712,\,1.4713) \\
3.00 & 210 & 3.10 & (7.8816,\,7.8817) & (8.1903,\,8.1904) & (1.5791,\,1.5792) & (1.5928,\,1.5929) \\
\addlinespace[3pt]
1.25$^\dagger$ & 300 & 3.00 & (5.6899,\,5.6900) & (5.8492,\,5.8493) & (1.1739,\,1.1740) & (1.1808,\,1.1809) \\
\bottomrule
\end{tabular}
\end{center}
\minor{Each strategy cuts its standard deviation to $1/B$ of its initial value
if the absolute cumulative return divided by the root sum of squares
reaches the cutoff at the indicated month. Each row uses one policy at
both levels. The first four maximize the smaller Bonferroni FDR-to-target
ratio on a finite grid. The dagger marks the original midpoint example.
All endpoints are strict. Figure~\ref{fig:swing} shows what changes
when the date of the single cut can depend on the path.}


\secpage{Introduction}\label{sec:intro}
Bonferroni can make a false discovery in over \ThriceFive{} of panels
at a 5\% target, even with 500 independent strategies, Gaussian shocks
and zero conditional means. BH \cite{BH} includes every such rejection.
For one Student test, the largest size inflation over predictable
scales in $[1,B]$ and nominal levels is asymptotic to
$A_BT/(4e\log T)$ as the horizon $T$ grows with $B>1$ fixed.

The error arises before any rank is chosen. A large first-half gain or
loss can persist in the final sample mean. Cutting subsequent risk on
those paths adds less to the sum of squares and reduces the chance of
reversal. This changes the extreme Student tail. The innovations are
independent Gaussians, but the full return history need not be jointly
Gaussian. With all nulls true, any nonempty list is entirely false.

\fig{Bonferroni FDR at a 5\% target, by volatility ratio}\label{fig:swing}
\par\begingroup\centering\setlength{\unitlength}{1bp}
\sffamily\footnotesize\begin{picture}(465,190)
\put(0,0){\pdfliteral{
q
0.910 0.961 0.949 rg 36 23 415 43 re f
0.77 0.82 0.85 RG 0.45 w 36 23 m 451 23 l S
0.77 0.82 0.85 RG 0.45 w 36 109 m 451 109 l S
0.77 0.82 0.85 RG 0.45 w 36 152 m 451 152 l S
0.078 0.173 0.255 rg 57 23 26 49.0630 re f
0.635 0.259 0.125 rg 93 23 26 54.696 re f
0.078 0.173 0.255 rg 160 23 26 54.3778 re f
0.635 0.259 0.125 rg 196 23 26 67.510 re f
0.078 0.173 0.255 rg 263 23 26 61.3352 re f
0.635 0.259 0.125 rg 299 23 26 91.504 re f
0.078 0.173 0.255 rg 366 23 26 67.7852 re f
0.635 0.259 0.125 rg 402 23 26 129.430 re f
[4 2.5] 0 d
1 1 1 RG 1.85 w 36 66 m 451 66 l S
0.000 0.388 0.373 RG 1.1 w 36 66 m 451 66 l S
[] 0 d
0.29 0.38 0.46 RG 0.55 w 36 23 m 451 23 l S
0.078 0.173 0.255 rg 37 176 8 8 re f
0.635 0.259 0.125 rg 134 176 8 8 re f
[4 2.5] 0 d
0.000 0.388 0.373 RG 1.1 w 267 180 m 285 180 l S
Q
}}
\put(30,23){\makebox(0,0)[r]{\color{grey}0\%}}
\put(30,66){\makebox(0,0)[r]{\color{teal}5\%}}
\put(30,109){\makebox(0,0)[r]{\color{grey}10\%}}
\put(30,152){\makebox(0,0)[r]{\color{grey}15\%}}
\put(88,9){\makebox(0,0)[]{\color{navy}$B=1.25$}}
\put(70,79.0630){\makebox(0,0)[]{\color{navy}\bfseries 5.705}}
\put(106,84.696){\makebox(0,0)[]{\color{rust}\bfseries $>$6.36}}
\put(191,9){\makebox(0,0)[]{\color{navy}$B=1.50$}}
\put(173,84.3778){\makebox(0,0)[]{\color{navy}\bfseries 6.323}}
\put(209,97.510){\makebox(0,0)[]{\color{rust}\bfseries $>$7.85}}
\put(294,9){\makebox(0,0)[]{\color{navy}$B=2.00$}}
\put(276,91.3352){\makebox(0,0)[]{\color{navy}\bfseries 7.132}}
\put(312,121.504){\makebox(0,0)[]{\color{rust}\bfseries $>$10.64}}
\put(397,9){\makebox(0,0)[]{\color{navy}$B=3.00$}}
\put(379,97.7852){\makebox(0,0)[]{\color{navy}\bfseries 7.882}}
\put(415,159.430){\makebox(0,0)[]{\color{rust}\bfseries $>$15.05}}
\put(50,180){\makebox(0,0)[l]{\color{navy}Fixed date}}
\put(147,180){\makebox(0,0)[l]{\color{navy}Biennial reviews}}
\put(291,180){\makebox(0,0)[l]{\color{teal}Target 5\% \textperiodcentered{} kernel FDR $\le 5.00\%$}}
\end{picture}\par\endgroup
\minor{Each path can cut once. Navy bars round the enclosures in
Table~\ref{tab:ladder}. Rust bars mark the lower endpoints in
Table~\ref{tab:reviews} when the first qualifying review sets the cut date. The dashed line is both the target and a proved upper
bound for a conditional-symmetry kernel test (Appendix~\ref{app:kernel}).
The kernel's actual FDR may be lower.}

\hd{Why feedback matters in finance.}
Volatility targeting adjusts exposure using past risk \cite{MM}.
GARCH and leverage models let earlier shocks affect future volatility,
sometimes asymmetrically \cite{Boll,GJR}. Portfolio managers can cut risk
to protect a strong run or limit a drawdown. Fund risk adjustments vary
with interim performance \cite{BHS}, and stop-loss rules explicitly
reduce exposure after losses \cite{KLstop}. During 1976--2025,
\PanelHalves{} of \PanelNames{} US factors experienced a fall of half
or more in realized volatility from one two-year block to the next
(Section~\ref{sec:revisit}). Such moves alone cannot identify the
feedback rule or the error rate in any particular market.

\hd{Why timing matters.}
With independent centered Gaussian returns, unequal deterministic
variances preserve a conservative 5\% Student test \cite{BS,IM}.
Peng and Zhou \cite{PZ} simulated size inflation under feedback.
We certify how much one decision can cost. Section~\ref{sec:bhfinite}
bounds the cost for a fixed date. Choosing \emph{when} to cut can
break that bound while the final test date stays fixed.

\hd{Scope of the fitted comparisons.}
Section~\ref{sec:lines} studies specific substitutions using normal scores
and sample correlations. Their failures do not contradict the conditional
validity theorems of Fithian and Lei \cite{FL} or Lee and Ren \cite{LR}.

\hd{Machine-checked proofs.}
A companion Lean~4 formalization (Lean~v4.36.0, Mathlib v4.36.0; see
\texttt{README.md}, \texttt{BLUEPRINT.md} and
\texttt{PredictableVolatility/VerifyAxioms.lean}) is archived on Zenodo at
\texttt{https://doi.org/10.5281/zenodo.25576128}: 180 verified theorems
and 68 supporting lemmas across 19 modules, with no \texttt{sorry} and
only the standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. All 20 pure-mathematics named results are
machine-checked in Lean~4; the 5 numerical-certificate items remain
verified by Arb interval arithmetic \cite{Arb}.

\secpage{One permanent cut at a fixed testing horizon}\label{sec:finite}
Consider the increments of a zero-alpha martingale
\begin{equation}
  X_t=\sigma_t\xi_t,\qquad
  \xi_t\mid\mathcal F_{t-1}\sim N(0,1),\qquad
  1\le\sigma_t\le B .
  \label{eq:model}
\end{equation}
Here $\sigma_t$ is $\mathcal F_{t-1}$-measurable and $\xi_t$ is
$\mathcal F_t$-measurable. The unit lower bound is a normalization.
The policy may use a target level and horizon. The final test date is
fixed in advance and the sample includes every observation.
A policy with additional randomization is allowed, provided the conditional
law in \eqref{eq:model} holds.

The conventional two-sided test compares the absolute Student statistic
$\sqrt T\,|\bar X|/\widehat s$, with the usual sample variance of divisor
$T-1$, to a central $t_{T-1}$ reference. Equivalently it compares
\[
     U_T=\frac{|\sum_{t=1}^T X_t|}{\sqrt{\sum_{t=1}^T X_t^2}}
\]
to the law of $U_T$ for independent standard normal observations. Indeed,
the squared Student statistic is $(T-1)U_T^2/(T-U_T^2)$. Denote its
two-sided $p$-value by $p_T$ and write $\Phi,\phi,\bar\Phi$ for the
standard normal distribution function, density and upper tail.

For a panel of $m$ paths the FDR is the expected proportion of true
nulls among rejections, with proportion zero for an empty list.
Bonferroni rejects at $q/m$. BH rejects through the last ordered
probability $p_{(j)}\le jq/m$ and returns the empty list if none qualifies.

\hd{Two policies.}
Take $m=500$ independent copies, $T=600$ and $q\in\{.05,.01\}$.
Write $U_n$ for the same statistic at month $n$. Start at scale $B$.
At the first qualifying review, cut the scale to one from the following
month through month 600. If no review qualifies, keep the initial scale.
\begin{enumerate}\smallitems
\item \textbf{Fixed date.} Review only at month $n$, qualifying if
$U_n\ge k$. Use $(n,k)$ from Table~\ref{tab:ladder}.
\item \textbf{Flexible date.} At months $n=24j$, $1\le j\le24$,
qualify if
\[
                 U_n\ge c_n=\min\{3+n/360,\ 3.86\}.
\]
\end{enumerate}
Each rule is fixed before observing any path and is identical at both
test levels. The flexible rule uses the same cutoffs for every $B$.
Only risk is reviewed. There is one test of each strategy, at month 600.

\begin{theorem}[One permanent volatility cut]\label{thm:finite}
With all nulls true, the FDR equals the probability of any rejection.
The Bonferroni and BH FDRs lie strictly inside the intervals of
Table~\ref{tab:ladder} for a fixed date and Table~\ref{tab:reviews}
for a flexible date. With biennial reviews each strategy cuts with
probability below \ChangeChance. The expected number of cuts across
500 strategies is below \CutCount.
\end{theorem}

\tbl{Biennial reviews, at most one cut. Certified FDR intervals in percent}\label{tab:reviews}
\begin{center}
\small
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lcccc@{}}
\toprule
& \multicolumn{2}{c}{Nominal 5\%} & \multicolumn{2}{c}{Nominal 1\%}\\\cmidrule(lr){2-3}\cmidrule(l){4-5}
$B$ & Bonferroni & BH & Bonferroni & BH \\
\midrule
1.25 & (6.36,\,6.38) & (6.53,\,6.55) & (1.29,\,1.31) & (1.30,\,1.32) \\
1.50 & (7.85,\,7.87) & (8.06,\,8.09) & (1.57,\,1.59) & (1.59,\,1.61) \\
2.00 & (10.64,\,10.67) & (10.99,\,11.01) & (2.01,\,2.03) & (2.04,\,2.06) \\
3.00 & (15.05,\,15.07) & (15.68,\,15.71) & (2.38,\,2.41) & (2.44,\,2.47) \\
\bottomrule
\end{tabular}
\end{center}

\minor{For fixed dates we integrate over two block directions. For
biennial reviews we track paths still at the initial scale and bound
both rejection and nonrejection. All tests use the same 600 months.}

\subpage{A direct calculation for the midpoint}
A fixed decision can work at two nominal levels in the same finite sample.
Generate 500 independent paths of 600 independent standard normal shocks.
For each path use scale one for the first 300 months. Let
$U$ be the absolute sum of those returns divided by the square root of
their sum of squares. Choose scale $4/5$ for the remaining 300 months
if $U\ge3$, and keep scale one otherwise. Each strategy uses its own
first half. Rescaling everything by $5/4$ puts this model in
\eqref{eq:model} with $B=5/4$ and leaves the tests unchanged.

\begin{proposition}\label{prop:finite}
For this single data-generating rule, the following strict enclosures
hold for two-sided Student tests with Bonferroni correction.
The lower endpoints are also strict lower bounds for BH.
\end{proposition}

\tbl{Certified all-null probability of any Bonferroni rejection}
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Target $q$ & Per-test level $q/500$ & Lower bound & Upper bound\\
\midrule
5\% & $1/10{,}000$ & 5.68\% & 5.70\%\\
1\% & $1/50{,}000$ & 1.16\% & 1.19\%\\
\bottomrule
\end{tabular}
\end{center}
\minor{Computed with outward-rounded balls. No fitted parameter or
simulation is involved. The two tests use the same volatility policy.}

\begin{proof}
Write $n=300$. Let $R_1,R_2$ be the Euclidean lengths of the two vectors
of unscaled shocks and put $h=R_1/R_2$. Let $W$ be the signed normalized
sum of the second vector times the sign of the first sum.
Polar decomposition gives mutually independent $U,h,W$, with
\[
 U\ \stackrel{d}{=}\ |W|,\qquad W\ \text{of density } f_n,\qquad
 h^2/(1+h^2)\sim{\rm Beta}(150,150).
\]
Here $f_n$ is derived in Lemma~\ref{lem:student}. Put
$T_n(y)=\int_y^{\sqrt n} f_n(w)\dd w$ on its support, extending by one below $-\sqrt n$ and by zero
above $\sqrt n$. Choose
$x$ by $2T_{600}(x)=p=q/500$. For second-half multiplier $r$ the
conditional probability of a hit given $h,U=u$ is
\begin{equation}
 T_n\left(x\sqrt{1+(h/r)^2}-hu/r\right)
     +T_n\left(x\sqrt{1+(h/r)^2}+hu/r\right).
 \label{eq:tailcell}
\end{equation}
Indeed, the normalized sum after aligning the first sign is
$(hu+rW)/\sqrt{h^2+r^2}$. Let $J(r)$ be the integral of
\eqref{eq:tailcell} restricted to $U\ge3$, with its original probability
mass. Since the fixed rule $r=1$ gives a uniform $p$-value, the actual
per-path hit probability and the Bonferroni FDR are exactly
\[
             p_* = p+J(4/5)-J(1),\qquad
             1-(1-p_*)^{500}.
\]
Every such hit forces a first-rank crossing for BH.

Appendix~\ref{app:mid} encloses these integrals by conditional means
on rectangles and explicit second derivative bounds, independently
of the higher precision calculation used for Table~\ref{tab:ladder}.
\end{proof}

\hd{What changes for other dates.}
For a first block of length $n$ write $N=T-n$. The second direction
has density $f_N$, the first absolute direction has density $2f_n$ on
$(0,\sqrt n)$ and the beta parameters become $(n/2,N/2)$. Replace
$T_n$ by $T_N$ in \eqref{eq:tailcell}. The first sign is independent of
both lengths and absorption of that sign leaves the second direction
symmetric. This is the only change to the polar decomposition.

\subpage{From one marginal probability to all 500 ranks}\label{sec:bhfinite}
Write $F(p)=\Pr(p_T\le p)$ for one strategy. For a given $(B,n,k)$
let $J(r)$ now use the moving cutoff $x$ with $2T_T(x)=p$ and the
event $U_n\ge k$. As in Proposition~\ref{prop:finite},
\[
       F(p)=p+J(1/B)-J(1),\qquad
       L(q)=1-\{1-F(q/m)\}^m .
\]
Here $L(q)$ is the Bonferroni FDR. To choose a single policy for both
levels we maximize $\min_{q\in\{.05,.01\}} L(q)/q$ separately for each
$B$. We compare all pairs from
\[
 n\in\{150,180,210,240,270,300\},\qquad k=2.50,2.55,\ldots,3.60 .
\]
For each $B$ the winning lower bound exceeds all competing upper bounds.
The claim is confined to this grid. The calculation uses the null law
before sampling and makes no choice based on observed performance.

\hd{BH beyond the first crossing.}
Let $F_j=F(jq/m)$ and $F_0=0$. Start with $a_{0,0}=1$. For $j\ge1$
and $0\le d<j$ set
\[
 a_{j,d}=\sum_{v=0}^{d}\binom d v a_{j-1,v}(F_j-F_{j-1})^{d-v},
\]
using zero for unlisted entries. For $d$ specified paths this is the
probability that all $d$ fall below cutoff $j$, with fewer than $\ell$
below cutoff $\ell$ for every $\ell\le j$. Indeed, choose the $v$
already present by $j-1$. The remaining $d-v$ must enter in the last bin.
At $J=14$ the probability of a crossing through $J$ is therefore
\[
     1-\sum_{d=0}^{J-1}\binom m d a_{J,d}(1-F_J)^{m-d}.
\]
BH rejects if any rank crosses. The last expression is a lower bound.
Add $\sum_{j>J}\binom m j F_j^j$ for an upper bound by a union over
subsets of $j$ paths. Appendix~\ref{app:fixed} bounds this addition by
less than $10^{-8}$, evaluates the marginal integrals and proves
the fixed-date claims.

\hd{Why one fixed opportunity cannot produce the opening result.}
At any level $p\le.05$, the Student rejection probability is at most
$p$ for independent centered normals with deterministic unequal
variances \cite{BS,IM}. Theorem~1(i) in \cite{IM} covers
$p\le2\bar\Phi(\sqrt3)$. Couple the two possible schedules to the
same innovations. A rejection for any choice between them implies a
rejection for at least one fixed schedule. Hence $F(p)\le2p$.
Independence gives $L(.05)\le 1-(1-.1/500)^{500}<\TwoCap$.
The comparison theorem is not used to certify the table.

\hd{The forced rank.}
For path $i$ replace its probability by zero and call the largest BH
crossing rank $K_i\ge1$. Restoring $p_i$ keeps that rank precisely when
$p_i\le qK_i/m$. No larger rank can appear, and if $i$ is rejected
then forcing its probability to zero cannot change any order statistic
above the rejection rank. Independence of $p_i$ and $K_i$ therefore gives
\[
     \FDR_{\BH}=\sum_{i=1}^m \E\frac{F(qK_i/m)}{K_i}\le2q .
\]
With uniform probabilities the identity gives exactly $q$. It also
explains why the rank-one calculation alone cannot give the BH
intervals in Table~\ref{tab:ladder}.

\subpage{The first qualifying review}\label{sec:review}
A path that qualifies early can also have a large statistic at a later
review. Adding the separate hit probabilities would count some paths
more than once. The following recursion keeps the first hit only.

Let $d=24$ and use unscaled standard normal shocks until the cut.
At a review $n$ let $Y_n$ be their \emph{signed} sum divided by their
length. Write $h_n(y)\dd y$ for the probability of reaching $n$
without a previous cut and having $Y_n\in\dd y$. Then $h_d=f_d$ and
each $h_n$ is even by sign symmetry. All review decisions through $n$
are functions of the direction of the vector through $n$. Multiplication
of the whole vector by a positive scalar leaves the decisions unchanged.
Consequently its length remains independent of the survival event and
$Y_n$. This independence holds even after conditioning on a first hit.

\hd{Survival.}
With $a\sim{\rm Beta}(n/2,d/2)$ and $W$ of density $f_d$,
independent of each other and of the past direction, the next signed
statistic given continuation and $Y_n=u$ has law
$\sqrt a\,u+\sqrt{1-a}\,W$. Let $K_n(y\mid u)$ be its density.
The next subdensity is
\begin{equation}
    h_{n+d}(y)=\int_0^{c_n}h_n(u)
       \{K_n(y\mid u)+K_n(y\mid -u)\}\dd u .
    \label{eq:uncut}
\end{equation}
In particular $h_T$ includes only paths that never cut. The probability
of a cut is $1-2\int_0^{c_{576}}h_{576}(u)\dd u$.

\hd{Rejection.}
For $p=jq/m$ with $1\le j\le14$, put $N=T-n$,
$2T_T(x)=p$ and $b=4.88$.
Conditional on a first hit with $|Y_n|=u$, retain just the final tail
in the direction of the early run. Its probability is
\[
 G_n(u)=\E T_N\bigl(x\sqrt{1+B^2 H^2}-BH u\bigr),
 \qquad H^2/(1+H^2)\sim{\rm Beta}(n/2,N/2).
\]
This is the aligned term of \eqref{eq:tailcell}. The length argument
above is why its mixing law is unchanged. The disjoint first-hit events
and the no-cut event give
\begin{equation}
  F(p)\ \ge\
      2\sum_{j=1}^{24}\int_{c_{24j}}^{b}h_{24j}(u)G_{24j}(u)\dd u
      +2\int_x^{b}h_T(u)\dd u .
  \label{eq:pay}
\end{equation}
We omit scores above $b$ at the first hit or at the no-cut terminal
test, and any reversal into the opposite tail after a cut.
For the upper bound we instead count nonrejections. In the sum replace
$G_n(u)$ by $1-G_n(u)-G_n(-u)$, the probability of missing both tails.
Integrate $h_T$ over $[0,x]$ in the no-cut term. This bounds $1-F(p)$
from below. Appendix~\ref{app:review} verifies both integrals and carries
the enclosures through the BH recursion in Section~\ref{sec:bhfinite}.
This completes Theorem~\ref{thm:finite}.
\hfill$\square$

\hd{A constraint on any proposed correction.}
Let $A$ be the event of a Bonferroni hit at 5\% in the $B=3$
biennial experiment. For \emph{any} rule with 5\% FDR control here,
write $D$ for the event of a nonempty list, including all randomization.
Then
\[
        \Pr(D\mid A)\le \frac{\Pr(D)}{\Pr(A)}
              <\frac{.05}{.15}=\frac13 .
\]
A valid rule must therefore return an empty list on more than two thirds
of panels with a Bonferroni hit. Changing only higher BH ranks while
preserving the first crossing cannot suffice.

\secpage{Sharp inflation at small levels}\label{sec:sharp}
We now allow the scale to change at every date in \eqref{eq:model}.
The next theorem gives the leading coefficient in the moderate range.
Appendices~\ref{sec:quad} and~\ref{app:uniform} identify the transition
and the maximum over all nominal levels.

\begin{theorem}[Sharp inflation]\label{thm:main}
Fix $B>1$. Along every sequence $x\to\infty$, $x^4/T\to0$,
\begin{equation}
 \sup_\sigma P(U_T\ge x)
   \sim 2x\phi(x)\,\frac{B-1}{B+1}\log B .
 \label{eq:sharp}
\end{equation}
For $\alpha\downarrow0$ with $\log^2(1/\alpha)=o(T)$ this implies
\begin{equation}
 \sup_\sigma P(p_T\le\alpha)
     \sim A_B\,\alpha\log(1/\alpha),\qquad
  A_B=2\frac{B-1}{B+1}\log B .
 \label{eq:student}
\end{equation}
The lower bounds use only the two endpoint scales, with deterministic
decisions given the observed past. When $B=1$ the rejection probability
at nominal level $\alpha$ is exactly $\alpha$.
\end{theorem}

\hd{Why a sharp tail matters.}
A central limit theorem at a fixed level cannot determine the size of a
test at levels of order $1/m$ for a growing number $m$ of candidates.
A bounded scale ratio can impose a logarithmic multiplicity penalty even
for independent strategies. Section~\ref{sec:multiple} gives the precise
consequence for linear step-up testing. The proof of
Theorem~\ref{thm:main} identifies two separate effects. The logarithmic
range of slopes available to the controller gives $\log B$. Its ability
to keep a path on the favorable side of the final cutoff accounts for
$(B-1)/(B+1)$.

\hd{Beyond the first approximation.}
Appendix~\ref{sec:quad} uses a quadratic likelihood to extend
\eqref{eq:student} to the larger range $D\log D=o(T)$,
$D=\log(1/\alpha)\to\infty$. It also gives the multiplicative change
for every $D=o(T)$, including when two extreme scales cease to suffice.
Appendix~\ref{app:uniform} controls the rest of the tail. For
$w=\min(\log m,T/(4\log T))$, the sharp first-order FDR penalty
with independent nulls and arbitrary alternatives becomes
$A_B w\exp(-4w\log T/T)$. This is an asymptotic statement.

\hd{Earlier work.}
Peng and Zhou \cite{PZ} studied the control of variance in hypothesis tests
through the $G$-normal distribution. They derived tail results for a
fixed normalization and demonstrated inflation for a two-sided Student
test by simulating a feedback policy with scales 0.8 and 1. Their example
motivates the midpoint experiment in Proposition~\ref{prop:finite}. Our target is the exact small-level
asymptotic for the random Student denominator, including a matching policy
and the cost under multiple testing. The use of mixtures to control
self-normalized statistics has a long history \cite{PKL}. Here the
mixture also produces the collection of tilted laws under which one
predictable policy must succeed.

\subsection{Conversion between cutoffs}
\begin{lemma}\label{lem:student}
Let $x$ be the reference cutoff giving $P(p_T\le\alpha)=\alpha$ under
independent standard normals, and put $z=\Phi^{-1}(1-\alpha/2)$. If
$\log^2(1/\alpha)=o(T)$ and $\alpha\to0$, then
$x=z+o(1/z)$ and $2\bar\Phi(x)\sim\alpha$.
\end{lemma}

\begin{proof}
The signed normalized sum is $\sqrt T$ times a coordinate of a uniform
point on the sphere. This follows by rotating the vector of ones to
the first axis. Squaring the coordinate gives a ratio of a chi-square
with one degree of freedom to its sum with an independent chi-square
with $T-1$ degrees of freedom, hence a beta law. The signed density is
\[
 f_T(w)=
 \frac{\Gamma(T/2)}{\sqrt{\pi T}\,\Gamma((T-1)/2)}
  (1-w^2/T)^{(T-3)/2},\qquad |w|<\sqrt T .
\]
By the normal tail estimate $\bar\Phi(z)\sim\phi(z)/z$, obtained by
integration by parts, $z^2\sim2\log(1/\alpha)$. Stirling's formula
and expansion of $\log(1-w^2/T)$ now give
$f_T(w)/\phi(w)=1+o(1)$ uniformly for $0\le w\le 2z$.
Above $2z$, the bound $f_T(w)\le K\exp(-0.45w^2)$ for large $T$
makes the tail negligible compared with $\alpha$. The signed upper
tail at $z+a/z$ is therefore asymptotic to $e^{-a}\alpha/2$ for each
fixed real $a$. Bracketing with both signs of arbitrarily small $a$
proves the result.
\end{proof}

Thus \eqref{eq:sharp} implies \eqref{eq:student}, since
$x\phi(x)\sim\alpha\log(1/\alpha)$. Sections~\ref{sec:terminal}
through~\ref{sec:attain} establish \eqref{eq:sharp}.
The remaining sections draw consequences and examine restricted policies.

\subsection{A continuous-time consequence and the role of control}
Lin and Zhang \cite{LZ} established a self-normalized functional central
limit theorem under sublinear expectation. A related question is the
high tail of a stochastic integral divided by its own quadratic scale.
The same sharp coefficient holds for the following controlled Brownian
experiment, with no sample size parameter.

\begin{corollary}\label{cor:continuous}
For a Brownian motion $W$ and predictable $1\le\sigma_t\le B$,
with $B>1$ fixed,
\[
 \sup_\sigma P\left(
 \left|\int_0^1\sigma_t\dd W_t\right|
 \ge x\sqrt{\int_0^1\sigma_t^2\dd t}\right)
 \ \sim\ 2 x\phi(x)\frac{B-1}{B+1}\log B
 \qquad(x\to\infty).
\]
\end{corollary}

\begin{proof}
First replace the discrete sum of squared observations in $U_T$ by
$\sum_t\sigma_t^2$. The proof below then applies with $\Delta=0$
throughout. Equal time grids give exactly these experiments by normalized
Brownian increments. In particular the lower bound uses only simple
predictable processes. For the upper bound consider any sequence of
predictable integrands, one for each $x$. Approximate each in
$L^2(P\times\mathrm dt)$ by predictable processes constant on an
arbitrarily fine equal grid with the same bounds. Indeed bounded
predictable processes can be approximated by simple processes on
deterministic intervals, and rounding their endpoints up to grid points
preserves measurability at the left endpoint. Clipping preserves convergence.
The stochastic integrals converge in mean square by the It\^o isometry,
and the integrated squares converge in mean. The denominators are at least
one. Choose each grid so fine that $T\ge x^6$ and the ratios differ by
more than $x^{-2}$ with probability at most $e^{-x^2}$. Apply the
discrete upper bound at $x-x^{-2}$. Its leading term is unchanged.
This argument does not require continuity of a supremum distribution.
\end{proof}

\hd{Relations with terminal control.}
McNamara \cite{McN} solved a terminal half-line problem with a choice
between two drift and diffusion pairs. That problem is directly related
to the local calculation below. Multiplying its tilted payoff by $e^y$
turns $g(y)=e^{-y}\ind\{y\ge0\}$ into a half-line indicator, and
conjugates the operator $(\partial_{yy}+\partial_y)/2$ into
$(\partial_{yy}-\partial_y)/2$. The resulting endpoint pairs are
$(-1/2,1)$ and $(-B^2/2,B)$ in drift and diffusion units. We give the
explicit kernel and a finite-step argument because the full Student
problem also requires uniformity over slopes, a random denominator
and a common observable policy.

\section{A terminal control calculation}\label{sec:terminal}
The upper and lower bounds use the same one-dimensional decision problem.
In a short final part of the experiment a change of measure will give a
log likelihood increment of the form
\[
      \frac{v}{2}\,h+\sqrt{v h}\,N,\qquad 1\le v\le B^2,
      \quad N\sim N(0,1).
\]
The decision $v$ precedes the fresh normal draw. At the terminal date the
payoff at $y$ is $g(y)=e^{-y}\ind\{y\ge0\}$. Future time in this calculation
is measured in units of $h$. Define
\[
       d=\frac{B-1}{2},\qquad k=\frac{2}{B+1},\qquad
       C=kd=\frac{B-1}{B+1}.
\]
The following explicit smoothing of the payoff avoids any appeals to a
control theorem or regularity at a discontinuous boundary.

\begin{lemma}[A moving boundary]\label{lem:V}
For $t>0$ and $u\ge0$ write
\[
 f(t,u)=\frac{u}{t^{3/2}}\phi\left(\frac{u-dt}{\sqrt t}\right),
 \qquad \ell(z)=\max\{z,-z/B\}.
\]
Define
\[
 H(t,z)=k\int_{\ell(z)}^\infty f(t,u)\dd u,\qquad
 V(t,z)=\int_0^\infty e^{-w}H(t,z-w)\dd w,\qquad
 U(t,y)=V(t,y+Bt/2).
\]
Then
\begin{equation}
 U_t=\max_{1\le v\le B^2}\frac v2(U_y+U_{yy}).
 \label{eq:heat}
\end{equation}
A maximizing choice is $v=B^2$ for $y+Bt/2<0$ and $v=1$ otherwise.
The following limits hold:
\begin{align}
 \lim_{t\to\infty}\sup_z V(t,z)&=C,&
 \lim_{t\to\infty} V(t,z)&=C\quad\text{locally uniformly in } z .
 \label{eq:plateau}
\end{align}
With $m_e(r)=\int_{-r}^r H(e,z)\dd z$ and
$n_e(r)=\int_{|z|>r}H(e,z)\dd z$ we have, for every $r>0$,
\[
 \lim_{e\downarrow0}m_e(r)=1,\qquad
 \lim_{e\downarrow0}n_e(r)=0.
\]
\end{lemma}

\begin{proof}
On the positive half-line $f_t=f_{uu}/2-d f_u$ by differentiation.
For $z>0$, $H_z=-k f(t,z)$. For $z<0$, $H_z=k f(t,-z/B)/B$.
Both derivatives vanish at zero. Integrating the equation for $f$ gives
\[
 H_t=\tfrac12 v(z)(H_{zz}+H_z)-\tfrac B2 H_z,\qquad
 v(z)=B^2\ind\{z<0\}+\ind\{z\ge0\},
\]
away from zero. Integrate this identity in $z$ against the left exponential
kernel defining $V$. The factor $v H_z$ is continuous across zero, so
integrating the derivative of $e^z v(z)H_z$ gives no interface term.
Consequently $V_t=v(z)H_z/2-BV_z/2$. Now $V_z+V=H$, hence
$V_{zz}+V_z=H_z$. The sign of $H_z$ proves \eqref{eq:heat}, including
at zero by continuity. All differentiations follow from Gaussian decay
for $t$ in compact subintervals of $(0,\infty)$.

For large time,
\[
 0\le V(t,z)\le H(t,0)
       =k\left\{d\Phi(d\sqrt t)+t^{-1/2}\phi(d\sqrt t)\right\}.
\]
For $z$ in any fixed compact interval $H(t,0)-H(t,z)\to0$ uniformly,
by the formula for $f$. Truncating the exponential kernel at a large
constant proves \eqref{eq:plateau}. For small time, Fubini gives
\[
 \int_\R H(t,z)\dd z
    =k(1+B)\int_0^\infty u f(t,u)\dd u
    =2\E[(N+d\sqrt t)_+^2]\ \longrightarrow\ 1.
\]
Outside $[-r,r]$ the same upper bound with the integrand restricted to
$u>r/B$ tends to zero. This proves both concentration assertions.
\end{proof}

\hd{Two elementary comparisons.}
Since $V(e,y)=\int_{-\infty}^y e^{z-y}H(e,z)\dd z$, for all
$\delta>0$ and real $y$,
\begin{equation}
 \begin{split}
 e^{-y}\ind\{y\ge-\delta\}
   &\le e^{3\delta} V(e,y+2\delta)/m_e(\delta),\\
 V(e,y-2\delta)&\le
    e^{3\delta}m_e(\delta)e^{-y}\ind\{y\ge\delta\}+n_e(\delta).
 \end{split}\label{eq:envelopes}
\end{equation}
In the first inequality the integral includes $[-\delta,\delta]$ whenever
the left side is positive. In the second, this interval contributes only
if $y\ge\delta$ and the remaining kernel is bounded by one.

\begin{lemma}[Finite steps]\label{lem:steps}
Let $h>0$, let $L$ be a nonnegative integer and fix $e>0$.
Let $Y_{j+1}=Y_j+v_j h/2+\sqrt{v_j h}\,N_{j+1}$, where $v_j\in[1,B^2]$
is predictable and each $N_{j+1}$ is a fresh standard normal.
For $Lh$ bounded and $h\to0$,
\begin{equation}
 \E[V(e,Y_L)\mid\mathcal F_0]\le V(e+Lh,Y_0+BLh/2)+o(1).
 \label{eq:discrete}
\end{equation}
The estimate holds conditional on the initial information, uniformly in the
starting point and policies. Equality up to $o(1)$ holds if the policy sets
$v_j=B^2$ when $Y_j+B(L-j)h/2<0$ and $v_j=1$ otherwise.
It still holds if the displayed switching argument is replaced by a
predictable approximation with maximum absolute error $E_{\max}=o_{\Pp}(1)$,
in the sense of unconditional expectations. More precisely, the absolute
conditional error for the approximate rule is at most
\[
 K_{e,M}Lh\left(\sqrt h+
          \E[1\wedge E_{\max}\mid\mathcal F_0]\right)
        \qquad (Lh\le M,\ h\le1).
\]
This bound also allows an initially measurable step size.
\end{lemma}

\begin{proof}
Apply one step to $U(e+(L-j)h,Y_j-Be/2)$. By \eqref{eq:heat}, the
conditional expected increment is
\[
 \frac h2(v_j-v^*_j)H_z(e+(L-j)h,Y_j+B(L-j)h/2)+O(h^{3/2}),
\]
where $v^*_j$ denotes the stated maximizing choice. Indeed, on any fixed
positive compact time interval the functions $U_t,U_y,U_{yy}$ are bounded
and Lipschitz in space and time. This follows from the formulas above,
using bounded one-sided derivatives for $H_z$ and $v H_z$ with continuity
at zero. Expansion to first order in time and second order in space,
with the third absolute moment of a normal increment, gives the claimed
error. The main term is nonpositive. For an approximate choice a mismatch
costs at most a constant times $h$ times the smaller of one and the absolute
argument error, because $H_z(t,0)=0$. Summing proves the assertions.
\end{proof}

The constant $C$ results from the large-time height in
\eqref{eq:plateau}. It will multiply the logarithmic length of the
range of plausible tilts. Neither term involves the number of tests.

\secpage{A mixture of slopes}\label{sec:mix}
We prove the main result in the moderate deviation regime $x\to\infty$,
$x^4/T\to0$, with $x$ the exact cutoff in the self-normalized coordinate.
Normalize the lower volatility to one. For $t\le T$ put
\[
 S_t=\frac{1}{\sqrt T}\sum_{i\le t} X_i,\quad
 A_t=\frac1T\sum_{i\le t}\sigma_i^2,\quad
 R_t=\frac1T\sum_{i\le t}X_i^2,\quad
 L_t(\lambda)=\lambda S_t-\frac{\lambda^2}2 A_t.
\]
Unsubscripted variables denote terminal values. The positive tail of
interest is $\{S\ge x\sqrt R\}$. For any real $\lambda$, under
$\mathrm dP_\lambda=e^{L(\lambda)}\mathrm dP$ the variables
$N_i=\xi_i-\lambda\sigma_i/\sqrt T$ are fresh standard normals.
This follows by successive conditional Gaussian tilting. In particular
$W_t=S_t-\lambda A_t$ is a martingale under $P_\lambda$, with incremental
conditional variance $\sigma_i^2/T$.

Define
\[
 D_t=\frac{S_t^2}{2A_t}-\frac{x^2}2
   =L_t(\lambda)-\frac{x^2}2+\frac{W_t^2}{2A_t}\quad (t>0),
 \qquad
 \Delta=\frac{x^2}2\left(\frac RA-1\right).
\]
The tail event is exactly $\{S>0,\ D\ge\Delta\}$, up to a null set.
Two estimates will let us work entirely under $P_\lambda$.

\begin{lemma}[Denominator]\label{lem:denom}
For any fixed $K,c>0$, uniformly in all policies and $|\lambda|\le Kx$,
$\Delta\to0$ in $P_\lambda$-probability and
$\E_\lambda \exp(c|\Delta|)\to1$.
\end{lemma}

\begin{proof}
Write $R-A$ as the sum of
\[
 T^{-1}\sum_i \sigma_i^2(N_i^2-1),\qquad
 2\lambda T^{-3/2}\sum_i\sigma_i^3 N_i,\qquad
 \lambda^2 T^{-2}\sum_i \sigma_i^4 .
\]
After multiplication by $x^2$ the first two have second moments of orders
at most $x^4/T$ and $x^6/T^2$. The last term after multiplication is
$O(x^4/T)$. For any fixed real $a$, the exponential moments at $a$ of
the first two scaled terms are bounded by $\exp(O_a(x^4/T))$ and
$\exp(O_a(x^6/T^2))$, respectively. Iterate conditional expectations
using $\log\E e^{u(N^2-1)}=-u-\tfrac12\log(1-2u)=O(u^2)$ for small $u$,
and the normal moment generating function. Since $A\ge1$, the inequalities
$e^{|w|}\le e^w+e^{-w}$ and Cauchy--Schwarz give uniformly bounded
second moments of $e^{c|\Delta|}$. The two claims follow.
\end{proof}

\begin{lemma}[Localization]\label{lem:mixture}
Fix $0<\eta<1/2$ and let $I=[(1-\eta)x/B,(1+\eta)x]$.
Uniformly over all policies,
\begin{equation}
 \frac{P(S\ge x\sqrt R)}{x\phi(x)}
 =\int_I \E_\lambda\big[e^{-D}\ind\{S>0,D\ge\Delta\}\big]
       \frac{\dd\lambda}{\lambda}+o(1).
 \label{eq:mixture}
\end{equation}
\end{lemma}

\begin{proof}
Set $M=\int_I e^{L(\lambda)}\dd\lambda/\lambda$. Integrating the
expectation of $\ind\{S\ge x\sqrt R\}/M$ against the same measure
under the tilted laws recovers the original probability exactly.
Writing $s=S/\sqrt A$, completion of the square gives
\[
 M=e^{s^2/2}\int_{\sqrt A I}\exp(-(v-s)^2/2)\frac{\dd v}{v}.
\]
For $|s-x|\le\eta x/2$, the interval contains the whole normal peak
with margins at least $\eta x/2$. Thus the integral is uniformly
$(1+o(1))\sqrt{2\pi}/s$. For example, split at $|v-s|=\sqrt x$
and use $v\ge(1-\eta)x/B$ to bound the remainder.
On this band
\[
   \{x\phi(x)M\}^{-1}=(1+o(1))(s/x)e^{-D}.
\]
On the event of interest $e^{-D}\le e^{|\Delta|}$. Replacing $s/x$ by
one incurs an $o(1)$ error in expectation because $D\ge\Delta$,
Lemma~\ref{lem:denom} controls negative $D$, and the contribution from
$D>L$ is $O(e^{-L})$ for each large fixed $L$. Above the band both
integrands are exponentially small by monotonicity of $M$ in $s$ at
fixed $A$. Below the band the event requires $\Delta<-c_\eta x^2$
for some $c_\eta>0$. For $s\ge0$, $1/(x\phi(x)M)\le e^{C_{\eta,B}x^2}$
for all large $x$, directly from its integral. Lemma~\ref{lem:denom}
with an arbitrarily large fixed exponent makes this part negligible.
The logarithmic length of $I$ is bounded, proving \eqref{eq:mixture}.
\end{proof}

\subsection{The upper bound}
Fix $e,\delta,s_0>0$ and $\lambda\in I$. Run the terminal calculation over
the last $L=\lfloor s_0 T/\lambda^2\rfloor$ observations, with
$h=\lambda^2/T$ and $\tau=T-L$. By the martingale maximal inequality,
\[
   \max_{\tau\le t\le T}|W_t-W_\tau|=O_{P_\lambda}(1/x),
   \qquad W_\tau=O_{P_\lambda}(1).
\]
Indeed the second moment of the maximum increment is at most $4B^2 L/T$
and $\E_\lambda W_\tau^2\le B^2$. Also $A_\tau\ge1/2$ eventually and
$A-A_\tau=O(x^{-2})$. It follows that
\begin{equation}
 \max_{\tau\le t\le T}
 \left|D_t-D_\tau-\{L_t(\lambda)-L_\tau(\lambda)\}\right|
          =o_{P_\lambda}(1).
 \label{eq:last}
\end{equation}
Here $L$ alone counts observations, while $L_t(\lambda)$ denotes the
log likelihood. These estimates are uniform in the policy and $\lambda$.

By Lemma~\ref{lem:denom} and \eqref{eq:envelopes}, the expectation in
\eqref{eq:mixture} is at most
\[
    \frac{e^{3\delta}}{m_e(\delta)}
       \E_\lambda V(e,D+2\delta)+o(1).
\]
The contribution with $\Delta<-\delta$ was bounded by uniform
integrability. Since $V(e,\cdot)$ is bounded and Lipschitz, we may
replace $D$ inside $V$ by $D_\tau+L_T(\lambda)-L_\tau(\lambda)$.
Under $P_\lambda$ the log likelihood increments have precisely the laws
in Lemma~\ref{lem:steps}, with $v_j=\sigma_{\tau+j+1}^2$.
Its upper bound is uniform in the starting point. Taking a limit superior
first as $x,T$ grow and then as $s_0\to\infty$, the expectation of $V$
is bounded above by $C$ by \eqref{eq:plateau}. Sending
$e\downarrow0$, then $\delta\downarrow0$, proves that the integrand
has uniform limit superior at most $C$. Thus
\begin{equation}
 \limsup \sup_\sigma \frac{P(S\ge x\sqrt R)}{x\phi(x)}
       \le C\log B
 \label{eq:up}
\end{equation}
by finally sending $\eta\downarrow0$. Sign reversal gives the other tail.

\secpage{Attaining the constant without knowing the tilt}\label{sec:attain}
The change of measure in \eqref{eq:mixture} uses a continuum of values of
$\lambda$. A different rule for each value would give no lower bound on the
supremum outside the integral. We give one sign-symmetric rule that works
simultaneously in the interior of the entire range.

Fix $s_0,\delta>0$, let $L=\lfloor s_0 T/x^2\rfloor$ and $\tau=T-L$.
Set $\sigma_1=1$. For all large $x$ we have $1\le\tau<T$.
For $1\le t<\tau$, set
\begin{equation}
  \sigma_{t+1}=
  \begin{cases}
    B,& S_t^2/A_t < x^2 t/T,\\
    1,&\text{otherwise}.
  \end{cases}\label{eq:tracking}
\end{equation}
For $\tau\le t<T$, put $\widehat\lambda_t=S_t/A_t$ and use
\begin{equation}
  \sigma_{t+1}=
  \begin{cases}
     B,& D_t-2\delta+B\widehat\lambda_t^2(T-t)/(2T)<0,\\
     1,&\text{otherwise}.
  \end{cases}\label{eq:final}
\end{equation}
All inputs are known from the past, the scales already used and the target
cutoff. No observations are discarded. The two parts do different jobs.
The first keeps $D_\tau$ within bounded distance of a deterministic target.
The second approaches the envelope of the terminal payoff.

\begin{lemma}[Tracking]\label{lem:tracking}
Fix $0<\eta<\min\{1/2,(B-1)/(B+1)\}$ and let
$J=[(1+\eta)x/B,(1-\eta)x]$. Under $P_\lambda$, uniformly in
$\lambda\in J$, the quantities
\[
                D_\tau+x^2(T-\tau)/(2T)
\]
are tight. The tightness bound is independent of fixed $s_0$ in the
successive limits $x,T\to\infty$ followed by $s_0\to\infty$.
\end{lemma}

\begin{proof}
Let $h_0=x^2/T$ and
\[
  G_t=L_t(\lambda)-x^2 t/(2T),\qquad
  F_t=W_t^2/(2A_t).
\]
The rule uses $B$ precisely when $G_t+F_t<0$ before $\tau$. Under
$P_\lambda$ an increment of $G_t$ has conditional variance at most
$B^2 h_0$ and conditional mean
$(\lambda^2\sigma_{t+1}^2/x^2-1)h_0/2$ of absolute value at most
$K h_0$ for some $K=K(B)$. With scale $B$ this mean is at least
$c h_0$, and with scale one it is at most $-c h_0$, for $c=c(\eta)>0$.

We detail a stability argument to handle the early dates where $A_t$
is small. Pick $\theta>0$ so small that $\theta B^2/2<c/4$.
For each fixed $M\ge1$ and $t<\tau$ with $F_t\le M$, the normal moment
generating function gives
\begin{equation}
 \E_\lambda[\cosh(\theta G_{t+1})\mid\mathcal F_t]
 \le (1-c_1 h_0)\cosh(\theta G_t)+K_M h_0
 \label{eq:lyap}
\end{equation}
for all large $x,T$. Here $c_1>0$ depends only on $B,\eta,\theta$.
Indeed for $|G_t|>M+K+2/\theta$ the mean shift is towards zero and
along the shift the absolute derivative of $\log\cosh(\theta z)$
is at least $\theta/2$. The variance factor is at most
$\exp(\theta^2 B^2 h_0/2)$. On the remaining compact interval the
conditional change is bounded by $K'_M h_0$, giving \eqref{eq:lyap}.

For $n=\lfloor\gamma T\rfloor$ with fixed small $\gamma>0$, the absolute
mean bound and the same normal moment formula, iterated for each sign,
give $\E_\lambda\cosh(\theta G_n)\le\exp(K_1\gamma x^2)$ with
$K_1=\theta K+\theta^2B^2/2$. Choose $\gamma<1/4$ so that
$K_1\gamma<c_1/4$. The maximal inequality and $A_t\ge n/T$ give
\[
 P_\lambda\left(\max_{n\le t\le\tau} F_t>M\right)
                 \le 4B^2/(\gamma M)
\]
eventually. Iterate \eqref{eq:lyap} with the indicator that all $F_j$
from $n$ through the current date remain at most $M$. The next indicator
is bounded by the current one. The resulting bound on the truncated
expectation at $\tau$ is
\[
 e^{-c_1 h_0(\tau-n)+K_1\gamma x^2}+K_M/c_1.
\]
For each fixed $s_0$ the first term tends to zero since eventually
$\tau-n\ge T/2$. Choose $M$ large and then a large cutoff for $|G_\tau|$.
This proves tightness of $G_\tau+F_\tau$, with the stated uniformity.
\end{proof}

\subsection{The terminal calculation under the same policy}
With $h=\lambda^2/T$, the times $Lh$ range between positive multiples
of $s_0$ up to rounding. For fixed $s_0$ the approximation
\eqref{eq:last} still holds, uniformly in $\lambda\in J$.
Also $\max_{\tau\le t\le T}|\widehat\lambda_t-\lambda|=O_{P_\lambda}(1)$.
Thus the switching argument in \eqref{eq:final} differs by
$o_{P_\lambda}(1)$ uniformly over these dates from
\[
 D_\tau-2\delta+L_t(\lambda)-L_\tau(\lambda)+B(T-t)h/2.
\]
Apply the equality part of Lemma~\ref{lem:steps} and bounded Lipschitz
continuity to obtain, for every fixed $e>0$,
\begin{equation}
 \E_\lambda V(e,D-2\delta)
   =\E_\lambda V(e+Lh,D_\tau-2\delta+BLh/2)+o(1).
 \label{eq:endpoint}
\end{equation}
To use the limit on compact sets in \eqref{eq:plateau}, the center of the
last argument must also be controlled. The tracking lemma puts $D_\tau$
near $-s_0/2$, whereas $-BLh/2$ generally differs from this by order
$s_0$. We therefore specify below an interior version of the plateau
limit. This distinction matters when $\lambda$ is away from $x/\sqrt B$.

For every compact interval $K\subset(-Bd,d)$,
\begin{equation}
             \sup_{z/t\in K}|V(t,z)-C|\longrightarrow0
             \quad(t\to\infty).
 \label{eq:fullplateau}
\end{equation}
Indeed, for bounded $w\ge0$, $\ell(z-w)\le(d-\epsilon)t$ for some
$\epsilon>0$ and large $t$ uniformly in that range. The discarded part
of $\int_0^\infty f(t,u)\dd u$ is then at most
$d\Phi(-\epsilon\sqrt t)$. Truncate the exponential kernel as before.
By Lemma~\ref{lem:tracking} the ratio of the second argument of $V$
on the right of \eqref{eq:endpoint} to the first differs from
\[
                   \frac{B-(x/\lambda)^2}{2}
\]
by a quantity tending to zero in probability in the successive limits.
For $\lambda\in J$ these centers lie in a fixed compact subinterval of
$(-Bd,d)$ because $1<(x/\lambda)^2<B^2$ with uniform strict margins.
The bound by $H(t,0)$ and \eqref{eq:fullplateau} show that the expectation
in \eqref{eq:endpoint} tends to $C$ in those limits.

Under $P_\lambda$, $P_\lambda(S\le0)=o(1)$ uniformly on $J$ by the
second moment of $W_T$. By Lemma~\ref{lem:denom} and the second inequality
in \eqref{eq:envelopes},
\[
 \E_\lambda[e^{-D}\ind\{S>0,D\ge\Delta\}]
 \ \ge\
 \frac{\E_\lambda V(e,D-2\delta)-n_e(\delta)}
      {e^{3\delta}m_e(\delta)}-o(1).
\]
Integrate over $J$ in \eqref{eq:mixture}, dropping its nonnegative
complement. First take the limit inferior as $x,T$ grow, then
$s_0\to\infty$, $e\downarrow0$, $\delta\downarrow0$ and
$\eta\downarrow0$ in this order. For each choice of $s_0,\delta$
we used a single admissible policy, so this bounds the limit inferior
of the supremum from below by $C\log B$. Moreover, changing all signs
leaves the scales in \eqref{eq:tracking}--\eqref{eq:final} unchanged.
The same rule attains both tails, giving the two-sided lower bound.
Together with \eqref{eq:up} this proves the main asymptotic formula in
the normalized coordinate.

\secpage{What this costs in multiple testing}\label{sec:multiple}
For $m$ strategies, let $p_{(1)}\le\cdots\le p_{(m)}$ be the ordered
$p$-values. With $q\in(0,1)$ fixed and penalty $d_m\ge1$, reject through
the largest rank $k$ with $p_{(k)}\le t_k=qk/(md_m)$, or reject nothing
if there is no crossing. The Benjamini--Hochberg rule (BH) uses $d_m=1$
\cite{BH}. The Benjamini--Yekutieli rule (BY) uses
$d_m=\sum_{k=1}^m1/k$ \cite{BY}. The false discovery rate (FDR) is the
expected fraction of rejections that are true nulls, with fraction zero for
no rejections. With only nulls it equals the probability of any rejection.

\begin{theorem}[Sharp penalty under independence]\label{thm:ind}
Fix $B>1$ and suppose $\log^2 m=o(T)$ as $m\to\infty$. Null strategies
use the ordinary Student $p$-values from \eqref{eq:model}. Each null
$p$-value is independent of the vector of the others. Alternative
$p$-values are unrestricted. If $d_m/\log m\to c\in(0,\infty)$, put
$\rho=q A_B/c$. Then
\[
  \lim_{m\to\infty}\ \sup\FDR=\min(1,\rho).
\]
The supremum includes all choices of the set of nulls. With only nulls,
\[
  1-e^{-\rho}\le\liminf\sup\FDR\le\limsup\sup\FDR\le\min(1,\rho).
\]
If $\rho>1$ the all-null supremum tends to one.
For $d_m=o(\log m)$, even the all-null supremum tends to one.
\end{theorem}

\begin{proof}
Let $K_i$ be the number of rejections when $p_i$ is replaced by zero.
This is at least one. On the event $p_i\le t_{K_i}$ that rank still
crosses after restoring $p_i$ and no higher rank can cross. Conversely,
if $i$ is rejected, setting its $p$-value to zero cannot change a higher
order statistic. Thus the expected contribution of null $i$ is
$\E[F_i(t_{K_i})/K_i]$, where $F_i$ is its marginal distribution function.
For $d_m\sim c\log m$, \eqref{eq:student} implies uniformly in $k$ that
\[
          F_i(t_k)\le (A_B+o(1))t_k\log(1/t_k)
                    \le (\rho+o(1))k/m.
\]
In fact $t_m\to0$ and $\log(1/t_1)\sim\log m$, so any violating sequence
of ranks would violate Theorem~\ref{thm:main}. Summation proves the
upper bound.

For an all-null lower bound, apply the same near-optimal policy for
$t_1$ to independent paths. The per-path hit probability is asymptotic to
$\rho/m$, giving the first-rank limit $1-e^{-\rho}$. For $d_m=o(\log m)$
the expected number of first-rank hits diverges by the same theorem,
so the probability of at least one tends to one. These conclusions hold
also for the single cutoff $q/(md_m)$.

Next put $k=\lceil\log m\rceil$ and target $t_k$. For $d_m\sim c\log m$
the number of null hits among $m-O(k)$ independent nulls under a
near-optimal policy has expectation $(\rho+o(1))k$ and variance at most
its expectation. If $\rho>1$, taking all nulls gives at least $k$ hits
with probability tending to one. If $0<\rho\le1$, take
$\lceil(1-\rho+\epsilon)k\rceil$ alternative $p$-values equal to zero
for any fixed $0<\epsilon<\rho$. The total number of hits reaches $k$ with
probability tending to one. On that event the fraction of false discoveries
is at least $\rho-\epsilon-1/k$, even if a larger rank crosses. Send
$\epsilon\downarrow0$. The near-optimal policies here can be chosen
within a vanishing relative error of the single-path suprema by their
definition, and each uses only its own innovations.
\end{proof}

\hd{Two implications.}
For every fixed $B>1$, Bonferroni at $q/m$ and BH can both have all-null
FDR tending to one. A harmonic penalty need not suffice either. Take
$B=4$ and $q=1/20$. Then $\rho=q(6/5)\log4$ for BY. Since
$\log 4>1$ and $-\log(1-q)\le q/(1-q)$, we have
$1-e^{-\rho}>q$. At sufficiently large fixed $B$ even $\rho>1$
is possible. The independence assumption is essential to the upper
bound in Theorem~\ref{thm:ind}.

These examples leave the classical guarantees for valid $p$-values
intact. The all-null panels have positive-definite diagonal conditional
covariances. Their temporal dependence invalidates the marginal Student
calibration. They say nothing adverse about the Simes inequality for a
jointly Gaussian vector of centered test statistics.

\hd{A valid alternative for the same null.}
There is no corresponding requirement to retain Student $p$-values.
For example, let $\lambda_{it}$ be any predictable bets and use
\[
 E_i=\prod_{t=1}^T
          \frac{\exp(\lambda_{it}X_{it})}{\cosh(\lambda_{it}X_{it})}.
\]
Under conditional symmetry, each factor has conditional expectation one
by averaging the two signs \cite{VW}. Thus $\E E_i=1$ for nulls.
The e-BH rule \cite{WR} rejects the largest $k$ for which the $k$th
largest $E_i$ is at least $m/(qk)$, including all larger values.
For any rejected null its contribution to the false discovery proportion
is at most $q E_i/m$. Summation gives FDR at most $q$, even with arbitrary
dependence across strategies, provided symmetry holds given the full
history used for each bet. This is a validity comparison. Its power
depends on how the bets are chosen.

\subsection{Why multiple ranks matter}

Two features of the more general problem change the answer. First,
the most distorted marginal level may be much larger than $1/m$.
Second, a policy can tune its final observations to one cutoff, but
the same policy must serve all ranks. The appendices quantify both
effects. Let
\[
 h_T=\frac{T}{4\log T},\qquad w=\min\{\log m,h_T\},\qquad
 d_m\sim c\,w e^{-w/h_T},\qquad
 \rho=\frac{qA_B}{c},\qquad z=\lim\frac{\log m}{h_T}.
\]
Take $0<c<\infty$, $m,T\to\infty$, and retain independence of each
null from the remaining $p$-values. The table gives limits of suprema.

\tbl{The subcritical case $0<\rho<1$ at arbitrary dimension growth}
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Case & First rank, all null & Step-up, all null & Step-up, any mix\\
\midrule
$0\le z\le1$ & $1-e^{-\rho}$ & $\mathcal R_B(\rho)$ & $\rho$\\
$1<z<\infty$ & $1-e^{-\lambda}$ & $\mathcal R_B(\lambda)$ & $\rho$\\
$z=\infty$ & $0$ & $0$ & $\rho$\\
\bottomrule
\end{tabular}
\end{center}
\minor{In the second row $\lambda=\rho z e^{1-z}$. For any positive
argument $x<1$ arising here, $1-e^{-x}<\mathcal R_B(x)<x$.
The first column uses only the event $p_{(1)}\le t_1$.}

The first-rank limit follows from independence and \eqref{eq:firstlevels}.
For the last column Corollary~\ref{cor:arbitrary} allows a small number
of nonnulls to place the crossing where the marginal level is most
distorted. For the middle column Theorem~\ref{thm:global} gives
a variational formula in terms of a Poisson process and a Gaussian
control problem. The strict upper inequality requires a joint
restriction on two tails, beyond the separate bounds at each level.

For $\rho>1$ the step-up limits are both one. At $\rho=1$ the
mixed limit is one, but the first-order specification of $d_m$
can be insufficient to determine the all-null limit.

\secpage{One opportunity to change the scale}
The policy in Theorem~\ref{thm:main} makes many decisions. We now allow
only one. Let $T=2n$, with first-half scale one and second-half scale
$\sigma$ chosen from a nonempty compact set $\mathcal B\subset[b,1]$,
$0<b<1$, based on the first half. Put
$\Theta=\{\arctan s:s\in\mathcal B\}$. The set may depend on $T$.
Let $z=\Phi^{-1}(1-\alpha/2)$.

\begin{theorem}[One decision]\label{thm:one}
Suppose $\alpha\downarrow0$ and $z^4/T\to0$. For the complete interval
$\mathcal B=[b,1]$, with $\Delta_\theta=\pi/4-\arctan b$,
\begin{equation}
 \sup_\sigma P(p_T\le\alpha)
   =(1+o(1))\left(\alpha+\frac{\Delta_\theta}{\pi}e^{-z^2/2}\right).
 \label{eq:one}
\end{equation}
For a finite menu whose consecutive angles have gaps $\gamma_j>0$,
\begin{equation}
 \frac{\sup_\sigma P(p_T\le\alpha)}{\alpha}
  =(1+o(1))\left[1+\sum_j\{2\Phi(z\gamma_j/2)-1\}\right].
 \label{eq:menu}
\end{equation}
The relative errors are uniform over these menus, including those with
growing size or shrinking gaps.
\end{theorem}

\begin{proof}
Let $Z,W$ be the two sums of unscaled innovations divided by $\sqrt n$.
They are independent standard normals. First consider the ideal statistic
\[
         Z\cos\theta+W\sin\theta,\qquad \theta\in\Theta.
\]
Let $P_\Theta(y)$ be the probability that any of these projections exceeds
$y$ in absolute value. For an angle chosen after seeing $Z$, target the
sign of $Z$. The event of exceeding $y$ in that direction is
\[
 \operatorname{sign}(Z)W\ge
                \frac{y-|Z|\cos\theta}{\sin\theta}.
\]
Minimize the right side. This uses only $Z$ and realizes the union in
that direction. For an interval, $\cos\theta$ is $|Z|/y$ clipped to the
admissible range, by differentiation. The opposite direction requires
$|W|\ge\sqrt2 y$, hence the gap from the full union is at most
$2\bar\Phi(\sqrt2 y)$.

Conditional on radius $r\ge y$, the polar angle is uniform. Each projection
contributes an arc of half-width $\arccos(y/r)$ and an opposite arc.
For $r\le\sqrt2 y$ the two families are disjoint since the span of
$\Theta$ is at most $\pi/4$. The first angle contributes the usual
$2\bar\Phi(y)$ after integration. With a full interval the extra angular
length for one sign is its span. For a finite menu the extra length is
the sum over gaps of $\min\{\gamma_j,2\arccos(y/r)\}$. Integrating against
$r e^{-r^2/2}\dd r$ gives
\begin{equation}
 P_\Theta(y)=2\bar\Phi(y)+\frac{e^{-y^2/2}}\pi
       \begin{cases}
          \Delta_\theta,&\text{interval},\\
          \displaystyle\sum_j\int_0^{\gamma_j}
             e^{-y^2\tan^2(v/2)/2}\dd v,&\text{finite menu}
       \end{cases}
       +O(e^{-y^2}).
 \label{eq:polar}
\end{equation}
For the second case write the minimum as an integral of an indicator
over $v$ and integrate over $r\ge y/\cos(v/2)$. Extending the disjoint-arc
calculation beyond $\sqrt2 y$ costs at most a constant times $e^{-y^2}$
because the total span is bounded, independently of the menu size.

Uniformly in $0<\gamma\le\pi/4$,
\[
  \int_0^\gamma e^{-y^2\tan^2(v/2)/2}\dd v
   =(1+o(1))\frac2y\int_0^{y\gamma/2}e^{-u^2/2}\dd u .
\]
To see this, substitute $u=yv/2$. On bounded $u$ intervals the relative
error tends uniformly to zero, and the Gaussian majorant controls the
remaining tail whenever the interval is long. Mills' ratio gives the
bracket in \eqref{eq:menu}. In particular both forms are stable under
$y=z+o(1/z)$, since changing the upper integration limit by a relative
$o(1)$ changes a positive decreasing integral by at most that relative
amount.

It remains to restore the random denominator without assuming the
decision independent of the first-half residuals. Let $C_1,C_2$ be the
independent squared lengths orthogonal to the sum direction in each
unscaled block. Each is $\chi^2_{n-1}$ and both are independent of $(Z,W)$.
Write $F=\max_j|C_j/n-1|$. The squared factor by which the ideal projection
is divided to get the signed self-normalized statistic is
\[
    \frac{C_1+Z^2+\sigma^2(C_2+W^2)}{n(1+\sigma^2)}
        \ \in\ [1-F,\ 1+F+(Z^2+W^2)/n].
\]
The chi-square moment formula yields $z^2 F\to0$ in probability,
$\E e^{c z^2 F}\to1$ for each fixed $c>0$ and
$P(F>1/2)\le K e^{-c_0 n}$ for some $K,c_0>0$. For the middle assertion
apply the centered normal-square argument of Lemma~\ref{lem:denom}
to each block and use the sum to bound the maximum. The last assertion
follows by taking small fixed positive and negative exponential parameters.

With the reference cutoff $x$ of Lemma~\ref{lem:student}, the upper
bound is therefore $\E[P_\Theta(x\sqrt{1-F})\ind\{F\le1/2\}]$
plus a negligible probability. Relative to $P_\Theta(x)$ the integrand
tends to one in probability and is bounded by a constant times
$e^{x^2 F/2}$ on that event. This follows directly from \eqref{eq:polar}
and the decreasing integral bound, since $x\sqrt{1-F}\ge x/\sqrt2$.
The stated exponential moments justify passage to expectations.

For the lower bound fix a deterministic $\epsilon_n\downarrow0$ with
$P(z^2 F>\epsilon_n)=o(1)$, possible by convergence in probability.
Use the sign-aligned decision at
$y=x\sqrt{1+\epsilon_n/z^2+2z^2/n}=z+o(1/z)$.
On the favorable residual event and $Z^2+W^2\le2z^2$, an aligned hit
implies a Student hit. The first restriction costs a relative $o(1)$
by independence. The second costs at most $e^{-z^2}$ in absolute
probability. This proves both statements.
\end{proof}

A fixed menu of $j$ distinct scales thus permits a factor tending to $j$.
For a full interval the multiplier is asymptotic to
$1+\Delta_\theta z/\sqrt{2\pi}$. At $\alpha=q/m$, independent null
strategies can therefore force Bonferroni and BH rejection probabilities
to one even as the allowable volatility change tends to zero, provided
$\Delta_\theta\sqrt{\log m}\to\infty$ and $\log^2 m=o(T)$.
The rule optimizing a given tail may depend on the target level.


\secpage{Why fitting independent Gaussian lines does not fix the problem}\label{sec:lines}
We study two specific plug-in implementations of conditional calibration.
We first fix the dimension and let the estimated correlations converge
to their correct values. Next we prove failure at 600 months, accounting
for the fitted lines in finite samples. Finally we let the dimension grow
while the maximum allowed volatility change can tend to zero. All three
calculations concern an incorrect working model. They do not contradict the conditional
validity theorems in \cite{FL,LR}.

\subsection{Two precisely specified substitutions}
Compute two-sided Student $p$-values from the panel, and give each
$z_i=\Phi^{-1}(1-p_i/2)$ the sign of its sample mean.
Use sample Pearson correlations $\widehat r_{ij}$ of the returns.
For pivot $i$ form the line
\[
         z_j(w)=z_j+\widehat r_{ij}(w-z_i),\qquad w\in\R,
         \qquad \widehat r_{ii}=1.
\]
Integration along it uses the standard normal density $\phi$.

\hd{Plug-in dBH.}
For one round of the Fithian--Lei rule \cite{FL}, write $P_a(w)$
for the BH set at level $a$ using $2\bar\Phi(|z_j(w)|)$.
Let $a_i$ be the smallest BH level rejecting $i$ on the observed vector,
set $\gamma=9/10$ and use $D_i(w)=|P_{\gamma q}(w)\cup\{i\}|$.
Admit $i$ provisionally when $a_i\le 2q$ and
\[
        \int_\R \frac{\ind\{i\in P_{a_i}(w)\}}{D_i(w)}
                       \phi(w)\dd w\le q/m .
\]
Use fresh independent uniforms $V_i$. Among provisional labels take
the largest $k$ with at least $k$ values $V_iD_i(z_i)\le k$, retaining
those passing the inequality, or none if no $k$ qualifies.
If all members of the observed pilot $P_{\gamma q}(z_i)$ are provisional,
the pruning retains the pilot. Indeed, each such denominator is the pilot
size. The observed pilot is the same set for every pivot.

\hd{Plug-in Lee--Ren.}
Use the one-round conditionally calibrated e-BH rule \cite{LR} with
$e(w)=e^{-9/2}\cosh(3w)$. This function has expectation one under a
standard normal. The base set $E(w)$ applies e-BH to $e(z_j(w))$.
Keep the observed base set and add any other label passing
\[
      \int_\R\frac{\ind\{e(w)D_i(w)\ge e(z_i)D_i(z_i)\}}{D_i(w)}
                    \phi(w)\dd w\le q/m,\qquad
              D_i(w)=|E(w)\cup\{i\}|.
\]
The union size is calculated separately on the fitted line and at the
observation. These definitions use exact integrals for $0<q<1$. The numerical
comparison accepts $10^{-6}\le q\le0.25$. It bounds line integrals
by subdivision in ordinary floating point and stops with an error if
a comparison remains unresolved. The theorems concern the mathematical
procedures.

\subsection{A fixed panel with increasing history}
\begin{proposition}\label{prop:plug}
Keep 500 independent nulls and use the rule of
Proposition~\ref{prop:finite} with two blocks of $n$ months each and
the same threshold 3 for the first block. As $n\to\infty$ the limit
inferior of the FDR exceeds the following entries.
\end{proposition}
\tbl{Lower bounds for the two fitted rules as history grows}
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Target & Plug-in dBH & Plug-in Lee--Ren\\
\midrule
5\% & 5.17\% & 5.72\%\\
1\% & 1.06\% & 1.18\%\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
The block norms divided by $\sqrt n$ tend in probability to one and
the normalized sums of the unscaled blocks are independent standard
normals $Z,W$. The limiting signed score in each column is
\[
    Y=(Z+rW)/\sqrt{1+r^2},\qquad
    r=\tfrac45\ind\{|Z|\ge3\}+\ind\{|Z|<3\}.
\]
This follows by joint convergence and the normal limit of the reference
law. The limiting scores are independent with continuous densities.
Each off-diagonal sample correlation tends to zero, by applying the
law of large numbers within each unscaled block before multiplying by
the bounded scales. The marginal second moments of the observations
in each sample are bounded away from zero in probability.

At zero off-diagonal correlations, the dBH integral for a pilot member
is bounded by the integral with numerator $\ind\{i\in P_{\gamma q}(w)\}$.
The latter equals $\gamma q/m$ by the forced-rank calculation in
Theorem~\ref{thm:ind}, with the other scores fixed and the pivot
uniform in $p$-value. This upper comparison integral is continuous at
the limiting vector almost surely. No other score is at a fixed pilot
threshold and only finitely many pivot values are at such thresholds,
so dominated convergence applies. Thus with probability tending to one
all pilot members pass by the strict slack and survive pruning.

For the second rule, a nonempty observed base already gives a rejection.
If the limiting base is empty and all other scores are fixed, changing
the pivot to a smaller $e$ cannot create any base rejection. Consequently
the integrand can be positive only when $e(w)\ge e(z_i)$ and the cost is
at most $2\bar\Phi(|z_i|)$. This comparison transfers at every strict
first-rank hit $p_i<q/m$. In fact base ranks are locally constant off
the finitely many thresholds, and the remaining equality in the integral
can occur only when $e(w)$ equals one of finitely many values. Dominated
convergence and continuity of the limiting scores again suffice.
Formally one may apply the open-set lower bound for weak convergence to
the neighborhoods with strict slack in these comparisons.

It remains to bound the probability of at least one limiting
$p$-value below $d q/500$, with $d=9/10$ for dBH and $d=1$ for Lee--Ren.
The calculation in Proposition~\ref{prop:finite} applies with $h=1$,
$T_n=\bar\Phi$, $x=\Phi^{-1}(1-dq/1000)$ and $p=dq/500$.
For clarity, the new switch integral is
\[
 J(r)=\int_3^\infty 2\phi(u)
 \left\{\bar\Phi\left(\frac{x\sqrt{1+r^2}-u}{r}\right)+
        \bar\Phi\left(\frac{x\sqrt{1+r^2}+u}{r}\right)\right\}\dd u.
\]
The same script integrates on $[3,6]$ with width $1/100$, using first
moment $2\phi(u)$ above $u$, second derivative bound $1/(4r^2)$ for
the aligned tail and the analogous upper bounds on the other tail and
remainder. The strict lower endpoints in the table follow.
\end{proof}

Both limits persist despite consistent estimates of cross-correlations.
Lengthening each block preserves the decision based on its first-half
fluctuation. This sequence of policies depends on the horizon. It is
not a claim about every long sample from a fixed stationary process.

\subpage{Finite failure of both fitted rules}
\begin{theorem}\label{thm:finiteplug}
For the 500 independent null strategies over the same 600 months as
in Proposition~\ref{prop:finite}, the FDRs of the two fitted rules
strictly exceed the following bounds.
\end{theorem}
\tbl{Finite lower bounds with estimated Pearson correlations}
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Target & Plug-in dBH & Plug-in Lee--Ren\\
\midrule
5\% & 5.06\% & 5.15\%\\
1\% & 1.13\% & 1.12\%\\
\bottomrule
\end{tabular}
\end{center}

We prove this using the actual fitted lines, including the independent
pruning uniforms. We first give sufficient conditions for a low price
on a line. We next bound the probability of other columns entering
that line by a four-dimensional Gaussian calculation. Finally we
integrate over the candidate column. The numerical part uses
outward-rounded intervals only. The sample Pearson matrix is positive
definite almost surely. The panel has a density because the positive
second-block multiplier is determined by the first block, and centering
leaves 599 dimensions for 500 columns. Rank loss requires a vanishing
nonzero polynomial in the entries, a Lebesgue null event by successive
one-variable integration.

\hd{A forced rank.}
Fix $m=500$, $T=600$, $b=q/m$, $c=.9b$. Force one pivot to have
probability zero. With $m-1$ independent uniform probabilities and
cutoffs $ak$, $0<ma<1$, let $R_a$ denote the BH rank. Then for
$1\le r<m$
\begin{equation}
 B_r(a):=\Pr(R_a>r)
 =1-(1-ma)\sum_{j=1}^r \binom{m-1}{j-1}
                    (ja)^{j-1}(1-ja)^{m-1-j}.
 \label{eq:forced}
\end{equation}
Indeed rank $j$ requires exactly $j-1$ other probabilities below $ja$.
Rescale the other $m-j$ uniforms on $(ja,1)$ to $(0,1)$. A higher
crossing is now a BH rejection at level $(m-j)a/(1-ja)$, with
probability exactly this level by the leave-one-out calculation of
Theorem~\ref{thm:ind}. This gives \eqref{eq:forced}. The same calculation
with a forced zero gives $\E(1-1/R_a)=(m-1)a$, since all $m-1$
remaining labels are uniform nulls.

In particular, suppose that for each other column we have nested
increasing events indexed by $k=r+1,\ldots,m$, independently across
columns, with probabilities at most $ka$. The probability that at
some $k$ at least $k-1$ of them occur is at most $B_r(a)$. Use a
separate uniform per column and nested intervals with lengths equal
to its event probabilities. We apply this observation conditional
on the full pivot column. For the pilot rank the coupling starts at $k=2$.

\subpage{A price bound that uses both signs}

Fix a candidate $i$ with $p=p_i\le b$. Put
$v(w)=2\bar\Phi(|w|)$ and $z(t)=\Phi^{-1}(1-t/2)$, so $|z_i|=z(p)$.
We use only $a_i\le mp$ for the adjusted level. Under the line
integration measure $v$ is uniform, with half its mass on each sign.
A rank $k$ rejection of the pivot implies $v\le kp$ and at least
$k-1$ other scores reaching absolute size $z(kp)$.

Say there is an \emph{obstruction above $r$ at $u$} if for some
$k>r$ at least $k-1$ other columns can each reach $z(ku)$ in
absolute value somewhere on $-|z_i|\le w\le|z_i|$. They need not
do so at the same $w$. If $u\ge p$ and there is no obstruction,
then on $v>p$ the rejection rank is at most $r$.
For $p\le c$ the denominator dominates every actual rejection
rank. Hence the integrated price is at most $p H_r$, with
$H_r=\sum_{j=1}^r1/j$, by charging $1/j$ to $(j-1)p<v\le jp$.

\hd{Cancellation at rank two.}
Suppose $p\le c$ and only rank two is possible on $v>p$.
If a rank-two rejection occurs there, an affine score of another
column has absolute value at least $z(2p)$ at some interior point
of the line segment. It stays above that cutoff on at least one
of the two exterior rays $w\ge |z_i|$ or $w\le-|z_i|$.
On that ray $v\le p$ and the pilot includes at least two labels.
Thus on half the mass $p$ the integrand is at most $1/2$.
This saves $p/4$ from the initial charge $p$. Rank two can add at
most $p/2$ on $v>p$, giving price at most $5p/4$. If rank two on
$v>p$ is possible on only one sign, its charge is at most $p/4$
and the price is at most $p$. If it never occurs the last bound
is immediate.

\hd{Pruning.}
Write $R_0$ for the observed pilot size and $D=R_0\vee1$.
For every provisional label with $p_i\le b$, the observed denominator
is $D$. Indeed when $R_0\ge2$ all such labels belong to the pilot
since $2c>b$. If $R_0<2$, at most one label has $p_i\le b$ and
any nonempty pilot contains it. If there are $l>0$ such provisional
labels, $l\le D$. On these labels alone pruning is BH on independent
uniforms at level $l/D$. Its probability of any rejection is $l/D$,
including at level one. Additional provisional labels cannot remove
all rejections. We may therefore lower bound FDR by summing
$\E[\ind\{p_i\le b,\ i\text{ provisional}\}/D]$ over the pivots.

\subpage{Converting fitted lines to directions}

Let $e$ be the normalized constant vector and $f$ the same vector
with negatives on the second half. Orient the centered unit vector
of the pivot by the sign of its sum and denote it by $v_i$.
Let $J$ have diagonal $+1$ then $-1$ on the two blocks. Write
\[
  \delta=f^\top v_i,\qquad \kappa=v_i^\top Jv_i.
\]
For a second column $X$ use the normalized coordinates
$U=\sqrt T e^\top X/\|X\|$ and $H=\sqrt T v_i^\top X/\|X\|$.
Its signed normal score is $g(U)$, where $g$ transports the density
$f_T$ to the standard normal by increasing quantiles. Its sample
correlation with the pivot is $\operatorname{sign}(z_i)H/\sqrt{T-U^2}$,
by centering $X$. For $s\in(0,1)$ write $x(s)=g^{-1}(z(s))$.

We need $g'(u)\ge\sqrt{(T-3)/T}$. In fact at an interior minimum of
$g'>0$ differentiation of $\log g'=\log f_T-\log\phi(g)$ gives
\[
 0\le -(T-3)\frac{T+u^2}{(T-u^2)^2}+g'(u)^2 .
\]
The minimum is interior. At the right endpoint $\sqrt T$, with distance
$h$ to that endpoint, the tail of $f_T$ is comparable to $h^{(T-1)/2}$.
Thus $g=O(\sqrt{\log(1/h)})$ by the normal tail bound and
$g'=f_T/\phi(g)$ diverges by the normal tail equivalent. Use symmetry
at the other endpoint.

All cutoffs used below have $\sqrt3<x(s)<5.7$, as checked at the
extreme probabilities. Put
\[
    D_*=\sqrt{\frac{T}{(T-3)(T-5.7^2)}} .
\]
If $0\le |z_i|-\operatorname{sign}(z_i)w\le l$ on a segment, then
any hit of the other column at cutoff $z(s)$ on that segment implies
\begin{equation}
          |U|\ge x(s)\quad\text{or}\quad|U-dH|\ge x(s),
          \qquad d=lD_* .
 \label{eq:projectline}
\end{equation}
Indeed when $|U|<x(s)$ the signed fitted score is
$g(U)-(|z_i|-\operatorname{sign}(z_i)w)H/\sqrt{T-U^2}$.
To reach $g(x(s))$ it must have $H<0$ and the mean value theorem
requires $-dH\ge x(s)-U$. The negative threshold follows by sign
reversal. The same implication holds with any larger $l$.

\hd{Good pivots.}
Restrict to $.001b\le p\le b$, $-.14\le\delta\le.20$ and
$|\kappa|\le.54$. We next give bounds uniform in such pivots
and separately charge the omitted probability.

\subpage{A Gaussian bound for all relevant ranks}
For the other column, let
$t=(R_1^2-R_2^2)/(R_1^2+R_2^2)$ for the unscaled block lengths.
Conditional on $t$ keep two orthonormal angular coordinates per block,
using the directions spanned by the restrictions of $e,v_i$,
completed to two when necessary. Scale the coordinates by $\sqrt n$,
$n=300$. Their joint density is bounded by $C=1.014$ times the
standard four-dimensional Gaussian density. Indeed for one block
at squared radius $y<n$ the ratio is
\[
  \frac{n-2}n e^{y/2}(1-y/n)^{(n-4)/2}.
\]
This follows by the sphere calculation in Lemma~\ref{lem:student}
using two coordinates. Its maximum is at $y=4$, and its square is
less than $C$.

Enlarge the event by allowing either multiplier $r=1,4/5$ on
the second block, regardless of the switch. For these two choices
the imbalance of squared lengths is respectively
$t$ and $t'=(9+41t)/(41+9t)$. Under the dominating Gaussian law
$U-dH$ is a linear form. For imbalance $a$ its squared coefficient
norm is
\[
        1+d^2+a(\kappa d^2-2d\delta).
\]
Indeed multiply the squared norms of the two restrictions of
$e-dv_i$ by $1+a$ and $1-a$ and add. Partition $[-1,1]$ at
every hundredth from $-.24$ to $.24$ inclusive, with interval
masses $w_I$ from $(1+t)/2\sim{\rm Beta}(150,150)$. For $I=[L,H_0]$
put
\[
 \begin{split}
 V_I(d)&=1+d^2+\max\{0,H_0'(.54d^2+.28d),-L(.54d^2+.40d)\},\\
 G(x,d,\theta)&=C\sum_I w_I\left[2\bar\Phi(y_I)
          +\theta e^{-y_I^2/2}/\pi\right],\qquad y_I=x/\sqrt{V_I(d)} .
 \end{split}
\]
Here $H_0'$ denotes the same fractional transformation as $t'$.
The norm bound applies also to the untilted directions ($d=0$)
when both are considered together at the larger variance.

\hd{Directional cost.}
For unit vectors joined by a great-circle arc of length $\theta$ the chance of
an absolute standard Gaussian projection at least $y>0$ somewhere
on the arc is at most $2\bar\Phi(y)+\theta e^{-y^2/2}/\pi$.
Conditional on the planar radius exceeding $y$, rotating the vector
adds at most $2\theta$ to favorable angular length, and the squared
radius is chi-square with two degrees of freedom. The same bound
holds along joined arcs. On each new arc charge only the event
of a hit missed at its starting direction.

\subpage{Using the angular bound}
At fixed $d$, changing $r$ rescales one block relative to the other
by $4/5$ before unit normalization. The angle is at most
$\arcsin(1/9)<.112$, by maximizing the difference of the two
arctangents over the ratio of block norms. For $d\le.05$, changing
the direction from zero tilt to $d$ at a fixed multiplier moves
the coefficient vector by at most $d\sqrt{1.54}$ from a unit vector.
The angle is at most $\arcsin(d\sqrt{1.54})\le1.3d$.
Consequently a full-segment hit in \eqref{eq:projectline} has
probability bounded by
\[
   G_*(s,d)=G(x(s),0,.112)+G(x(s),d,.112).
\]
For a short segment with $d\le.05$ we can use instead
$G(x(s),d,.112+2.6d)$ by joining the four directions through
the two untilted ones.

For fixed $d,\theta$ the ratio $G(x(s),d,\theta)/s$ is nonincreasing
in $s$ for $x(s)>\sqrt3$. Indeed $s=2T_T(x(s))$. For each variance
$V\ge1$, both $e^{-x^2/(2V)}/f_T(x)$ and
$x e^{-x^2/(2V)}/f_T(x)$ are increasing for $x>\sqrt3$ on the
support, by differentiation. Integrating the corresponding density
comparisons over the right tail, with nonnegative mass beyond the
support, proves the ratio assertion. Thus a full-segment obstruction
above $r$ at $u$ has conditional probability at most
\begin{equation}
   A_r(u,d)=B_r\left(\frac{G_*((r+1)u,d)}{r+1}\right).
   \label{eq:obstruction}
\end{equation}
Use the ratio at the first relevant rank and the nested-event
coupling of \eqref{eq:forced}. Here $d$ bounds displacement
$2|z_i|D_*$. Similarly the conditional expected loss from pruning
is bounded by
\[
   \E(1-1/D\mid X_i)\le
   P_0=(m-1)G(x(2c),0,.112)/2 .
\]
Force the pivot to zero for the observed pilot. Its rank can
only increase. Use the untilted probabilities for all other
columns and the expectation formula after \eqref{eq:forced}.

\hd{Pivot exclusions.}
Write $S,C_0$ for the pivot projections on $e,f$ scaled by
$\sqrt T/\|X_i\|$. The same density bound applies. We have
$\delta=\operatorname{sign}(S)C_0/\sqrt{T-S^2}$.
At imbalance $a$ in the dominating Gaussian calculation, $S,C_0$
have unit variances and correlation $a$.

\subpage{Assembling the certificate}
For $p\in[.001b,b]$ we have $x(b)\le |S|\le5.7$. For the two outside
intervals of $t$ charge both multipliers in full given the $S$ cutoff.
On every interior interval, if $\delta$ is in its allowed range, so
is $\kappa$. Indeed
\[
 a=(1-S^2/T)\kappa+2|S|\sqrt{1-S^2/T}\,\delta/\sqrt T,\qquad
 -.24\le a\le(.24)' .
\]
Solve for $\kappa$ using the endpoint bounds. For $a$ ranging from
$l$ to $h$ define, with $s_*=\sqrt{T-5.7^2}$,
\[
 J_0(l,h)=\bar\Phi(.14s_*+5.7\min(0,l))+
         \bar\Phi(.20s_*-5.7\max(0,h)).
\]
This bounds the conditional chance of a bad $\delta$ by the conditional
normal law with variance at most one and the indicated range of $S$.
Both arguments are positive. Hence a charge for all exclusions is
\[
 E_*=G(x(.001b),0,.112)+2C\bar\Phi(x(b))
     \sum_I w_I
     \begin{cases}
       2,& I\text{ outside},\\
       J_0(L,H_0)+J_0(L',H_0'),& I\text{ interior}.
     \end{cases}
\]

\hd{The dBH calculation.}
Split $p/b$ into bands with first left endpoint $.001$ and consecutive
right endpoints $u$, with associated rank $r$, as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$u$ & $1/5$ & $2/5$ & $12/25$ & $6/11$ & $2/3$ & $.73$ & $.80$ & $.90$ & $1$\\
$r$ & 10 & 6 & 4 & 3 & 2 & 2 & 2 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
For each band with left endpoint $l$ let $d=2D_*z(lb)$.
Up to $.80$ the conditional expected contribution given a good
pivot in this band is at least
$1-P_0-A_r(ub,d)$. Indeed, without the obstruction, $uH_r\le1$
in the first four bands. In the next three the rank-two cancellation
gives price at most $5p/4\le b$.

In the band ending at $.90$, exclude obstructions above two at $c$.
Also exclude any other hit at $z(2c)$ on the short segment on the
pivot's sign from $z(2c)$ to $|z_i|$ in absolute value.
This ensures $D=1$ and allows extra rank-two charges only on the
opposite sign. Thus the price is at most $p$ by cancellation.
Subtract from one $A_2(c,d)$ and
\[
 1-\{1-G(x(2c),d_0,.112+2.6d_0)\}^{m-1},\quad
       d_0=D_*(z(lb)-z(2c)).
\]
In the last band use $1-A_1(b,d)$. This excludes every higher
rank on the segment and forces $D=1$.

\subpage{The second fitted rule and the final integrals}

For Lee--Ren the observed base, if nonempty, already guarantees a
rejection. Otherwise it suffices that on $|w|\le |z_i|$ no other
label enters the line base. Then $D_i(w)=D_i(z_i)=1$ there, so the
price is at most $p$. At a base rank $k$ the minimum absolute normal
score $y$ solves $e(y)=m/(qk)$. It exceeds $2.7$ for every $k$ and
exceeds $4$ for $k\le10$. From the normal tail bound,
\[
    2\bar\Phi(y)e(y)\le\phi(y-3)(1+e^{-6y})/y .
\]
This is below $.15$ in the first range and $.08$ for $y\ge4$.
Thus the success probability given this pivot is at least
\[
                  1-A_1(.08b,d)-A_{10}(.15b,d).
\]
Indeed a rank $k\ge2$ base hit requires at least $k-1$ other
columns reaching the corresponding cutoff. A rank-one hit by a
different column is also excluded by the rank-two screen, whose
threshold is weaker.

\hd{Integration over the pivot.}
For each rule replace the successive lower bounds by running minima
$a_j$ in order of increasing right endpoints $u_j$, $j=1,\ldots,9$.
Let $F$ denote the actual marginal distribution function of the
Student probabilities, so $F(s)=\Pr(p_i\le s)$. A lower bound for dBH FDR is
\begin{equation}
 m\left\{a_9 F(b)+\sum_{j=1}^8(a_j-a_{j+1})F(bu_j)-E_*\right\}.
 \label{eq:fittedlast}
\end{equation}
This is summation by parts followed by the pruning argument. For
Lee--Ren use \eqref{eq:fittedlast} with its own weights and subtract
$\binom{m}{2} F(b)^2$. Indeed the joint occurrence of two sufficient
events requires both observed probabilities to be at most $b$.
Their independence before imposing the line conditions gives this
pair bound. Use the two-term inclusion-exclusion inequality.

\hd{Arithmetic.}
The supplied \texttt{certify\_fitted.py} uses 224-bit Arb intervals,
the block integral of Proposition~\ref{prop:finite} at all nine
cutoffs, and 112 bisections from $[1,5.7]$ for angular quantiles.
It checks the stated numerical inequalities, positivity, $ma<1$
in the forced ranks and the final strict comparisons. All endpoints
are rational or enclosed by directed bounds. The lower sums use the
lower endpoint of each success estimate and marginal probability.
The exclusion charge and the pair term use upper endpoints.
The checks in the archive complete the proof of
Theorem~\ref{thm:finiteplug}.\hfill$\square$

\subpage{The fitted rules at all four scale ratios}\label{sec:gridfit}

\begin{corollary}\label{cor:lines}
For the first four fixed-date policies of Table~\ref{tab:ladder} the
following FDR lower bounds hold strictly. The same fitted procedures
as in Theorem~\ref{thm:finiteplug} are used.
\end{corollary}
\tbl{Fixed-date lower bounds with fitted Pearson lines}\label{tab:gridfit}
\begin{center}
\normalsize
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & & &\multicolumn{2}{c}{Nominal 5\%} & \multicolumn{2}{c}{Nominal 1\%}\\\cmidrule(lr){4-5}\cmidrule(l){6-7}
$B$ & Month & Cutoff & dBH & Lee--Ren & dBH & Lee--Ren \\
\midrule
1.25 & 270 & 2.75 & 5.09\% & 5.36\% & 1.13\% & 1.14\% \\
1.50 & 240 & 2.75 & 5.48\% & 5.84\% & 1.25\% & 1.26\% \\
2.00 & 210 & 2.85 & 5.84\% & 6.36\% & 1.39\% & 1.40\% \\
3.00 & 210 & 3.10 & 5.85\% & 6.67\% & 1.48\% & 1.48\% \\
\bottomrule
\end{tabular}
\end{center}
\minor{Lower bounds do not rank the actual FDRs. The original midpoint
remains a separate policy. The table makes no claim about the fitted
rules with biennial reviews.}

\hd{What changes.}
The prices, pruning and rank comparisons need no change. Unequal
blocks require a new orientation calculation. In the full displacement
of a fitted line, the two terms from centering nearly cancel. We use
that cancellation to control all four policies with one bound.

Let $p_0=n/T$, $s=\sqrt{p_0(1-p_0)}$, and let $P$ project onto the
first $n$ coordinates. Replace the contrast by
$J=(P-p_0 I)/s$, $f=Je$. Thus $e,f$ are orthonormal.
Use the earlier definitions of $S,C_0,\delta,\kappa$ with this $J,f$.
If $u$ is the first block's share of squared length after applying a
multiplier, write $a=(u-p_0)/s$. An unscaled share $u_0$ becomes
$u_0$ or $B^2u_0/(1+(B^2-1)u_0)$. Its unscaled law is
$\mathrm{Beta}(n/2,(T-n)/2)$. Always $|a|\le(1-p_0)/s$.

As before keep two orthonormal coordinates in each block and use the
product density bound, now $C=1.016$ for all three splits. For one fixed
multiplier the Gaussian comparison has covariance operator on the
relevant directions equal to
\[
    (u/p_0)P+\{(1-u)/(1-p_0)\}(I-P)=I+aJ .
\]
Thus $U-dH$ has variance $1+d^2+ad(d\kappa-2\delta)$ as before.
For the pivot, $S$ has variance one and $C_0$ given $S$ has mean $aS$
and variance $u(1-u)/s^2\le1/(4s^2)$. To see the variance directly,
the determinant of the covariance on $\operatorname{span}\{e,f\}$
is the product of the two block multipliers in the last display.

Retain $.001b\le p_i\le b$ and $|C_0-aS|\le3.2/(2s)$ for the observed
multiplier. For either multiplier, the conditional probability of
violating the latter inequality given $S$ under the Gaussian comparison
is at most $2\bar\Phi(3.2)$. We will charge both possibilities.

\subpage{Cancellation on the fitted line}
For a retained pivot put
$\lambda=|S|/\sqrt{T-S^2}$ and $\eta=\delta-\lambda a$.
The residual bound implies
$|\eta|\le e_*=3.2/(2s\sqrt{T-5.7^2})$.
Expanding the quadratic form in the constant and centered directions gives
$a=(1-S^2/T)\kappa+2|S|\sqrt{1-S^2/T}\,\delta/\sqrt T$.
Consequently
\[
 d\kappa-2\delta=
   \{d(1-\lambda^2)-2\lambda\}a - 2(1+d\lambda)\eta.
\]
For a full segment use the actual $d=2D_*g(|S|)$ in
\eqref{eq:projectline}. Then
\[
                 1\le \frac{d}{2\lambda}\le\sqrt{T-1}\,D_* .
\]
The lower bound follows by integrating the earlier derivative lower
bound for $g$ and using $|S|\le5.7$. For the upper bound,
$g(|S|)\le\sqrt{T-1}\lambda$ because a central Student variable has
larger right tails at positive arguments than a normal. Indeed the
tail at $t>0$ is $\E\bar\Phi(t\sqrt W)$ with $W$ an independent
chi-square divided by its degrees of freedom. The function of $W$ is
convex by differentiation and $\E W=1$.

With $\lambda_*=5.7/\sqrt{T-5.7^2}$ we obtain
\[
 |d\kappa-2\delta|
 \le 2\lambda_*\max\{\lambda_*^2,\sqrt{T-1}D_*-1\}(1-p_0)/s
           +2(1+11.4D_*\lambda_*)e_* < .36 .
\]
For a short segment $0\le d\le.05$ replace the first coefficient
of $(1-p_0)/s$ by $\max(2\lambda_*,.05)$ and $11.4D_*$ by $.05$.
The bound is then below one. All constants are checked for each split.
The cancellation applies to the actual full displacement. Only
\emph{after} applying it may we enlarge $d$ to the band endpoint.

\hd{Probability bounds.}
Partition $u_0\in[0,1]$ at $p_0+j/100$, $-14\le j\le14$, with
masses $w_I$. Let $M_I$ bound $|a|$ by the larger absolute endpoint
using the unscaled left and the transformed right endpoint. In the
earlier formula for $G$ use
\[
 V_I(d)=1+d^2+L d M_I,\qquad
 L=.36\ \text{on full segments},\quad L=1\ \text{on short ones}.
\]
Use $\theta=\arcsin((B-1)/(B+1))$ in place of $.112$.
For the short segment add $3.4d$ instead of $2.6d$. Indeed the
variance of $H$ is at most $1/p_0$, so either endpoint rotation
is bounded by $\arcsin(d/\sqrt{p_0})\le1.7d$ by convexity and the
check at $.05$. The tail ratio and forced-rank comparisons continue
to apply since $V_I(d)\ge1$.

\subpage{Combining the unequal-block bounds}
With these replacements a valid charge for exclusions is
\[
  E_*=G(x(.001b),0,\theta)+
                 8C\bar\Phi(x(b))\bar\Phi(3.2).
\]
For the first term, the untilted comparison covers both multipliers.
For the second term use the two signs of $S$, the two residual tails
and the two possible multipliers. We apply the comparison to the
residual event only. The relation between $\kappa$ and $\delta$ is
an identity for the original normalized pivot.

Use the same bands as in Theorem~\ref{thm:finiteplug}.
Let $a_j$ be the raw conditional lower bound on the contribution in
band $j$ for the procedure at hand, and put $u_0=0$ here only.
Instead of taking running minima, price each increment directly.
The dBH lower bound is
\[
    m\left[\sum_{j=1}^9 a_j
            \{F(bu_j)-F(bu_{j-1})\}-E_*\right].
\]
For Lee--Ren use its own $a_j$ and subtract
$\binom{m}{2}F(b)^2$. The argument is the disjoint-band
decomposition preceding \eqref{eq:fittedlast}. Extending the first
band down to zero is paid for in the first term of $E_*$. Each
conditional lower bound is between zero and one, so subtracting the
full exclusion probability once suffices.

The program \texttt{certify\_fitted.py} checks every band and applies
the integration bounds of Appendix~\ref{app:fixed} at the nine
endpoints. It uses the lower endpoint of each complete contribution
sum and the upper endpoints for both subtractions. It reproduces
Table~\ref{tab:gridfit} with the same schedules as Table~\ref{tab:ladder}.
This proves Corollary~\ref{cor:lines}.
\hfill$\square$

\hd{Interpretation.}
At $B=2$ and $q=.05$ the lower bounds are \DoubleDBH{} for dBH and
\DoubleLR{} for Lee--Ren. Both failures account for the randomness
of estimated correlations. Their common input is the incorrectly
calibrated Student tail. Fitting the cross-sectional correlation need
not restore the conditional null law along a fitted line.

This example and the next theorem isolate different aspects of the
problem. Here the sample covariance is nonsingular and all 500 paths
are independent. Next we let the maximum pairwise fitting error
vanish while allowing the number of paths to grow.

\subpage{Failure approaching one for the fitted rules}
\begin{theorem}\label{thm:plug}
Fix $0<q<1$ and let $T$ be even with $(\log m)^5=o(T)$.
For any $b_m\in[b_0,1)$ with fixed $b_0>0$ and
$(1-b_m)\sqrt{\log m}\to\infty$, there are independent null strategies
with one predictable decision about the second-half scale in $[b_m,1]$
for which both plug-in procedures, BH and Bonferroni reject with
probability tending to one. The maximum off-diagonal sample correlation
tends to zero in probability.
\end{theorem}

\begin{proof}
We choose the proportion of controlled paths carefully. This guarantees
a stable pilot rank on all relevant fitted lines. In this proof let
$L=\log m$, $k_0=\lceil L^6\rceil$ and
$y=\Phi^{-1}(1-\gamma qk_0/(2m))$. A controlled path uses the sign-aligned
interval decision from Theorem~\ref{thm:one} targeting $y$. In terms of
the first standard normal sum $Z$ and an independent second one $W$,
its ideal score is
\[
  Y=aZ+\sqrt{1-a^2}\,W,\qquad
  a=\operatorname{clip}\left(\frac{|Z|}{y},
            \frac1{\sqrt2},\frac1{\sqrt{1+b_m^2}}\right).
\]
Here clipping means projection onto the displayed interval.
This is implemented with first scale one and second scale
$\sqrt{1-a^2}/a$. A plain path uses both scales one, giving a standard
normal ideal score. The choices across columns use independent pairs.
Let $F(x)=P(|Y|\ge x)$ for a controlled path.

\hd{Two tail facts.}
For $x=y+o(1)$ we have, for a constant $c>0$ depending only on $b_0$,
\begin{equation}
               F(x)\ge c(1-b_m)e^{-x^2/2}.
 \label{eq:many}
\end{equation}
Integrate over $Z=ay>0$ for $a$ in the clipping interval, whose length
is at least a constant times $1-b_m$. For each such $Z$, a positive hit
requires $W\ge (x-a^2y)/\sqrt{1-a^2}$. This threshold is positive
and of order $y$ uniformly. The squared exponents add to
\[
       a^2y^2+\frac{(x-a^2 y)^2}{1-a^2}
           =x^2+\frac{a^2}{1-a^2}(x-y)^2.
\]
The lower normal tail estimate and $\dd Z=y\dd a$ give \eqref{eq:many}.
In particular this applies at $x=y$ and at
$\Phi^{-1}(1-q/(4m))+o(1/\sqrt L)$. The two quantiles differ by
$O(\log L/\sqrt L)$ by the normal tail estimate.

For $x$ between the pilot cutoffs
$x_k=\Phi^{-1}(1-\gamma q k/(2m))$, $1\le k\le m$, and $|u|\le r$
with $r\sqrt L\to0$, we have
\begin{equation}
 F(x+u)=(1+O(r\sqrt L))F(x)+O(m^{-5}).
 \label{eq:smooth}
\end{equation}
Indeed, condition on $|Z|\le4\sqrt L$, discarding probability at most
$2m^{-8}$. For each value of $Z$ the two normal tails have scales bounded
below and arguments at most $O(\sqrt L)$ in absolute value. Their
absolute log derivatives are at most a constant times $\sqrt L$ by the
normal tail estimate and continuity. The same bound holds for a plain
path.

\hd{Accuracy of the working lines.}
For every deterministic choice of controlled columns, with probability
tending to one, ideal signed scores $Y_j$ (including plain scores) obey
\begin{equation}
 \max_j|z_j-Y_j|\le C_0 L/\sqrt T,\quad
 \max_{i\ne j}|\widehat r_{ij}|\le C_0\sqrt{L/T},\quad
 \max_j |Y_j|\le 4\sqrt L .
 \label{eq:scoreuniform}
\end{equation}
To verify these claims, $|Y_j|\le\sqrt{Z_j^2+W_j^2}$ gives the last
bound. For each unscaled block, all mean squares differ from one and
all off-diagonal second products differ from zero by at most
$C\sqrt{L/T}$ with high probability. This follows by a union bound on
the mean squares of columns and their normalized sums and differences.
For $N$ independent normal squares the probability that the mean differs
from one by $0<r<1/2$ is at most $2e^{-Nr^2/8}$, by optimizing the
chi-square exponential bound. Multiplication by the block scales and
centering at sample means $O(\sqrt{L/T})$ now give the Pearson bound.
The signed self-normalized scores differ from $Y_j$ by $O(L/\sqrt T)$
on this event by the block-denominator identity of Theorem~\ref{thm:one}.

For completeness, normalizing these scores to signed normal quantiles
costs $O(L^2/T)$ uniformly. On $0\le w\le 5\sqrt L$ the density of
Lemma~\ref{lem:student} has relative error $O((1+w^4)/T)$ against
$\phi(w)$. For the integrated tail the same bound holds on this interval.
In detail, the log density ratio is at most $C(1+w^2)/T$ on the entire
support by $\log(1-v)\le-v$, and is bounded in absolute value by
$C(1+w^4)/T$ for $w^2\le T/2$. Hence the absolute relative density error
is bounded by $C'(1+w^4)/T$ everywhere, including outside the support
where the error is one. Integrate this bound using normal integration by
parts. The absolute log derivative of $\bar\Phi$ is bounded below on
the positive half-line, so the quantile error is as asserted, and is
$O(L/\sqrt T)$. This proves \eqref{eq:scoreuniform}. For $|w|\le4\sqrt L$
every nonpivot score on every fitted line then differs from its ideal
value by at most $r=C_1 L/\sqrt T$ for a fixed sufficiently large $C_1$.

\hd{Choice of the fraction of controlled columns.}
For $u\in[1/3,1]$ define
\[
  M_u(k)=m u F(x_k)+(1-u)\gamma q k,\qquad
  K(u)=\max\{k\ge k_0:M_u(k)\ge k\},
\]
where $k$ is at most $m$. By \eqref{eq:many} and
$(1-b_m)\sqrt L\to\infty$, $M_u(k_0)/k_0\to\infty$ uniformly.
For any rank that passes, $m F(x_k)>\gamma q k$, so $K$ is nondecreasing.
Choose $\epsilon=\epsilon_m$ with
\[
       \max\{r\sqrt L,\sqrt{L/k_0}\}=o(\epsilon),
       \qquad \epsilon L\to0.
\]
Such a choice exists by the horizon assumption. There is a deterministic
$u=u_m\in[1/2,3/4]$ with
\begin{equation}
             K_+/K_-\longrightarrow1,\qquad K_\pm=K(u\pm\epsilon).
 \label{eq:ratio}
\end{equation}
Indeed the integral over that interval of
$\log K(u+\epsilon)-\log K(u-\epsilon)$ is at most
$2\epsilon\log m$ by cancellation and monotonicity. Choose a value
with difference at most its average. Use $\lfloor um\rfloor$ controlled
columns and leave the rest plain.

For $k=K_-$ we have $M_u(k)\ge(1+c_0\epsilon)k$ for some fixed $c_0>0$.
For every $k>K_+$ we have $M_u(k)\le(1-c_0\epsilon)k$.
For the first claim subtract $\gamma q k$ from $M_{u-\epsilon}(k)$.
For the second use
$M_u(k)-\gamma q k=u(M_{u+\epsilon}(k)-\gamma q k)/(u+\epsilon)$.
These slack inequalities persist with half the margin for expected
counts of ideal scores above $x_k+r$ at $K_-$ and above $x_k-r$ at the
larger ranks, by \eqref{eq:smooth} and rounding the number of columns.
Here and below the counts use absolute values.

With probability tending to one the corresponding counts exceed $K_-+1$
at $K_-$ and are less than $k-1$ for every $k>K_+$. To see this, the
counts are sums of independent indicators. For mean $\mu$, their
exponential moments at real $t$ are at most $\exp\{\mu(e^t-1)\}$.
Taking $t$ of the appropriate sign and of order $\epsilon$ bounds each
error by $\exp(-c_2\epsilon^2 k)$ for some $c_2>0$. The union bound
vanishes by the choice of $\epsilon$. The one-count slack permits an
arbitrary replacement of any one pivot. It follows from
\eqref{eq:scoreuniform} that on all the fitted lines for $|w|\le4\sqrt L$,
the pilot ranks lie in $[K_-,K_+]$. This also holds at observation by
the same count bounds.

\hd{Both procedures reject.}
For any observed dBH pilot member, the numerator in its integral is at
most its pilot membership indicator on the line. The cost is at most
\[
       \frac{\gamma q K_+}{m K_-}+2\bar\Phi(4\sqrt L)<q/m
\]
eventually by \eqref{eq:ratio}. The entire nonempty pilot survives.

For Lee--Ren, $\E e(Y_j)\to1$ uniformly over both column types. For
controlled columns the coefficient differs from $1/\sqrt2$ only if
$|Z|>y/\sqrt2$, an event of vanishing probability, and
$e(\sqrt{Z^2+W^2})$ has finite second moment. Independence and the
variance bound therefore give $m^{-1}\sum_j e(Y_j)\to1$ in probability.
The absolute log derivative of $e$ is at most three. On all the fitted
lines above, the nonpivot contributions change by at most a relative
$o(1)$ and $e(w)/m\le e^{12\sqrt L}/m=o(1)$. Hence the base is empty
on these lines and at observation with high probability. Indeed e-BH
requires a sum of at least $m/q$ to reject.
Finally \eqref{eq:many} gives a diverging expected number of controlled
columns with ideal magnitude above $\Phi^{-1}(1-q/(4m))+r$.
By independence and \eqref{eq:scoreuniform}, with high probability some
observed $p_i\le q/(2m)$. Its cost is at most
$p_i+2\bar\Phi(4\sqrt L)<q/m$, and it also forces both Bonferroni and
BH rejection. This proves the simultaneous assertion.
\end{proof}

The horizon condition is sufficient for uniform stability of the fitted
lines in this construction. We have not identified the weakest such
condition. The result concerns a sequence of adversarial nulls with
independent columns. It isolates a failure of the temporal reference law
even as the error in fitting cross-sectional dependence disappears.

\subsection{The finite panel revisited}\label{sec:revisit}
To separate the finite and limiting comparisons we ran the two fitted
procedures on the \emph{same} panel design as Proposition~\ref{prop:finite}.
Each of 65,536 independent global-null draws has 500 strategies and a
single possible cut in month 301. Both levels and all procedures use
the same draws. The mean number of cuts is 1.28 per panel. The decision
to cut is based on the first 300 observations in that column alone.

\tbl{Observed probability of any discovery and simultaneous intervals, in percent}
\begin{center}
\small
\setlength{\tabcolsep}{5.7pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Procedure & 1\% & Interval & 5\% & Interval \\
\midrule
Bonferroni & 1.16 & [0.99, 1.33] & 5.68 & [5.33, 6.05] \\
BH & 1.16 & [1.00, 1.34] & 5.86 & [5.50, 6.23] \\
BY & 0.17 & [0.11, 0.25] & 0.82 & [0.69, 0.97] \\
Plug-in dBH & 1.16 & [1.00, 1.33] & 5.81 & [5.45, 6.18] \\
Plug-in Lee--Ren & 1.16 & [0.99, 1.33] & 5.68 & [5.33, 6.05] \\
\bottomrule
\end{tabular}
\end{center}
\minor{The intervals account for a separate family of 52 comparisons
including a second design with 50 signals and additional methods.
The fixed threshold of three in the cut rule is distinct from the
full-sample Student rejection threshold.}

For the global null, the observation in a trial is the indicator of
any rejection. More generally let $X\in[0,1]$ be a trial FDP or its
conditional expectation over a randomized release, with mean $p$.
For $n$ independent trials invert the inequality
$n\,\mathrm{KL}(\bar X,p)\le\log(40\cdot52)$ using binary relative
entropy. Indeed $\E e^{tX}\le1+p(e^t-1)$ by convexity. The exponential
Markov bound optimized in $t$ of either sign gives the two tails,
and a union bound gives simultaneous coverage at least 95\%.
The computation encloses the stored averages by dyadic endpoints
and rounds the confidence limits outward with Arb.

At 5\% the lower limits for both plug-ins exceed the nominal level.
These are sampling statements about implementations using floating
point. The proofs of Proposition~\ref{prop:finite} and
Theorem~\ref{thm:finiteplug} do not use any of these draws.

\hd{How large are realized changes?}
For each of the \PanelNames{} US factors of Jensen, Kelly and Pedersen
\cite{JKP,JKPdata}, compute sample standard deviations of monthly
returns in 25 consecutive two-year blocks from 1976 through 2025.
Of \PairCount{} adjacent pairs, \HalfCount{} show a drop to half
or less and \ThirdCount{} to one third or less. For iid nondegenerate Gaussian returns,
the squared ratio of earlier to later estimates is the ratio of
independent $\chi^2_{23}$ variables, hence $F_{23,23}$. The corresponding single-pair chances
are below \HalfBench{} and \ThirdBench. The halvings span only
\HalfMaxDates{} of 24 dates. Factors co-move and neighboring pairs share
a block. These counts describe magnitudes, without testing for feedback.

\appendix
\secpage{A second transition for the Student reference}\label{sec:quad}

The observed quadratic sum can itself enter the change of measure.
This extends the range of the sharp constant and identifies where it
changes. We use the notation
\[
 H=x^2,\qquad L=\log H,\qquad a=H/T,\qquad b=1-a,\qquad
 N_T^*=\frac{x}{\sqrt{2\pi}}b^{T/2},\qquad C=\frac{B-1}{B+1}.
\]
Here $H$ without arguments is a scalar. The functions $H(t,z)$ and
$V(t,z)$ retain their meanings in Lemma~\ref{lem:V}.

\begin{theorem}[Effect of the horizon]\label{thm:quad}
In \eqref{eq:model} let $B>1$ be fixed.
Along any sequence $x\to\infty$ with $a\to0$,
\begin{equation}
 \sup_\sigma P(U_T\ge x)
   \sim 2C\log B\,N_T^* H^{-\beta},\qquad
   \beta=2a-\tfrac32 a^2.
 \label{eq:quadresult}
\end{equation}
In particular, if $aL\to\ell<\infty$ the ratio to $2C\log B\,N_T^*$
tends to $e^{-2\ell}$. Even when $aL\to\infty$ the
equivalence is multiplicative. The lower bound uses predictable scales
throughout the full interval $[1,B]$.
\end{theorem}

\hd{Calibration.}
For $\alpha\downarrow0$, put $D_\alpha=\log(1/\alpha)$ and
$a_\alpha=1-\exp(-2D_\alpha/T)$. If $D_\alpha=o(T)$ then
\begin{equation}
 \sup_\sigma P(p_T\le\alpha)
 \sim 2C\log B\,\alpha D_\alpha^{\,1-2a_\alpha+3a_\alpha^2/2}.
 \label{eq:quadstudent}
\end{equation}
Indeed, at the independent normal reference the signed self-normalized
statistic has density
\[
 \frac{\Gamma(T/2)}{\sqrt{\pi T}\,\Gamma((T-1)/2)}
       (1-y^2/T)^{(T-3)/2},\qquad |y|<\sqrt T,
\]
by spherical symmetry. The normalizing factor tends to $1/\sqrt{2\pi}$
by integrating the unnormalized density using dominated convergence.
At the reference quantile $x$, necessarily
$x\to\infty$ by convergence to the normal and $x^2/T\to0$ by the
exponential tail at fixed positive multiples of $\sqrt T$.
Integrating the derivative of $(1-y^2/T)^{(T-1)/2}$ by parts gives
\[
 \alpha\sim\frac{2 b^{(T-1)/2}}{x\sqrt{2\pi}}\sim\frac{2N_T^*}{H}.
\]
The integral remainder relative to the original integral is at most
$T/((T-1)x^2)$. Hence $H\sim2D_\alpha$ and
$\log b=-2D_\alpha/T+O((\log H)/T)$. In particular
$|a-a_\alpha|\log H=O((\log H)^2/T)=o(1)$ and
$\beta\log(H/D_\alpha)=o(1)$. These facts give
\eqref{eq:quadstudent} from \eqref{eq:quadresult}.
Relative to $2C\log B\,\alpha D_\alpha$, the limiting factor is
$e^{-4\ell'}$ when $D_\alpha\log D_\alpha/T\to\ell'\in[0,\infty]$,
with the factor interpreted as zero for $\ell'=\infty$.
For $x^4/T\to c<\infty$ one also has $N_T^*/(x\phi(x))\to e^{-c/4}$.
Thus the normal reference loses a factor before the Student reference
does.

\subsection{A likelihood with a quadratic term}

Use $S_t=T^{-1/2}\sum_{i\le t}X_i$ and
$R_t=T^{-1}\sum_{i\le t}X_i^2$. Omit subscripts at time $T$.
The positive tail is $\mathcal A=\{S\ge x\sqrt R\}$.
For a parameter $\theta>0$ write
\[
 \lambda=\theta x/b,\qquad z_i=\theta\sigma_i,\qquad q_i=z_i^2,
 \qquad h_i=\lambda^2\sigma_i^2/T=aq_i/b^2.
\]
The parameter $\theta$ ranges over fixed compact subintervals of
$(0,\infty)$. All estimates below are uniform on such intervals and in
the policy unless a specific policy is stated. Define
\[
 \psi(h)=\frac{h}{2(1+bh)}-\frac12\log(1+bh),\qquad
 \mathcal L_t(\theta)=\lambda S_t-\frac{b\lambda^2}2 R_t
                                   -\sum_{i\le t}\psi(h_i).
\]
By normal integration $e^{\mathcal L_t}$ is a mean-one martingale.
Under $P^\theta$ with density $e^{\mathcal L_T}$, conditionally on the
past,
\begin{equation}
 \xi_i=\mu(z_i)+\sqrt{v(z_i)}\,N_i,\qquad
 \mu(z)=\frac{\sqrt a\,z}{b+az^2},\qquad
 v(z)=\frac b{b+az^2},
 \label{eq:qtilt}
\end{equation}
where $N_i$ is a fresh standard normal. This likelihood change
applies to the given filtration. Successive normal density ratios
change the innovation law while keeping its new standardized
residual fresh. In particular no
representation of the additional policy randomization is required.

The derivative of $\psi$ is $(a-b^2 h)/(2(1+bh)^2)$. Its maximum is
at $h_*=a/b^2$, with $\psi_*=\psi(h_*)=a/(2b)+\tfrac12\log b$.
For a single step write
\[
 u=q-1,\qquad
 p(u)=\psi_*-\psi(aq/b^2)
     =\int_0^u\frac{a^2 w}{2(1+a w)^2}\dd w
     =\tfrac14a^2 u^2+O(a^3|u|^3).
\]
In particular $p(u)\ge c a^2u^2$. Throughout $c,K>0$ denote
constants which may change between uses. For fixed $\theta$ let
$\mathcal P_t=\sum_{i\le t}p(q_i-1)$. For a compact interval
$I\subset(0,\infty)$ define
\begin{equation}
 M_t(I)=\int_I \exp\{\lambda S_t-b\lambda^2 R_t/2-t\psi_*\}
                   \frac{\dd\theta}{\theta}.
 \label{eq:qmixture}
\end{equation}
Thus for every nonnegative $\mathcal F_t$-measurable $Y$,
\begin{equation}
 \E[M_t(I)Y]=\int_I \E^\theta[e^{-\mathcal P_t}Y]
                          \frac{\dd\theta}{\theta}.
 \label{eq:qton}
\end{equation}
The deterministic maximum $\psi_*$ makes the integrand in
\eqref{eq:qmixture} depend on only two observable statistics. It
also makes the accumulated loss $\mathcal P_t$ visible in
\eqref{eq:qton}.

\hd{State and weights.}
For $t\ge1$ put
\[
 r_t=at,\quad d_t=H-r_t,\quad s_t=S_t^2/R_t,\quad G_t=s_t-r_t,
 \quad \theta_t=\frac{S_t}{xR_t},\quad
 A_t=\sqrt{\frac{2\pi b}{s_t}}\exp\{s_t/(2b)-t\psi_*\}.
\]
The symbol $A_t$ is local to this section. The weight $A_t$ is used
only on sets with $S_t>0$ and $s_t$ bounded away from zero.
For $\theta_t$ in the interior of $I$ with a fixed positive margin,
\begin{equation}
           M_t(I)=A_t(1+O(s_t^{-1/2}))\qquad (s_t\to\infty).
 \label{eq:qlap}
\end{equation}
Indeed complete the square and use the integration variable
$w=x\sqrt{R_t/b}\,(\theta-\theta_t)$. After dividing by $A_t$ the
integrand is $\phi(w)/(1+w\sqrt{b/s_t})$. The denominator is bounded
away from zero on the interval, whose endpoints have opposite signs
and absolute values at least $c\sqrt{s_t}$.
At $T$ put $D_T^*=G_T/(2b)$. When $0\le D_T^*\le L$,
\begin{equation}
         N_T^* A_T = \sqrt{bH/s_T}\, e^{D_T^*}
                       =(1+o(1))e^{D_T^*}.
 \label{eq:qtail}
\end{equation}
In particular on this band the target divided by $N_T^*$ can be
calculated by taking expectations with weight $A_T$ and payoff
$g(D_T^*)=e^{-D_T^*}\ind\{D_T^*\ge0\}$, restricted to $S_T>0$.

\hd{Concentration for the fixed parameter.}
We detail the estimates needed to localize the path without losing
a factor comparable to $H^{-\beta}$. For fixed $\theta$ put
\[
 Z_t=\theta x S_t,\quad Q_t=\theta^2 H R_t,\quad W_t=Z_t-Q_t .
\]
Under $P^\theta$, their first two increments are $J_i=\sqrt a\,z_i\xi_i$
and $J_i^2$. With $D_i'=b+aq_i$, conditional means are
\begin{align}
 \E_{i-1}^\theta J_i&=aq_i/D_i',&
 \E_{i-1}^\theta J_i^2&=aq_i\{1+a^2 q_i(1-q_i)/(D_i')^2\},\nonumber\\
 \E_{i-1}^\theta\Delta W_i&=a^2 b q_i(1-q_i)/(D_i')^2.
 \label{eq:qmeans}
\end{align}
These follow directly from \eqref{eq:qtilt}.
The centered increments of $Z,Q,W$ have the form $u'N_i+v'(N_i^2-1)$
with $|u'|\le K\sqrt a$, $|v'|\le Ka$. For each fixed $K_0>0$ and
$|t'|\le K_0$, their conditional exponential moment is at most
$\exp(K a(t')^2)$ for all large $H$. Indeed its logarithm is
\[
 -t'v'-\tfrac12\log(1-2t'v')
               +\frac{(t'u')^2}{2(1-2t'v')}.
\]
Thus for $0<\epsilon\le1$ the probability that a martingale part
ever exceeds $\epsilon y$ in absolute value by $r_t\le 2y$ is
$O(e^{-c\epsilon^2 y})$. Apply the exponential inequality stopped
at the first crossing with $t'$ a small multiple of $\pm\epsilon$.

For $r_j\in[y,2y]$ with $y\ge1$ the two processes $Z_j,Q_j$ lie
between $c r_j$ and $K r_j$ except with probability $O(e^{-c y})$,
uniformly in those dates. On this set $S_j>0$ and
$\kappa r_j\le s_j\le K_1 r_j$ for some $\kappa,K_1>0$. Also for
$n$ at or after the end of the interval in question,
\begin{equation}
 \E^\theta\left[e^{-\mathcal P_n}
   \ind\left\{\max_{y\le r_j\le 2y}|\theta_j-\theta|>\epsilon\right\}\right]
   \le K e^{-c\epsilon^2 y} .
 \label{eq:qconc}
\end{equation}
Intervals may be cut off at $n$. Indeed
$\theta_j-\theta=\theta W_j/Q_j$. The drift of $W$ through $j$
is bounded by $K\sqrt{a r_j\mathcal P_j}$ by Cauchy--Schwarz and
$p(q_i-1)\ge c a^2(q_i-1)^2$. Hence a drift larger than a fixed
positive multiple of $\epsilon y$ costs $\mathcal P_n\ge
c\epsilon^2 y/a$. The displayed bound now follows from the martingale
inequality. All constants here can be chosen on any fixed compact
interval of parameters.

\subsection{One-step calculations with the current slope}

At a date with $S_t>0$ abbreviate $s=s_t$, $\vartheta=\theta_t$,
$z=\vartheta\sigma_{t+1}$, $u=z^2-1$, $J=\sqrt a\,z\xi_{t+1}$.
Below $\vartheta$ lies in a fixed compact interval of positive
numbers and $s\ge 2$. Primes refer to the next state. Direct
calculation gives
\begin{align}
 s'&=\frac{(s+J)^2}{s+J^2},&
 \frac{\vartheta'}{\vartheta}&=1+\frac{J-J^2}{s+J^2},\nonumber\\
 \Delta&=G_{t+1}-G_t=s'-s-a=F+E_s,&
 F&=2J-J^2-a,\quad E_s=\frac{(J-J^2)^2}{s+J^2}.
 \label{eq:qone}
\end{align}
Temporarily use $\E_z$ for the one-step law \eqref{eq:qtilt}
with argument $z$, conditional on the present information. It is
convenient to restrict the step to
$\mathcal J_s=\{|J|\le\sqrt s/4\}$. Define its positive operator
on nonnegative functions of the increment by
\begin{align}
 \mathcal K_{s,z} f
 &=\E\left[\frac{A_{t+1}}{A_t} f(\Delta)\ind_{\mathcal J_s}
                          \ \middle|\ \mathcal F_t\right]\nonumber\\
 &=e^{-p(u)}\E_z[R_s f(\Delta)\ind_{\mathcal J_s}],&
 R_s&=\sqrt{s/s'}\,e^{E_s/(2b)}.
 \label{eq:qop}
\end{align}
The formula follows by inserting \eqref{eq:qone} in the exponent.
The operator also applies to functions of $J$. For upper estimates,
if we restrict instead to any next states with $s'/s$ bounded
below by a fixed positive constant, the contribution from
$\mathcal J_s^c$ is $O(e^{-cs/a})$ even for integrands bounded by
$K\exp(K|\Delta|)$. Indeed $s'-s\le1$ by \eqref{eq:qone},
$|\Delta|\le a+2|J|+J^2$ for $s\ge2$, and $J$ under the original
conditional law is centered normal of variance $az^2$.
For lower estimates it suffices to keep the restricted steps.

\begin{lemma}[Local weights]\label{lem:qweights}
Uniformly on the indicated ranges,
\begin{align}
 \mathcal K_{s,z}1 &=
 e^{-p(u)}\left(1+\frac{-a^2 b+O(a^2|u|)}s+O(a/s^2)\right),
 \label{eq:qmass}\\
 \log\mathcal K_{s,z}[(s'/s)^{ab}]
 &=-p(u)+O(a^2|u|/s+a/s^2).
 \label{eq:qearly}
\end{align}
In \eqref{eq:qearly} the left side denotes the log of the operator
applied to the power. It is at most $K a/s^2$ for every $z$,
and has absolute value at most $K a/s^2$ at $z=1$.
\end{lemma}

\begin{proof}
Under $\E_z$, for each fixed nonnegative integer $j$ and constant
$K_2$, $\E_z[|J|^j e^{K_2 J^2}]\le K_j a^{j/2}$ by normal integration.
Here and below the same bounds apply on the restricted steps. On
$\mathcal J_s$, $s'/s$ is bounded between positive constants, and
\[
 R_s=1+\frac{1}{s}
     \left(\frac{(J-J^2)^2}{2b}-\frac{2J-J^2}{2}\right)
       +O\left(\frac{J^2 e^{K J^2}}{s^2}\right).
\]
Taylor's formula gives this by using $|s'-s|\le2|J|+J^2$,
$E_s\le (J-J^2)^2/s$ and $E_s\le K J^2$ on the restriction.
Polynomial factors of $J$ can be absorbed by increasing $K$.
Moments of the main terms outside the restriction are
$O(e^{-cs/a})$. At $z=1$, $J$ has mean $a$ and variance $ab$,
so $\E_1 J^2=a$, $\E_1 J^3=3a^2-2a^3$,
$\E_1 J^4=3a^2-2a^4$. The expectation of the coefficient of
$1/s$ is exactly $-a^2 b$. At general $z$ this coefficient has
expectation $O(a^2)$ with derivative in $u$ of order $O(a^2)$,
since $\E_z J=aq/(1+au)$, $\Var_z J=abq/(1+au)$,
$q=1+u$, and its two terms of order $aq/2$ cancel identically.
This proves \eqref{eq:qmass}. The factor $(s'/s)^{ab}$ adds
$ab\,\E_z(2J-J^2)/s=a^2 b/s+O(a^2|u|/s)$ to the expansion inside
the parentheses, with further error $O(a/s^2)$ by Taylor's formula.
Taking logs and absorbing $K a^2|u|/s$ against $c a^2 u^2$ proves
the assertions.
\end{proof}

The power $ab$ in \eqref{eq:qearly} will apply to the first half.
We now calculate the second power, for the approach to the target
over the remaining time. Set
\[
       v_0=2b^2(2-a),\qquad p_0=\frac{a v_0}{4b^2}=a-a^2/2 .
\]
For $z=1$ the variable $F$ has mean zero and variance $a v_0$.
More generally
\begin{equation}
     \E_z F=\frac{a b^2 u}{(1+au)^2},\qquad
     \Var_z F=a v_0+O(a|u|).
 \label{eq:qF}
\end{equation}
The mean follows by substitution in $2\E_z J-\E_z J^2-a$
from \eqref{eq:qmeans}. Centering $F$ at $z=1$ gives
$2b\sqrt{ab}\,N-ab(N^2-1)$, and the variance bound follows by the
normal formulas at general $z$.

\hd{Two comparison functions.}
For remaining time $d_*>0$, a state $g_*$ and a fixed final time
$d_f\ge1$, put
\[
 V_f(d_*,g_*)=(d_*/d_f)^{-p_0}
             \exp\{-a d_* f(g_*/d_*)\}.
\]
The subscript here identifies a function distinct from the terminal
function $V$ of Lemma~\ref{lem:V}. We use
\[
 f_+(y)=\frac{y^2}{4b^2(1+|y|)},\qquad
 f_-(y)=\frac{y^2+|y|^3}{4b^2}\quad (|y|\le1).
\]
Extend $f_-$ to a nonnegative even function with bounded slope,
bounded $f-y f'$ and Lipschitz second derivative by continuing
$f_-''$ linearly to zero from $1$ to $2$ on the positive side and
then holding it at zero. For both functions the bounds just stated
are uniform, as are bounds on $(1+y^2)f''(y)$.
Write $V_+=V_{f_+}$ and $V_-=V_{f_-}$.

\begin{lemma}[Approaching the target]\label{lem:qpot}
For $d_*\ge d_f+a$, $s\ge2$ define
\[
     \rho_*=a^2 d_*^{-3/2}+a^2/s+a/s^2,\qquad y=g_*/d_*.
\]
For all admissible $z$,
\[
 \mathcal K_{s,z} V_+(d_*-a,g_*+\Delta)
                 \le e^{K\rho_*} V_+(d_*,g_*).
\]
For $|y|$ sufficiently small and $u=z^2-1=-2b^2 f_-'(y)$,
\[
 \mathcal K_{s,z} V_-(d_*-a,g_*+\Delta)
                 \ge e^{-K\rho_*} V_-(d_*,g_*).
\]
\end{lemma}

\begin{proof}
Write $D=d_*$ and $\chi=\min(1,|y|)$. For either $f$, let
$R_f=V_f(D-a,g_*+\Delta)/V_f(D,g_*)$. We claim
\begin{align}
 \log\mathcal K_{s,z} R_f
 &= a^2\left\{ f-y f'+b^2(f')^2
                 -\tfrac14(u+2b^2 f')^2\right\}+\mathcal R,\nonumber\\
 |\mathcal R|&\le K\left\{\rho_*+
       \frac{a^2}{D}(\chi+|u|)+a^3(\chi^3+|u|^3)\right\}.
 \label{eq:qexpansion}
\end{align}
Here $f,f',f''$ without arguments are evaluated at $y$.
First, $\Delta$ can be replaced by $F$ in $R_f$ and $R_s$ by one
in \eqref{eq:qop} at total cost $O(a^2/s+a/s^2)$ in the log.
Indeed $|\partial_{g_*}\log V_f|\le K a$, and
$\E_z[E_s e^{K|\Delta|+K|F|}]\le K'a/s$.
For $R_s-1$ use \eqref{eq:qmass} for its mean and the bound
$K |J| e^{KJ^2}/s$ for its product with the variation of $R_f$
from its value at zero increment. This variation is at most
$K a|\Delta|e^{Ka|\Delta|}$ since
$|\partial_D\log V_f|\le K a$ on $D\ge1$.
The restriction can be dropped after these replacements at cost
$O(e^{-cs/a})$. All quantities whose logs are taken are bounded
away from zero for large $H$ by these estimates and the normal
moment bounds.

With $F$ inserted, Taylor expansion gives
\begin{align*}
 \log R_f
  &=p_0 a/D+a^2(f-y f')-a f' F-\frac{a}{2D}f''F^2
       +\mathcal R_1,\\
 |\mathcal R_1|&\le K\left\{\frac{a^3}{D^2}
      +\frac{a^3\chi^2}{D}+\frac{a^2\chi|F|}{D}
      +\frac{a^2 F^2+a|F|^3}{D^2}\right\}.
\end{align*}
For example, for $D f(g_*/D)$ the first time derivative is
$f-yf'$, the second is $y^2 f''/D$ and the mixed derivative is
$-y f''/D$. Expand first in time at fixed $g_*$, then in space at
$D-a$. To compare the two spatial second derivatives use boundedness
of $f''$ and of $y f'''$ on the smooth pieces. Lipschitz continuity
of $f''$ gives the remaining cubic error.

The contribution of $\mathcal R_1$ on exponentiation and integration
is $O(a^2\chi/D+a^2 D^{-3/2})$ by the normal moment bounds.
For clarity, both the actual exponent and its displayed approximation
without $\mathcal R_1$ are bounded above by $K(a^2+a|F|)$ since
$f''\ge0$. Apply the mean value theorem between them.
The quadratic term $-a f''F^2/(2D)$ contributes to the log
expectation
\[
 -\frac{a^2 v_0 f''(0)}{2D}
     +O\left(\frac{a^2(|u|+\chi)}D+
                     \frac{a^2}{D^{3/2}}\right).
\]
Indeed expand its exponential to first order, with error bounded by
half the squared term. Use \eqref{eq:qF} and
$\E_z F^2=a v_0+O(a|u|)$.
Weighting this second moment by the normalized factor $e^{-a f' F}$
changes it by at most $K a\chi\,a^{3/2}$ by the third absolute moment.
As $f''(0)=1/(2b^2)$ this log contribution cancels $p_0a/D$.
For the linear term put $t'=af'$, $r=1-2bt'$ and
$w=au+2b^2t'/r$. Completing the normal square gives
\begin{align*}
 \log\left(e^{-p(u)}\E_z e^{-t' F}\right)
 &=-bt'-\tfrac12\log r-\tfrac12\{\log(1+w)-w/(1+w)\}\\
 &=a^2 b^2(f')^2-\tfrac14 a^2(u+2b^2 f')^2+
                             O(a^3(\chi^3+|u|^3)).
\end{align*}
For the first line one can integrate
$\exp\{(r/b)(J-J^2/2)+at'-\psi_*\}$ against $N(0,az^2)$ and
use $b+az^2r=r(1+w)$. In the second, $|f'|\le K\chi$.
This proves \eqref{eq:qexpansion}.

For $f_+$ the first three terms in braces there sum to
\[
            -\frac{y^2(4|y|+3y^2)}{16b^2(1+|y|)^4}
                       \le -c\chi^3 .
\]
For $f_-$ with $|y|\le1$ they sum to
$(4|y|^3+9y^4)/(16b^2)\ge c |y|^3$.
In the upper bound $|u|^3\le K(\chi^3+(u+2b^2f')^2)$ by boundedness.
In the lower bound $u+2b^2 f'=0$. Thus the cubic error is absorbed
for small $a$. For the terms with $1/D$, use
$\chi/D\le\epsilon\chi^3+K_\epsilon D^{-3/2}$ and
$|u+2b^2 f'|/D\le\epsilon(u+2b^2 f')^2+K_\epsilon D^{-2}$.
Taking $\epsilon$ small proves both inequalities.
\end{proof}

The first exponent is $ab$ and the second is $p_0$. Their sum is
exactly $\beta$. The cancellations in \eqref{eq:qearly} and
\eqref{eq:qexpansion} are needed since replacing either exponent
by its leading term may change the answer by an unbounded factor.

\subsection{The short terminal interval}

Fix $s_0\ge2$ and set
\[
 n_f=\lfloor s_0/a\rfloor,\qquad
 \tau=T-n_f,\qquad d_f=d_\tau=an_f,\qquad
 D_t^*=(s_t-H)/(2b).
\]
In this subsection consider paths with $cH\le s_t\le K H$ and
$\theta_t$ in a fixed compact interval of positive numbers from
$\tau$ to $T$. Use $\mathcal U$ for this restriction. Constants in
these bounds can be relaxed by any fixed positive margin when the
starting states are specified. Let
\[
 \mathcal T_\tau=\E\left[
       \frac{A_T}{A_\tau}g(D_T^*)\ind_{\mathcal U}
                      \ \middle|\ \mathcal F_\tau\right].
\]
There is a uniform upper bound, valid for all policies,
\begin{equation}
 \limsup_{s_0\to\infty}\limsup_{H\to\infty}
 \ \sup\frac{\mathcal T_\tau}{V_+(d_f,G_\tau)}\le C .
 \label{eq:qtermupper}
\end{equation}
The supremum here and analogous bounds below are over the allowed
starting states and histories, with conditional inequalities understood
almost surely. For the lower bound suppose $\theta_\tau$ is in a
fixed compact subinterval of $(1/B,1)$ and $|G_\tau|/d_f\le\rho$
for sufficiently small fixed $\rho>0$. Choose for $\tau\le t<T$
\begin{equation}
 \sigma_{t+1}=
 \begin{cases}
 B,& D_t^*-2\delta+B d_t\theta_t^2/(2b^2)<0,\\
 1,&\text{otherwise}.
 \end{cases}
 \label{eq:qfinal}
\end{equation}
Then for any fixed $\delta,e>0$, with $\mathcal U$ allowing fixed
margins around the starting compact interval and around $s_t/H=1$,
\begin{equation}
 \liminf_{s_0\to\infty}\liminf_{H\to\infty}
   \ \inf\mathcal T_\tau
       \ge \frac{C-n_e(\delta)}{e^{3\delta}m_e(\delta)} .
 \label{eq:qtermlower}
\end{equation}
This also holds if we include $D_T^*\le L$ in the expectation.

\begin{proof}
Work first with fixed $s_0$. At each step until exit from the
specified state bounds use the conditional tilted law $\E_z$
of \eqref{eq:qop}, evaluated at the changing $z=\theta_t\sigma_{t+1}$.
It is a probability law, obtained by successive density changes.
The product of $e^{-p(u)}R_s\ind_{\mathcal J_s}$ up to exit or the
last date tends to one in $L^2$ under this law. Indeed by
\eqref{eq:qmass} the conditional means differ from one by at most
$K(a^2+a/H^2)$. The conditional second moments satisfy the same
bound, by the expansion of $R_s$ and
$\E_z[(R_s-1)^2\ind_{\mathcal J_s}]\le K a/s^2$.
After exit use factors one and iterate the moment bounds over at most
$s_0/a$ dates. The effect of a discarded step outside $\mathcal J_s$
on paths satisfying $\mathcal U$ is $o(1)$, by the tail bound after
\eqref{eq:qop} and the iterated mass bound. Consequently for bounded
payoffs we can use this probability law in place of the weight ratio
on $\mathcal U$ with uniform error $o(1)$.

Write $\E_*$ for conditional expectation given $\mathcal F_\tau$
under these local tilts and $\zeta$ for the first exit. For fixed
$s_0$ we have uniformly
\[
 \E_*\max_{\tau\le t\le T\wedge\zeta}
 \{H^2|\theta_t-\theta_\tau|^2+|s_t-s_\tau|^2\}\le K_{s_0}.
\]
In fact by \eqref{eq:qone} the conditional means and second moments
of the increments of $s$ are $O(a)$, and for $\theta$ the means
are $O(a/s)$ and second moments $O(a/s^2)$. Apply the maximal
inequality to the stopped martingale parts. In particular the
probability of exit tends to zero for the lower starting states.
With $h=a\theta_\tau^2/b^2$ we have, uniformly up to exit,
\begin{equation}
 D_t^*-D_\tau^*
   =\sum_{\tau<i\le t}(\sigma_i^2 h/2+\sigma_i\sqrt h\,N_i)
                                           +o_{\Pp}(1).
 \label{eq:qnormal}
\end{equation}
Indeed $(s'-s)/(2b)=(J-J^2/2)/b+E_s/(2b)$.
The correction term has total expectation $O(s_0/H)$.
The first term has conditional mean $a z^2/(2b^2)+O(a^2)$,
centered linear coefficient $\sqrt a\,z/b+O(a^{3/2})$ and quadratic
coefficient $O(a)$ by \eqref{eq:qtilt}. The resulting drift errors
sum to $o_{\Pp}(1)$, and the variance sum of the martingale errors
tends to zero in expectation by boundedness and the preceding
control of $\theta_t$. More precisely the quadratic error has
variance sum $O_{s_0}(a)$, the frozen-slope error has expected variance
sum $O_{s_0}(H^{-2})$ and drift and $E_s$ errors sum in conditional
$L^1$ to $O_{s_0}(a+H^{-1})$. Thus the conditional expected maximum
absolute discrepancy is at most $K_{s_0}(\sqrt a+H^{-1})$ up to and
including exit. After exit continue the comparison process with fresh
normals, using the exact maximizing decision for a lower comparison.

Use \eqref{eq:envelopes}, \eqref{eq:qnormal} and
Lemma~\ref{lem:steps} with the conditionally fixed $h$. First
majorize the actual payoff, then replace the argument of $V$ on
$\mathcal U$ by the normal comparison. At fixed $e$ this function is
bounded and Lipschitz. Drop the restriction by nonnegativity only
after smoothing. This yields
\[
 \mathcal T_\tau\le
    \frac{e^{3\delta}}{m_e(\delta)}
                  \sup_w V(e+n_fh,w)+o(1).
\]
Here and in the lower estimate all $o(1)$ terms are uniform at
fixed $s_0,e,\delta$. To justify division by $V_+(d_f,G_\tau)$,
first restrict $|G_\tau|\le M_0$, for which the divisor tends to one.
Outside this range use
$\mathcal T_\tau\le\exp(Ks_0-c|G_\tau|)$.
Indeed $g(D_T^*)\le e^{\pm c G_T}$ for either sign with small fixed
$c>0$, and the one-step weighted expectations of $e^{\pm c\Delta}$
on admissible next states are at most $e^{K a}$ by
\eqref{eq:qop}, \eqref{eq:qmass} and Taylor expansion using
\eqref{eq:qF} and the normal moment bounds. The discarded tails
are exponentially small. As $V_+(d_f,G_\tau)\ge e^{-K a|G_\tau|}$,
we may let $M_0\to\infty$ at fixed $s_0$. Then let $s_0\to\infty$,
$e\downarrow0$ and $\delta\downarrow0$ and use \eqref{eq:plateau}.
This proves \eqref{eq:qtermupper}.

For the lower bound the switching argument in \eqref{eq:qfinal}
differs from the maximizing argument for the comparison process
starting at $D_\tau^*-2\delta$ by at most the maximum discrepancy
above plus $K_{s_0}\max|\theta_t-\theta_\tau|$ up to exit. Hence
$\E_*(1\wedge E_{\max})=o(1)$ uniformly. By the conditional error
bound in Lemma~\ref{lem:steps}, the lower-state exit bound and
Lipschitz continuity, the tilted conditional expectation of
$V(e,D_T^*-2\delta)$ on $\mathcal U$ is
\[
          V(e+n_fh,D_\tau^*-2\delta+Bn_fh/2)+o(1).
\]
In the successive limits the ratio of the space argument to the
time argument differs by $o(1)$ from
$(B-(1-G_\tau/d_f)/\theta_\tau^2)/2$.
For sufficiently small $\rho$ these centers remain in a fixed compact
subinterval of $(-Bd,d)$ by the interior assumption on $\theta_\tau$.
Use \eqref{eq:fullplateau} and then the second inequality of
\eqref{eq:envelopes} to obtain \eqref{eq:qtermlower}. The weighted
mass on $\mathcal U$ is bounded, so omitting $D_T^*>L$ costs $O(e^{-L})$.
\end{proof}

\subsection{Uniform upper bound, including atypical early dates}

Let $m=\lfloor T/2\rfloor$. Choose $\eta>0$ small, with $4\eta<1/B$,
and put $I(v)=[1/B-v,1+v]$. In the fixed-parameter concentration
bounds use the compact interval $I(4\eta)$, and choose $\kappa,K_1$
there, decreasing $\kappa$ and increasing $K_1$ if needed so that
$\kappa<1/4$ and $K_1>4$.

\hd{Terminal localization.}
The contribution to $P(\mathcal A)/N_T^*$ from
$R_T\notin[1-\eta',B^2(1+\eta')]$ is $O(e^{-cT})$ at each small
fixed $\eta'>0$, since $R_T$ is bounded above and below by fixed
multiples of the empirical mean of $\xi_i^2$. Use the chi-square
exponential moment and $\log N_T^*=-O(H)$.
Take $\eta'$ so small that on the remaining band with
$0\le D_T^*\le L$ and $S_T>0$ one has $\theta_T\in I(\eta/2)$.
For $D_T^*>L$ and $S_T>0$, $M_T(I(\eta))$ is increasing in $S_T$
at fixed $R_T$. By \eqref{eq:qlap}--\eqref{eq:qtail} at $D_T^*=L$
and $\E M_T(I(\eta))\le \int_{I(\eta)}\dd\theta/\theta$, this region
contributes $O(e^{-L})$. Both errors are $o(H^{-\beta})$.
On the remaining target event, $A_T\sim M_T(I(\eta))$ uniformly.
By \eqref{eq:qton}--\eqref{eq:qconc} its weighted contribution
from paths failing
\begin{equation}
       \kappa r_t\le s_t\le K_1 r_t,\qquad \theta_t\in I(2\eta)
                      \quad(m\le t\le T)
 \label{eq:qgood}
\end{equation}
is $O(e^{-c_\eta H})$. Here and below requiring a positive slope
also requires $S_t>0$. The concentration estimates cover $[m,T]$
by at most two intervals of the indicated form.

\hd{Weights on good paths.}
Fix large $R_0$, with $R_0>2/\kappa$, and let
$t_0=\lceil R_0/a\rceil$. Double the date successively until $m$,
using $m$ itself as the last date if doubling would exceed it.
Call the dates $t_0<t_1<\cdots<t_J=m$.
In $[t_j,t_{j+1})$ before $m$ call a state good if
\[
 \kappa r_t\le s_t\le K_1 r_t,\qquad
              \theta_t\in I(v_j),\qquad
 v_j=2\eta+\eta\,2^{-j/4}.
\]
For $t\ge m$ use \eqref{eq:qgood}. In particular at $m$ the
slope interval is contained in $I(v_J)$.

Starting at a good date $n=t_j$, restrict to paths good at all
subsequent dates. Uniformly in that state, the conditional weighted
expectation of $g(D_T^*)$ with weight $A_T/A_n$ on the restriction
is at most
\begin{equation}
 (C+\omega)\exp(K/R_0+o(1))\,
           (K_1 r_n/(\kappa r_m))^{ab}(d_f/d_m)^{p_0}
 \label{eq:qprop}
\end{equation}
for arbitrary $\omega>0$, first choosing $s_0$ sufficiently large
and then $H$ sufficiently large.
Indeed \eqref{eq:qtermupper} gives the upper terminal comparison by
$(C+\omega)V_+(d_f,G_\tau)$. Iterate Lemma~\ref{lem:qpot} back to
$m$. Here $s_t\ge cH$, so
$\sum_{t=m}^{\tau-1}\rho_*=O(a/\sqrt{d_f}+a+1/H)=o(1)$.
The comparison at $m$ is at most $(d_f/d_m)^{p_0}$.
For the earlier dates iterate \eqref{eq:qearly} with the factor
$(s_{t+1}/s_t)^{ab}$, whose product telescopes, using
$\sum_{t=n}^{m-1}a/s_t^2\le K/R_0$. In both iterations the tail
terms from $\mathcal J_s^c$ are harmless by \eqref{eq:qop} since
the ratios of consecutive comparison functions are bounded by
$K\exp(K|\Delta|)$ and $s'/s$ is bounded below on the good states.
Their errors are bounded by $K a/s^2$. This proves \eqref{eq:qprop}.
After division by $H^{-\beta}$ the two powers on the right are at
most $(1+o(1))r_n^{ab}$ uniformly in $n$, since $r_m,d_m\sim H/2$,
$d_f$ stays bounded at fixed $s_0$, and $ab,p_0\to0$.

\hd{Cost of the last bad interval.}
On paths good throughout from $t_0$, use \eqref{eq:qprop} with
$n=t_0$. By \eqref{eq:qlap} and \eqref{eq:qton},
\[
   \E[A_{t_0}\ind\{t_0\text{ good}\}]
     \le(1+O_\eta(R_0^{-1/2}))\int_{I(4\eta)}\frac{\dd\theta}{\theta}.
\]
For the other paths let $[t_j,t_{j+1})$ be the last interval with
a bad date. Use \eqref{eq:qprop} starting at $n=t_{j+1}$. We claim
\begin{equation}
 \E[A_n\ind\{n\text{ good},\ \text{some bad date in }[t_j,n)\}]
       \le K_\eta\exp(-c_\eta 2^{j/2}R_0).
 \label{eq:qbad}
\end{equation}
To prove this, bound $A_n$ by a constant times $M_n(I(4\eta))$
on good states and use \eqref{eq:qton}. The size bounds on $s_t$
can fail with probability at most $K e^{-c r_{t_j}}$ under any
of these tilted laws. If a slope leaves $I(v_j)$ while the slope
at $n$ belongs to $I(v_{j+1})$, one of the two slopes differs from
the fixed parameter by at least $(v_j-v_{j+1})/2$. Use
\eqref{eq:qconc} with this threshold and $r_{t_j}\ge2^j R_0$.
This proves \eqref{eq:qbad}. The shrinking margins avoid any
assumption that a path entering the good set was always near its
eventual slope.

After division by $H^{-\beta}$ the errors from these paths are
bounded by a constant times the sum of the right sides of
\eqref{eq:qbad} multiplied by $(2^{j+1}(R_0+1))^{ab}$. The sum
vanishes uniformly as $R_0\to\infty$ by $ab\le1$. In the all-good
term $r_{t_0}^{ab}\to1$ at fixed $R_0$. Using \eqref{eq:qtail},
then letting $R_0\to\infty$, $\omega\downarrow0$ and $\eta\downarrow0$,
gives
\begin{equation}
             \limsup\sup_\sigma
      \frac{P(\mathcal A)}{N_T^* H^{-\beta}}\le C\log B.
 \label{eq:qup}
\end{equation}

\subsection{One policy for the full lower bound}

Take $\eta>0$ small enough that $J(v)=[1/B+v,1-v]$ has nonempty
interior for $v=4\eta$. Fix $R_0,s_0$ as above. Choose
$\sigma_i=1$ for $i\le t_0$. At later dates use the following
rule on the positive branch, projecting any proposed scale onto
$[1,B]$:
\begin{equation}
 \sigma_{t+1}=
 \begin{cases}
  1/\theta_t,&t_0\le t<m,\\
  \sqrt{1-2b^2 f_-'(G_t/d_t)}/\theta_t,&m\le t<\tau .
 \end{cases}
 \label{eq:qpolicy}
\end{equation}
Use scale one if an expression is undefined. Finish with
\eqref{eq:qfinal}. Use $|\theta_t|$ in place of $\theta_t$ on the
negative branch so that changing all signs leaves the policy
unchanged. We work with positive slopes throughout the proof.
Fix $\rho>0$ sufficiently small in terms of $\eta$ that the second
choice lies in $[1,B]$ for $\theta_t\in J(\eta)$ and
$|G_t|/d_t\le\rho$, and that the terminal lower estimate applies
on the same states. It suffices to take $\rho<1/2$ with
\[
 \rho+3\rho^2/2<\min\{1-(1-\eta)^2,B^2(1/B+\eta)^2-1\}.
\]

\hd{Initial weight.}
Use the initial set $\mathcal I_0$ where
$\theta_{t_0}\in J(3\eta)$ and
$\kappa_0 r_{t_0}\le s_{t_0}\le K_0 r_{t_0}$ for sufficiently
small $\kappa_0>0$ and large $K_0$. For all large $R_0$,
\begin{equation}
 \liminf_{H\to\infty}\E[A_{t_0}\ind_{\mathcal I_0}]
      \ge (1-o_{R_0}(1))\int_{J(4\eta)}\frac{\dd\theta}{\theta}
 \label{eq:qstart}
\end{equation}
where $o_{R_0}(1)\to0$ as $R_0\to\infty$. Indeed on $\mathcal I_0$
use \eqref{eq:qlap} with $I=J(2\eta)$ and restrict the integral in
\eqref{eq:qton} to $J(4\eta)$. For these fixed parameters
$\mathcal P_{t_0}=O(a R_0)$ and the complement of the initial set
has weighted probability $O(e^{-c_\eta R_0})$ by
\eqref{eq:qconc} and the size bounds.

\hd{Probability laws for the comparison.}
During $t_0\le t<m$ keep the first choice of \eqref{eq:qpolicy}
while
\begin{equation}
 \theta_t\in J(2\eta),\qquad
       \kappa_2 r_t\le s_t\le K_2 r_t ,
 \label{eq:qearlyregion}
\end{equation}
where $\kappa_2<\min(\kappa_0,1)/2$ and
$K_2>2\max(K_0,1)$. Require the region up through $m$ inclusive
and take $R_0>2/\kappa_2$. During $m\le t\le\tau$ require
\begin{equation}
       \theta_t\in J(\eta),\qquad |G_t|\le\rho d_t.
 \label{eq:qlateregion}
\end{equation}
In particular $s_t$ is comparable to $H$ in the latter region.
These restrictions specify the paths used for a lower bound.
They are not extra data supplied to the policy.

At an admissible state normalize the following positive one-step
weights to have conditional integral one, stopping their use at the
first failed restriction:
\[
 \frac{A_{t+1}}{A_t}\ind_{\mathcal J_s}
 \begin{cases}
   (s_{t+1}/s_t)^{ab},&t<m,\\[2pt]
   V_-(d_{t+1},G_{t+1})/V_-(d_t,G_t),&m\le t<\tau .
 \end{cases}
\]
Use the original transition thereafter. Denote these probability
transitions by $\mathbb Q$ and their conditional expectation by
$\E_t^{\mathbb Q}$. This prescription defines a change of law by
successive normalized factors and only uses the currently observed
state, including in models with additional randomization.
The product of the removed normalizing constants on paths satisfying
both restrictions is at least $\exp(-K/R_0-o(1))$ by
\eqref{eq:qearly} at $z=1$ and Lemma~\ref{lem:qpot} at the selected
$u$. We now prove that these paths carry nearly all the probability
under $\mathbb Q$.

\hd{Bounds for the new transitions.}
With $\Delta=G_{t+1}-G_t$, on the first region we have
\begin{align}
 |\E_t^{\mathbb Q}\Delta|&\le K a/s,&
 \E_t^{\mathbb Q}\Delta^2&\le K a,\nonumber\\
 |\E_t^{\mathbb Q}(\theta_{t+1}-\theta_t)|&\le K a/s^2,&
 \E_t^{\mathbb Q}(\theta_{t+1}-\theta_t)^2&\le K a/s^2.
 \label{eq:qfirstmom}
\end{align}
Indeed the new conditional law is proportional to the law $\E_1$
with relative weight $R_s(s'/s)^{ab}\ind_{\mathcal J_s}$.
On the restriction this weight differs from one by at most
$K |J|e^{K J^2}/s$. Use \eqref{eq:qone}, $\E_1 F=0$,
$\E_1(J-J^2)=0$ and the normal moment bounds, expanding
$1/(s+J^2)=1/s+O(J^2/s^2)$. The omitted normal tails are
exponentially small.

In the second region, with $y=G_t/d_t$ and $u=-2b^2 f_-'(y)$,
\begin{align}
 \E_t^{\mathbb Q}\Delta
      &= a b^2 u + O(a^2 |y|+a^2/d_t+a/s),&
 \E_t^{\mathbb Q}\Delta^2&\le K a,\nonumber\\
 |\E_t^{\mathbb Q}(\theta_{t+1}-\theta_t)|
      &\le K(a^2/s+a/s^2),&
 \E_t^{\mathbb Q}(\theta_{t+1}-\theta_t)^2&\le K a/s^2.
 \label{eq:qsecondmom}
\end{align}
To see this, after dropping a constant independent of the increment,
the additional multiplier beyond $R_s$ under $\E_z$ is
$V_-(d_t-a,G_t+\Delta)/V_-(d_t-a,G_t)$. Its difference from one
is bounded by
\[
       K a\bigl(|y||\Delta|+\Delta^2/d_t\bigr)e^{K a|\Delta|}
\]
by the slope and second derivative bounds on $f_-$. Multiplying
this by $|\Delta|$ and integrating costs at most
$K(a^2|y|+a^{5/2}/d_t)$, and the effect of the normalizing
denominator satisfies the same bound for the mean. The $R_s$
correction and $\E_z E_s$ cost $O(a/s)$. For the slope increment
use also $\E_z(J-J^2)=O(a^2 |u|)$ from \eqref{eq:qmeans}.
These estimates give \eqref{eq:qsecondmom} by \eqref{eq:qF} and
$|u|\le K|y|$. In particular, for all large $H$,
\begin{equation}
 \E_t^{\mathbb Q} G_{t+1}^2
             \le (1-3a/(2d_t))G_t^2+K a .
 \label{eq:qcontraction}
\end{equation}
Indeed $u=-y-\tfrac32 y|y|$ in this region, so the drift term in
the square has leading upper bound $-2a b^2 G_t^2/d_t$.
More explicitly the conditional second moment is at most
\[
  \left(1-(2b^2-Ka)\frac a{d_t}\right)G_t^2+
        K\left(a+\frac{a^2|G_t|}{d_t}+\frac{a|G_t|}{s_t}\right).
\]
Here the error from the $O(a^2|y|)$ part of the drift is included
in the coefficient of $G_t^2$. The additive terms are $O(a)$ by
$|G_t|\le\rho d_t$ and bounded $d_t/s_t$, and $2b^2-Ka\ge3/2$
eventually.

\hd{Staying in the two regions.}
All probabilities in this step are conditional on any starting
history in $\mathcal I_0$. In the first part the probability of ever
leaving \eqref{eq:qearlyregion} through $m$ is $O_\eta(1/R_0)$.
For the slope, total absolute drift and total conditional variance
up to stopping are at most $K\sum_{t\ge t_0}a/r_t^2\le K'/R_0$.
Apply the maximal inequality with the initial margin $\eta$.
For $s_t$, the deterministic comparison
$s_{t_0}+r_t-r_{t_0}$ lies inside the required interval with
margins at least $c r_t$. The additional drift is bounded until
stopping by $K(1+\log(r_t/r_{t_0}))$ by \eqref{eq:qfirstmom}.
The stopped martingale part has maximal second moment at most $K w$
up to $r_t\le2w$. Summing the failure bounds $K/w$ over
$w=2^j R_0$ proves the assertion. With $\mathcal D_1$ denoting
success through $m$, these same estimates give
\[
       \E^{\mathbb Q}[\ind_{\mathcal D_1}G_m^2]
              \le K(H+R_0^2+\log^2 H)\le K' H
\]
for fixed $R_0$ and all sufficiently large $H$. Thus on $\mathcal D_1$
failure to enter the second region at $m$ costs $O_\rho(1/H)$.

In the second part the slope has stopped absolute drift sum
$O(a+1/H)$ and stopped variance sum $O(1/H)$, so it leaves its
larger interval with probability $o(1)$ before any other failure.
Let $\mathcal D_t$ denote success through date $t$ in all applicable
restrictions, $t\ge m$. Induction using \eqref{eq:qcontraction}
gives $\E^{\mathbb Q}[\ind_{\mathcal D_t}G_t^2]\le K d_t$.
Indeed $d_{t+1}=d_t-a$, so the slack $K a/2$ absorbs the additive
term for large enough $K$. Group the dates in blocks where $d_t$
lies in $[w,2w]$, $w=2^j d_f$. On success at the beginning of such
a block, stop at the first failure or the end of the block.
The expected stopped square, multiplied by the indicator of initial
success in that block, is at most $K'w$ by the preceding bound and
\eqref{eq:qcontraction} with its negative term omitted. Include the
step into the next block if needed, for which $d_t\ge w-a$.
A failure of the $G$ restriction costs probability at most
$K''/(\rho^2 w)$ in the block. Summing gives, uniformly in the
allowed starting histories,
\[
    \mathbb Q(\mathcal D_\tau)\ge
          1-K_\eta/R_0-K_\rho/d_f-o(1).
\]
For any fixed large $M_0$ we can additionally require
$G_m^2\le M_0 H$ at a cost at most $K/M_0$.

\hd{Returning to the original law.}
On this restricted event the inverse of the product of comparison
factors is
\[
       (s_{t_0}/s_m)^{ab}
                 \frac{V_-(d_m,G_m)}{V_-(d_f,G_\tau)}
                   \ \ge\ (1-o(1))H^{-\beta}.
\]
Indeed $s_{t_0}\ge\kappa_0 R_0$, $s_m\le K_2 H$,
$V_-(d_f,G_\tau)\le1$ and
$a d_m f_-(G_m/d_m)=O(a M_0)=o(1)$.
Here $R_0,s_0,M_0$ are fixed as $H\to\infty$. Multiplying the
normalized transitions by their normalizing constants and these
inverse factors changes back to the original weight. Precisely,
let $E$ require the regions, midpoint bound and every $\mathcal J_s$
up to $\tau$. The step restrictions hold with probability one while
active under $\mathbb Q$. For the comparison factors $P_t$ in braces,
removed normalizers $c_t$, and nonnegative $\mathcal F_\tau$-measurable
$Y$,
\[
 \E[(A_\tau/A_{t_0})Y\ind_E\mid\mathcal F_{t_0}]
    =\E^{\mathbb Q}\left[Y\ind_E\prod_{t=t_0}^{\tau-1}
                  (c_t/P_t)\,\middle|\,\mathcal F_{t_0}\right].
\]
All stopped moment bounds include the transition into a failed
state, conditioning only on the preceding admissible state.
Combine the preceding
bounds, \eqref{eq:qstart}, the lower terminal estimate
\eqref{eq:qtermlower} with $D_T^*\le L$, and \eqref{eq:qtail}.
First take the limit inferior for $H\to\infty$, then let
$R_0,M_0,s_0$ tend to infinity, followed by $e\downarrow0$,
$\delta\downarrow0$, and $\eta\downarrow0$.
This gives the positive-tail lower bound $C\log B$ in the
normalization of \eqref{eq:qup}. The same rule attains both tails by
symmetry. Reversing signs also applies \eqref{eq:qup} separately to
the negative tail. A single sequence of policies results by
choosing deterministic tuning constants in this order to within
successively smaller tolerances, then taking the corresponding
horizon cutoffs increasing. This proves Theorem~\ref{thm:quad}.

\subpage{The earlier loss for policies using just two scales}

Let $\sup_{\rm end}$ restrict each scale to $\{1,B\}$ and put
$J_B(\theta)=(1-\theta^2)(B^2\theta^2-1)$.

\begin{corollary}[Two extreme scales]\label{cor:qend}
If $a\to0$, $x\to\infty$ and $aH=x^4/T\to c_*<\infty$, then
\begin{equation}
  \frac{\sup_{\rm end}P(U_T\ge x)}{2N_T^*}\ \longrightarrow\
     C\int_{1/B}^1 e^{-c_* J_B(\theta)/4}\frac{\dd\theta}{\theta}.
 \label{eq:qend}
\end{equation}
If $a\to0$ and $aH\to\infty$, the ratio on the left tends to zero.
\end{corollary}

\begin{proof}
Use the terminal localization above, retaining only the band
$\mathcal B=\{S_T>0,\ 0\le D_T^*\le L,\
1-\eta'\le R_T\le B^2(1+\eta')\}$. By \eqref{eq:qton},
\eqref{eq:qlap} and \eqref{eq:qtail}, up to additive $o(1)$
the positive-tail probability divided by $N_T^*$ is
\[
 \int_{I(\eta)}\E^\theta[e^{-\mathcal P_T}
            g(D_T^*)\ind_{\mathcal B}]\frac{\dd\theta}{\theta}.
\]
At fixed parameter the two possible values of $q_i=\theta^2\sigma_i^2$
give the identity
\[
 \frac1H\sum_i a(q_i-1)^2
     =J_B(\theta)+(\theta^2+B^2\theta^2-2)
                              \frac1H\sum_i a(q_i-1).
\]
Under $P^\theta$, $Z_T$ and $Q_T$ both equal
$\sum_i aq_i+O_{\Pp}(\sqrt H+aH)$ by \eqref{eq:qmeans}.
As $s_T=Z_T^2/Q_T$, on $\mathcal B$ this gives
$H^{-1}\sum_i a(q_i-1)=o_{\Pp}(1)$ uniformly in policies and slopes.
Here a probability bound on $\mathcal B$ bounds the probability of
the exceptional set intersected with $\mathcal B$, without conditioning.
Consequently on $\mathcal B$,
$\mathcal P_T/(aH)=J_B(\theta)/4+o_{\Pp}(1)$.
For finite $c_*$ the weight in expectation can be replaced by
$e^{-c_* J_B(\theta)/4}$ with uniform additive error $o(1)$.
For infinite $c_*$ the integrand tends uniformly to zero on
$J(\eta)=[1/B+\eta,1-\eta]$, since $J_B$ is strictly positive there.
The region $I(\eta)\setminus J(\eta)$ costs $O(\eta)$ in all cases.

For clarity, under $P^\theta$ with a fixed parameter,
\eqref{eq:qnormal} holds in probability with $h=a\theta^2/b^2$.
Indeed $\max_{\tau\le t\le T}|\theta_t-\theta|=o_{\Pp}(1)$ by
\eqref{eq:qmeans}, the maximal inequality and $Q_\tau\ge cH$ with
probability tending to one. Uniformly on the last dates,
$s_t$ lies between positive multiples of $H$ with probability tending
to one. The calculation of \eqref{eq:qnormal} then applies with
$J=\sqrt a\,\theta_t\sigma_{t+1}\xi_{t+1}$ under the conditional
law \eqref{eq:qtilt} evaluated at $z=\theta\sigma_{t+1}$.
Replacing $\theta_t$ by $\theta$ in the coefficients costs
$o_{\Pp}(1)$ in total by the same drift and variance bounds, stopping
at the first slope deviation larger than a fixed tolerance and then
letting the tolerance tend to zero. Thus as before the upper terminal
expectation of $g$ has limit superior at most $C$. The lower limit
on $J(\eta)$ is at least $C$ in the ordered limits using
\eqref{eq:qfinal}, provided $G_\tau/d_f\to0$ in probability as
$H\to\infty$ then $s_0\to\infty$. The other restrictions defining
$\mathcal B$ cost $o(1)$ in the expectation of $g$ by the positive
drift of $Z_T$, $\E^\theta_{i-1}J_i^2$ in \eqref{eq:qmeans},
the variance bound for $Q$ and $e^{-L}\to0$.

For finite $c_*$ take $\sigma_1=1$ and use scale $B$ when $G_t<0$
and scale $1$ otherwise for $1\le t<\tau$. To check the sufficient
condition, put $F_t=2Z_t-Q_t-r_t$. Then
$G_t=F_t+W_t^2/Q_t$. On $J(\eta)$ the drift of $F$ is at least
$c_0a$ with scale $B$ and at most $-c_0a$ with scale one by
\eqref{eq:qF}, for some $c_0>0$. Its absolute value is always
bounded by $K a$, and the exponential moments of the centered
increment at $\pm v$ are at most $e^{K v^2 a}$ for small fixed $v$.
On $W_t^2/Q_t\le M_0$ this gives
\[
 \E_t^\theta\cosh(vF_{t+1})\le
          (1-c_1 a)\cosh(v F_t)+K_{M_0}a,\qquad 1\le t<\tau,
\]
with $c_1>0$ independent of $M_0$. Indeed, for
$|F_t|>M_0+1+2/v$ the drift points towards zero, and the absolute
derivative of $\log\cosh(vy)$ along that shift is at least $v/2$.
Choose $v$ small so the drift dominates the exponential moment
correction. On the remaining bounded interval the change is $O_{M_0}(a)$.

For $n=\lfloor\gamma T\rfloor$, iteration without drift control
gives $\E^\theta\cosh(v F_n)\le e^{K_3\gamma H}$. Choose
$\gamma<1/4$ with $K_3\gamma<c_1/4$. As $aH$ remains bounded,
$\max_{t\le T}|W_t|=O_{\Pp}(\sqrt H)$ by the maximal inequality and
\eqref{eq:qmeans}, and $Q_n\ge c_\gamma H$ with probability tending
to one. Thus $\max_{n\le t\le\tau} W_t^2/Q_t$ is tight uniformly in
fixed $s_0$. Iterate the last display with the indicator of all
$W_j^2/Q_j\le M_0$ for $n\le j\le t$, bounding the next indicator by
the current one. At $\tau$ the truncated expectation is at most
$e^{-c_1a(\tau-n)+K_3\gamma H}+K_{M_0}/c_1$.
The first term tends to zero at each fixed $s_0$. Choose $M_0$
large and then a large cutoff for $|F_\tau|$. This proves tightness
of $G_\tau$ in the successive limits, as required. Integrating over
$J(\eta)$ and sending $\eta$ to zero gives the lower bound.
The policy attains both tails by sign symmetry.
\end{proof}

The right side of \eqref{eq:qend} is strictly smaller than $C\log B$
for every $c_*>0$. Thus restricting the scales to the two extremes
changes the leading Student coefficient when $x^4/T$ is of order
one. With the full interval available, that transition occurs at
$x^2\log(x^2)/T$ of order one.

\hd{Any fixed finite set of scales.}
For $aH\to\infty$ even the ratio to the unrestricted optimum tends
to zero for any fixed finite nonempty menu $E\subset[1,B]$. To see
this, on the retained $R_T$ interval used for \eqref{eq:qup},
monotonicity in $S_T$ and \eqref{eq:qlap} at $D_T^*=0$ give
$N_T^* M_T(I(\eta))\ge c$ on the entire positive tail. Pathwise,
\[
 \mathcal P_T\ge c aH\,\min_{v\in E}|\theta-1/v|^2
\]
since $|\theta^2v^2-1|=v(1+\theta v)|\theta-1/v|$.
Apply \eqref{eq:qton} and integrate the sum of the $|E|$ resulting
Gaussian bounds. Reflecting gives
\[
 \frac{\sup_{\sigma_i\in E}P(U_T\ge x)}{2N_T^*}
       \le K\,|E|/\sqrt{aH}+O(e^{-cT}).
\]
For $aH\le\sqrt H$ one has $\beta\log H=o(1)$.
For $aH>\sqrt H$ one has $1/\sqrt{aH}\le H^{-1/4}$ and $\beta=o(1)$.
Thus for fixed menu size the right side is $o(H^{-\beta})$ even
when $H^{-\beta}$ itself goes to zero.

\secpage{A uniform ceiling and the sharp penalty at any dimension}
\label{app:uniform}

The worst relative error need not occur at the smallest nominal level.
In this appendix $B>1$ is fixed. Set
\[
 F_T(v)=\sup_\sigma P(p_T\le v),\qquad h_T=\frac{T}{4\log T}.
\]
For dimension $m$ define
\[
 w_{m,T}=\min\{\log m,h_T\},\qquad
 P_{m,T}=w_{m,T}\exp(-w_{m,T}/h_T).
\]
The supremum is over the full interval of scales. The constant $A_B$
is as in \eqref{eq:student}.

\begin{theorem}[Maximum distortion of nominal size]\label{thm:ceiling}
As $T\to\infty$,
\begin{equation}
    \sup_{0<v<1}\frac{F_T(v)}{v}\ \sim\ \frac{A_B T}{4e\log T}.
    \label{eq:ceiling}
\end{equation}
A sequence of levels attains this asymptote if and only if
$\log(1/v)\sim h_T$.
For any $m,T\to\infty$, without a restriction on their relative growth,
\begin{equation}
     \sup_{v\ge 1/m,\ v<1}\frac{F_T(v)}{v}
                        \sim A_B P_{m,T}.
    \label{eq:restricted}
\end{equation}
\end{theorem}

The proof needs an estimate outside the range of
Theorem~\ref{thm:quad}. When $x$ approaches $\sqrt T$, the reference
probability can be smaller than $e^{-cT}$ for every constant $c$.
Consequently discarding an event of exponentially small probability
without a relative error bound would be insufficient.

\begin{lemma}[Quantiles near the end of the support]\label{lem:cone}
Fix $\epsilon\in(0,1)$. There exists $\gamma>0$ depending on
$B,\epsilon$ such that, uniformly for $\epsilon\le a=x^2/T<1$,
\[
 \frac{\sup_\sigma P(U_T\ge x)}
             {P_{\rm iid}(U_T\ge x)}= O(T^{1-\gamma}).
\]
The denominator uses independent standard normals.
\end{lemma}

\begin{proof}
Retain $b=1-a$, $H=x^2$, $D_T^*=(s_T-H)/(2b)$ and the exact identities
in \eqref{eq:qtilt}--\eqref{eq:qton}. The parameter $b$ may now be
arbitrarily small. Write $\nu=x b^{(T-1)/2}/\sqrt{2\pi}$. The density
calculation after Theorem~\ref{thm:quad} gives
\[
       P_{\rm iid}(U_T\ge x)=(1+o(1))\,2\nu/H,
\]
uniformly, since the relative remainder is at most $T/((T-1)x^2)$.
We bound the positive tail. The joint density of $(X_1,\ldots,X_T)$
is bounded by $B^T$ times that for independent $N(0,B^2)$ observations.
Indeed each conditional density given the smaller observed history
is a mixture with that one-step bound. Under the comparison law radius
and direction are independent, and the tail is a cone. We may therefore
restrict $R_T$ to a fixed interval $[r_-,r_+]\subset(0,\infty)$ at a cost
at most $e^{-T}P_{\rm iid}(U_T\ge x)$. Choose the interval so that
$B^T P(B^2\chi_T^2/T\notin[r_-,r_+])\le e^{-T}$, possible for large
$T$ by the exponential moment $(1-2t)^{-T/2}$ at positive and
negative $t$.

On this interval choose a fixed compact $I\subset(0,\infty)$ with
$\theta_T=\sqrt{s_T/(H R_T)}$ in its interior by a fixed margin for
$S_T>0$, $s_T\ge H$. This is possible since $s_T\le T$.
Completing the square as in \eqref{eq:qlap} and integrating just
$|w|\le1$ yields
\[
 M_T(I)\ \ge\ c A_T
       = c\,\nu^{-1}\sqrt{H/s_T}\, e^{D_T^*}
       \ \ge\ c'\nu^{-1} e^{D_T^*}.
\]
Thus $D_T^*>\log T$ contributes $O(\nu/T)$ by \eqref{eq:qton}.
For the band $\mathcal D=\{0\le D_T^*\le\log T\}$ it suffices to show
a polynomial saving in $\E^\theta[e^{-\mathcal P_T}\ind_{\mathcal D}]$,
uniformly on $I$.

\hd{A change to an independent law.}
For fixed $\theta$, under $P^\theta$ the next
$J_i=\sqrt a\,\theta\sigma_i\xi_i$ has conditional law
$N(aq_i/D_i',abq_i/D_i')$, where $D_i'=b+aq_i$. Define $P^\circ$
by successively replacing each such normal density by $N(a,ab)$,
leaving the other randomness under the successive density changes.
The $J_i$ are then independent. For the standardized variable
$(J_i-a)/\sqrt{ab}$ the ratio $\Lambda_i$ of the former to the
latter density compares $N(\zeta_i,v_i)$ with $N(0,1)$, where
\[
   \zeta_i=\frac{\sqrt{ab}(q_i-1)}{D_i'},\qquad
   v_i=\frac{q_i}{D_i'} .
\]
The variances are in a fixed compact subset of $(0,\infty)$.
Also $|\zeta_i|+|v_i-1|\le K|q_i-1|$.
For $r>1$ sufficiently close to one, normal integration gives
\[
 \log \E^\circ_{i-1}\Lambda_i^r
   =-\frac{r-1}{2}\log v_i-\frac12\log(r-(r-1)v_i)
       +\frac{r(r-1)\zeta_i^2}{2(r-(r-1)v_i)}
   \le K(r-1)(q_i-1)^2 .
\]
Indeed the first two terms and their first derivative in $v_i$ vanish
at one, with second derivative bounded in absolute value by $K(r-1)$
on the compact interval enlarged to contain one. The denominator is
bounded below for these $r$. Since $p(q_i-1)\ge c_\epsilon(q_i-1)^2$
by its integral formula, fix $r>1$ so small in excess of one that
$\E^\circ_{i-1}[\Lambda_i^r e^{-r p(q_i-1)}]\le1$. Iterating and
using H\"older's inequality gives
\[
 \E^\theta[e^{-\mathcal P_T}\ind_{\mathcal D}]
 \le P^\circ(\mathcal D)^{1-1/r}.
\]

\hd{Width of the band.}
Under $P^\circ$ and conditional on $\bar J=T^{-1}\sum_i J_i$,
$Y=\sum_i(J_i-\bar J)^2/(ab)$ is chi-square with $T-1$ degrees
of freedom, by orthogonal rotation. Since
\[
        s_T=\frac{T\bar J^2}{\bar J^2+abY/T},
\]
the band confines $Y$ to an interval of length at most
$2\bar J^2\log T/a^3$, by differentiating
$Y=T\bar J^2(T/s_T-1)/(ab)$ on $s_T\ge aT$.
The chi-square density is bounded by $K/\sqrt T$. For instance, its
logarithm has zero derivative at $T-3$ and second derivative bounded
in absolute value by $K/T$ within $\sqrt T$ of this mode. Integrating
there proves the bound. As $\E^\circ\bar J^2=a^2+ab/T\le 2$,
$P^\circ(\mathcal D)\le K_\epsilon\log T/\sqrt T$.
Integrate over $I$, reflect signs and divide by the reference
probability. Any $0<\gamma<(1-1/r)/2$ works.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ceiling}]
It suffices to check arbitrary sequences of levels. Write $D=\log(1/v)$.
Bounded $D$ gives bounded inflation. If $D/T$ is bounded below by a
positive constant the reference quantile has $x^2/T$ bounded away
from zero. Otherwise along a subsequence $x\to\infty$, $x^2/T\to0$
and the reference density calculation would give $D\sim x^2/2$.
Lemma~\ref{lem:cone} therefore gives $o(h_T)$ in this range.

For $D\to\infty$ and $D=o(T)$ use \eqref{eq:quadstudent}. The ratio
$F_T(v)/(A_B v)$ is asymptotic to
\[
         D\exp\{-(4+o(1)) D\log D/T\}.
\]
If $D/h_T$ tends to a finite positive $z$, division by $h_T$ gives
$ze^{-z}$ in the limit. For $D/h_T\to0$ the normalized limit is zero
and the unnormalized expression is asymptotic to $D$. For
$D/h_T\to\infty$ the normalized limit is again zero, since
$\log D/\log T\to1$. These subsequence bounds and the unique maximum
at $z=1$ prove \eqref{eq:ceiling} and the characterization. Restricting
$D\le\log m$ gives \eqref{eq:restricted} by the same argument, using
$D=w_{m,T}$ for attainment. In particular if $\log m=o(h_T)$ the
expression is $(1+o(1))D$ along every diverging allowed sequence.
\end{proof}

\begin{corollary}[Linear step-up at all growth rates]\label{cor:arbitrary}
Take the independence and alternative assumptions of
Theorem~\ref{thm:ind}, with fixed $q\in(0,1)$ and $d_m\ge1$.
For arbitrary $m,T\to\infty$, if
$d_m/P_{m,T}\to c\in(0,\infty)$, then
\[
          \sup\FDR\ \longrightarrow\ \min(1,q A_B/c).
\]
With only nulls the limit is one if $q A_B/c>1$, and also whenever
$d_m=o(P_{m,T})$.
\end{corollary}

\begin{proof}
For the upper bound apply \eqref{eq:restricted} with $m$ replaced by
$\lceil md_m/q\rceil$. The change in $\log m$ is $O(1+\log w_{m,T})$
and the equivalent $P_{m,T}$ is unchanged up to a factor $1+o(1)$.
Thus $F_T(t_k)\le(qA_B/c+o(1))k/m$ uniformly. Apply the leave-one-out
argument in Theorem~\ref{thm:ind}.

For both lower bounds set $w=w_{m,T}$ and
$k=\lceil m\exp(-w+\sqrt w)\rceil$. Then $k\to\infty$, $k/m\to0$,
and
\[
 D=\log(1/t_k)=w-\sqrt w+\log(d_m/q)+O(e^{-\sqrt w}).
\]
Consequently $D\sim w$ and $4D\log D/T=w/h_T+o(1)$,
since $(w/T)\log(T/w)\to0$. The preceding asymptotics give
$F_T(t_k)\sim A_B t_k P_{m,T}$. With $m-O(k)$ independent null paths
using one policy tuned to that rank, the expected number of hits
divided by $k$ tends to $q A_B/c$, or diverges if $d_m=o(P_{m,T})$.
The variance is at most the expectation. The concentration and
zero-valued alternative construction in Theorem~\ref{thm:ind} now
give the claims.
\end{proof}

\hd{A separation between global and mixed nulls.}
If $\log m/h_T\to\infty$ and $\rho=q A_B/c<1$ for $0<c<\infty$,
the all-null supremum in fact tends to zero. For each fixed $k$,
$\log(1/t_k)/h_T\to\infty$, so the proof of Theorem~\ref{thm:ceiling}
gives $mF_T(t_k)=o(1)$. This handles any fixed number of initial ranks.
For the remaining ranks choose $\rho'\in(\rho,1)$. Uniformly in $k$
the expected number of hits is eventually at most $\rho'k$. By
independence the probability of a crossing at rank $k$ is at most
$\exp\{-k(\rho'-1-\log\rho')\}$, by the exponential moment bound
for a sum of indicators with tilt $-\log\rho'$. The sum over $k$ beyond
a fixed cutoff tends to zero as the cutoff increases. This proves the
separation from the mixed-null supremum $\rho$.

At moderate dimensions the largest relative error occurs at levels
on the logarithmic scale of the first rank. For $\log m\gg h_T$,
the proof instead targets a growing rank with
$\log(m/k)\sim h_T$. A single-cutoff Bonferroni test cannot choose
this rank. The extra freedom comes from the step-up rule, even though
the cause of the distortion remains the individual reference law.

\secpage{The rank effect when every strategy is null}\label{app:global}
At a single cutoff one can choose a policy specifically to maximize
that tail. BH examines many cutoffs on the same path. We quantify the
cost of using one policy for all the ranks. Throughout this appendix the
null $p$-values are independent, and $m,T\to\infty$. Put
\[
 \frac{d_m}{P_{m,T}}\to c\in(0,\infty),\qquad
 \rho=\frac{qA_B}c,\qquad
 \frac{\log m}{h_T}\to z\in[0,\infty],\qquad
 \lambda=\rho L(z),
\]
where $L(z)=1$ for $z\le1$, $L(z)=ze^{1-z}$ for $1<z<\infty$
and $L(\infty)=0$. This use of $L$ is local to the appendix.
For each fixed $j\ge1$,
\begin{equation}
     m F_T(t_j)\longrightarrow \lambda j,\qquad
     t_j=qj/(md_m).
 \label{eq:firstlevels}
\end{equation}
Indeed $\log(1/t_j)\sim\log m$ and the proof of
Theorem~\ref{thm:ceiling} gives exactly this ratio.

\begin{theorem}[Cost of sharing a null policy across ranks]\label{thm:global}
Suppose $\rho<1$. The all-null supremum of FDR tends to a limit
$\mathcal R_B(\lambda)$ specified by \eqref{eq:poisson} below. For
$\lambda>0$ it satisfies the strict inequalities
\[
         1-e^{-\lambda}<\mathcal R_B(\lambda)<\lambda.
\]
For $\lambda=0$ it is zero. In particular in the range $z\le1$,
the worst all-null probability strictly exceeds that for the
first rank and is strictly smaller than the worst FDR allowing
arbitrary alternatives.
\end{theorem}

For $\rho>1$ the all-null limit is one by Corollary~\ref{cor:arbitrary}.
At $\rho=1$ the first-order penalty assumption alone does not
determine a limit in general. For example, along $T=n$,
$m=\lceil e^n\rceil$, use penalties
$(qA_B+1/j)P_{m,T}$ or $(qA_B-1/j)P_{m,T}$ for sufficiently large
$j$. At each fixed $j$ the respective limits are zero and one.
Choose increasing $n_j$ with both errors below $1/j$. The two
diagonal sequences meet the same first-order assumption.

\subsection{A normal experiment for several cutoffs}
Write $g_j(y)=j g(y+\log j)$, with $g$ as in Section~\ref{sec:terminal}.
For fixed $J$ and weights $c_j\ge0$ put $f=\sum_{j=1}^J c_jg_j$.
For a bounded Borel payoff $l$ define
\[
 (\mathcal L_h l)(y)=\sup_{1\le v\le B^2}\E l(y+vh/2+\sqrt{vh}\,N),
 \quad
 M_l(t)=\sup_{\pi,y}(\mathcal L_{h_1}\cdots\mathcal L_{h_n}l)(y),
 \quad
 \Theta(l)=\lim_{t\to\infty} M_l(t).
\]
Here $N$ is standard normal and $\pi$ ranges over all finite deterministic
partitions of duration $t$ with positive step lengths $h_1,\ldots,h_n$.
The compositions give precisely the best expected payoff with the
predictable choices in Lemma~\ref{lem:steps}, now with variable step
length. This follows by backward conditioning. Normal convolution is
continuous in state and decision for each positive step, by continuity
of the densities in $L^1$. The first near-maximizer in a countable
dense decision set is measurable. Refining a partition cannot decrease
the value, since one can keep a choice fixed over a subdivided step.
Splitting off time at the beginning shows that $M_l$ is nonincreasing.
It follows that $\Theta$ exists and is invariant under spatial translation
of the payoff. It is monotone and positively homogeneous.

\hd{Uniform access to an interval.}
For total duration in $[t_-,t_+]\subset(0,\infty)$ and bounded initial
point, any policy has probability bounded below by a positive constant
of ending in an interval of fixed positive width with bounded center.
To see this, realize the normal transitions as increments of
$W_s+s/2$ over successively chosen durations $v h$ for standard Brownian
motion $W$. For a policy based on finitely many grid observations this
uses only fresh increments. More explicitly, the end of a step is a
bounded stopping time, since its duration is known at its start.
The fresh-increment property follows by rounding the stopping time up
on dyadic grids and using path continuity and independence at each
possible rounded time. Alternatively it suffices to use Markov policies
by backward conditioning for the indicator of missing the interval. The random total
duration lies in $[t_-,B^2t_+]$. Starting from any point in the given
compact set, the drifted Brownian path has positive probability of
remaining in the prescribed interval throughout this deterministic
range. At $t_-$ ask for the middle quarter. Subdivide the remainder
into sufficiently short equal pieces, requiring a return to the middle
quarter and no exit on each piece. Uniformly on the middle quarter the
first probability is bounded away from zero by normal integration and
the exit probability tends uniformly to zero by the maximal inequality.
The finite product gives the assertion.

\begin{lemma}[Attaining the terminal value]\label{lem:flat}
For bounded nonnegative Lipschitz $l$, let $h\downarrow0$, $nh\to\infty$
and $-y/(nh)$ stay in a compact subinterval of $(1/2,B^2/2)$.
Then $\mathcal L_h^n l(y)\to\Theta(l)$ uniformly in such starting points.
The same conclusion holds for the supremum over terminal policies
in the actual terminal comparison in
\eqref{eq:qnormal}, in its successive limits, with observed states
and with the lower starting restrictions of \eqref{eq:qtermlower}.
\end{lemma}

\begin{proof}
The upper bound follows from $M_l(nh)$. For any prescribed $R$ and
$\varepsilon>0$, there is a finite partition of some duration $u$ with
value function at least $\Theta(l)-\varepsilon$ throughout an interval
$[y_*-R,y_*+R]$. Indeed choose $u$ large with $M_l(u)\le\Theta(l)+\delta$
and choose a partition of $1+u$ and starting point $y_*$ attaining
at least $\Theta(l)-\delta$. Insert a cut after one unit. The value
function of the remaining partition is bounded above by
$\Theta(l)+\delta$ and has the same Lipschitz bound as $l$, since
each operator preserves that bound. A deficit $\varepsilon$ anywhere in
the stated interval forces a deficit $\varepsilon/2$ on an interval
of fixed width there, extending the interval by one if necessary.
By uniform access, applied relative to $y_*$, this forces a loss
exceeding $2\delta$ for sufficiently small $\delta$. This proves
the claim, with the constant-payoff case immediate.

Round each step of this fixed partition to an integer multiple of $h$,
keeping its decisions constant across the substeps. The corresponding
value functions converge uniformly, by the Lipschitz bound and coupling
the two normals in each transition. Before these last steps steer from
$y$ towards $y_*$ along a straight line. Its speed stays in a fixed
compact subinterval of $(1/2,B^2/2)$ for all sufficiently large $nh$,
since the terminal partition and $y_*$ are fixed. Use $v=B^2$ below the
line and $v=1$ above. The tracking error $Z$ starts at zero and has
drift towards zero of magnitude at least $c h$ and at most $K h$
outside $[-1,1]$, with variance at most $B^2 h$. The same
$\cosh(\theta Z)$ calculation as in \eqref{eq:lyap} bounds its
expectation by a constant uniformly up to the start of the terminal
partition. Choose $R$ large using this bound, which depends on the
speed margin only, before fixing the partition and $y_*$. Then the
probability of missing the interval is arbitrarily small. This proves
attainment.

In \eqref{eq:qnormal} the effective duration is $n_fh=d_f\theta_\tau^2/b^2$
and the initial state is $(G_\tau-d_f)/(2b)$. The assumed slope and
small local margin (denoted by $\rho$ within Appendix~\ref{sec:quad})
in \eqref{eq:qlateregion} place the required speed in
the indicated compact interval, also after a bounded initial shift.
At $\tau$ freeze $h=a\theta_\tau^2/b^2$. For the fixed terminal
partition with lengths $\Delta_i$ use $n_i=\max(1,\floor{\Delta_i/h})$
steps each and reserve the first $n_f-\sum_i n_i$ for steering.
Set the scale to one if $h=0$ or the partition does not fit. Neither
exception occurs in the lower starting region for sufficiently large
$s_0$ then $H$. The rounded continuation functions are jointly Borel in
$h$ and the state by backward normal integration and the countable
decision set. Choose the first $\delta$-optimal member at each block
start. At fixed $s_0$ the maximum difference of the observed state and its
normal comparison tends to zero in probability, and lower-state
exit probability tends to zero. For steering, use the observed state.
After exit or a discrepancy above one, continue the auxiliary
comparison alone with exact steering or, in the last partition,
finish the current block and use near-optimal decisions at the normal
states thereafter. The actual policy always uses the observations. This costs a vanishing probability and gives the same
drift bound outside $[-1,1]$. During the fixed partition a decision
maximizing to within $\delta$ at the observed state loses at most
$\delta$ plus twice the Lipschitz constant times the discrepancy
at the corresponding normal state. Use the same decision through
each block. The loss vanishes by boundedness and then $\delta\downarrow0$.
All decisions are measurable using the initial terminal slope, the
current observations and fixed constants. For the upper bound Lipschitz
payoffs can again be evaluated on the normal comparison and the state
restriction then dropped. The weight replacement in the proof of
\eqref{eq:qnormal} applies throughout. This proves the assertion
as $H\to\infty$ followed by $s_0\to\infty$.
\end{proof}

\hd{Transfer to the Student probabilities.}
For $z<\infty$, one policy for each strategy faces the simultaneous
cutoffs
\begin{equation}
  \lim m\sup_\sigma\sum_{j=1}^J c_jP(p_T\le t_j)
                = \frac{\lambda}{C}\Theta(f).
 \label{eq:support}
\end{equation}
Here and below a limit without a subscript is along the stated sequences.
We give the details because optimizing each summand separately gives an
incorrect answer.

Take $x$ for level $t_1$ in Appendix~\ref{sec:quad}. Then $a\to0$.
By the reference density estimate there, changing $x^2$ to $x^2+2by$
multiplies the reference tail by $e^{-y}(1+o(1))$ for each bounded
$y$. Indeed the power of $b$ changes by a factor
$(1-2y/T)^{(T-1)/2}$ and the ratio of cutoffs tends to one.
Thus on the positive branch the $j$th event is
$D_T^*\ge-\log j+o(1)$. On the enlarged band
$-\log J-1\le D_T^*\le L$ the approximation \eqref{eq:qtail} is
still uniform. The payoff becomes
$f_H(y)=e^{-y}\sum_j c_j\ind\{y\ge-\log j+o(1)\}$.
For $\varepsilon>0$ define the bounded Lipschitz function
$l(y)=(2\varepsilon)^{-1}\int_{-\varepsilon}^{\varepsilon} f(y+s)\dd s$.
For all large $H$,
\[
    e^{-3\varepsilon}l(y-2\varepsilon)
          \le f_H(y)\le e^{3\varepsilon}l(y+2\varepsilon).
\]
The same bracketing holds for $f$, so
$e^{-3\varepsilon}\Theta(f)\le\Theta(l)\le e^{3\varepsilon}\Theta(f)$.

Apply the upper and lower estimates of Appendix~\ref{sec:quad}.
In the short terminal interval use Lemma~\ref{lem:flat} for these two
translated smooth payoffs. Division by $V_+(d_f,G_\tau)$ in the upper
bound is justified exactly as in \eqref{eq:qtermupper}, since both
translated functions are bounded by $K e^{-c|y|}$ for some $c>0$.
Omitting $D_T^*>L$ from the lower bound costs $O(e^{-L})$ at this
step. The localization of $R_T,\theta_T$ and the early and late
weight estimates use only the bounded payoff on the enlarged band
and the terminal comparison. In particular \eqref{eq:qprop} now
has constant $e^{3\varepsilon}\Theta(l)+\omega$ and the reversal of
normalized weights uses $e^{-3\varepsilon}\Theta(l)-\omega$ for
arbitrary $\omega>0$. The policy on the negative branch is the
reflection of that on the positive branch. The supremum, before
multiplication by $m$, divided by $2N_T^* H^{-\beta}\log B$ therefore
tends to $\Theta(f)$ after sending the tolerances to zero. For $f=g$
this also proves $\Theta(g)=C$ by Theorem~\ref{thm:quad}.
Equation~\eqref{eq:firstlevels} gives \eqref{eq:support}.

\subsection{Two terminal cutoffs cannot both be optimal}
We need two facts about the normal experiment:
\begin{equation}
  \Theta(g_1+g_2)<3C,\qquad
  \Theta(g_1+t g_2)\ge C+t(C+\epsilon_B)\quad(t>0)
  \label{eq:incompat}
\end{equation}
for some $\epsilon_B>0$.

First, a policy with expected $g_1$ bounded below by $C/2$ at a
duration exceeding three has a probability bounded away from zero of
being in a fixed compact interval when three time units remain.
Insert a partition point there if necessary. The remaining increment has
bounded second moment uniformly in the policy by the drift bound and
the sum of the conditional variances. Thus the future expectation of
$g_1$ vanishes uniformly at either spatial infinity. The same reasoning
applies to $g_1+g_2$. Given compact position, uniform access gives a
fixed positive probability of finishing strictly between $-\log2$ and
zero, where $g_2-g_1\ge1$. Elsewhere this difference is nonnegative.
Use policies approaching $M_{g_1}$ and let duration grow. This proves
the second assertion of \eqref{eq:incompat}.

For the first, consider any policy of expected $g_1+g_2$ at least $C/2$.
Bound each terminal payoff by
$e^{3\delta}j V(e,y+\log j+2\delta)/m_e(\delta)$, $j=1,2$, using
\eqref{eq:envelopes}. At remaining time $r$ the corresponding
continuation functions before the common multiplier are
\[
 W_j(r,y)=j V(e+r,y+\log j+2\delta+Br/2).
\]
When $1\le r\le2$, restrict attention to the interval
\[
    -\tfrac34\log2\le y+2\delta+Br/2\le-\tfrac14\log2 .
\]
On it the two maximizing choices are opposite. The two absolute
derivatives $|H_z|$ at their respective arguments are bounded below
by a positive constant by Lemma~\ref{lem:V}, uniformly in
$0<e,\delta\le1$. In the one-step expansion of Lemma~\ref{lem:steps}
the sum of the main terms for $W_1,W_2$ is therefore at most $-c h$
there, whatever the decision, and nonpositive elsewhere. For each such
remaining time the probability of the interval has a uniform positive
lower bound by compact position at time three remaining and uniform
access over durations in $[1,2]$.

To sum the losses, first fix total duration $u>3$, $e$ and $\delta$.
Refine the partition to include remaining times $1,2,3$ and to have
vanishing mesh. Keep the old decisions across all subdivisions, so
the old terminal law is unchanged. The sum of the absolute Taylor
errors tends to zero, being bounded by $K_{u,e}\sum_i h_i^{3/2}$.
Thus the original expectation is bounded above by
\[
 \frac{e^{3\delta}}{m_e(\delta)}
          \big(3\sup_w V(e+u,w)-c_B\big)
\]
with $c_B>0$ independent of $u,e,\delta$. Policies below the initial
$C/2$ requirement already satisfy the desired strict bound.
Send $u\to\infty$, $e\downarrow0$, then $\delta\downarrow0$.
This proves \eqref{eq:incompat}.

\subsection{The Poisson representation and the strict bounds}
\begin{proof}[Proof of Theorem~\ref{thm:global}]
For $\lambda=0$ the result follows from Appendix~\ref{app:uniform}.
Assume $\lambda>0$. Define a compact convex set $\mathcal C_J$ of
vectors $0=r_0\le r_1\le\cdots\le r_J$ by imposing all the inequalities
\[
       \sum_{j\le J}c_j r_j\le
              \frac{\lambda}{C}\Theta\left(\sum_{j\le J}c_jg_j\right)
             \qquad(c_j\ge0).
\]
In particular $r_j\le\lambda j$ by \eqref{eq:firstlevels}.
Let $N_1,\ldots,N_J$ be independent Poisson variables of respective
means $r_j-r_{j-1}$. The formula is
\begin{equation}
 \mathcal R_B(\lambda)=
    \lim_{J\to\infty}\max_{r\in\mathcal C_J}
       P_r\left(\exists j\le J:\sum_{i\le j}N_i\ge j\right).
 \label{eq:poisson}
\end{equation}

To justify it, let $\mathcal A_{m,T}$ be the closed convex hull of
the vectors $(mP(p_T\le t_j))_{j\le J}$ attainable with one path.
They are uniformly bounded by \eqref{eq:firstlevels}. Convex combinations
are obtained by initial randomization. For the average vector from
any $m$ independent paths, every limit point lies in $\mathcal C_J$
by \eqref{eq:support}. Conversely each $r\in\mathcal C_J$ can be
dominated up to $o(1)$ coordinatewise by a vector in
$\mathcal A_{m,T}$. Indeed, otherwise project $r$ onto the closed convex
set $\mathcal A_{m,T}-[0,\infty)^J$. Along a subsequence the projection
distance is bounded below. The unit vector from projection to $r$
is nonnegative because decreasing any coordinate remains feasible.
The projection inequality, obtained by differentiating squared
distance along line segments, separates $r$ with that margin. Take
a convergent subsequence of unit vectors. Uniform boundedness of
$\mathcal A_{m,T}$ and \eqref{eq:support} contradict the defining
inequality of $\mathcal C_J$ for the limiting direction. The same
argument shows that the upper endpoint in each nonnegative direction
is attained in $\mathcal C_J$, also directly by taking limits of
near-maximizers.

For fixed $J$ the counts in the bins $(t_{j-1},t_j]$, $t_0=0$, have
the stated independent Poisson limit along any convergent subsequence
of average vectors. For each path the sum of its bin probabilities
is $u=O_J(1/m)$. Independent Poisson counts with those bin means have
empty probability $e^{-u}$, each singleton probability equal to its bin
mean times $e^{-u}$, and probability $O(u^2)$ of two or more. Thus
the total probability error summed across paths is $O_J(1/m)$, by
telescoping products. The limiting crossing probability is continuous
and nondecreasing in each cumulative mean, by evaluating a common
rate-one Poisson process at those means. This proves the fixed-$J$
maximum in \eqref{eq:poisson}, using independent identically randomized
policies for the lower bound. These maxima increase with $J$ by
their interpretation. The bound with $\rho'<1$ in
Appendix~\ref{app:uniform} applies here to all ranks and gives
uniformly vanishing error from discarding $j>J$. This proves the formula.

For the strict lower bound choose a maximizer in $\mathcal C_2$
in direction $(1,t)$. By \eqref{eq:incompat} and $r_1\le\lambda$,
as $t\downarrow0$ a limit point has $r_1=\lambda$ and
$r_2\ge\lambda+\lambda\epsilon_B/C$. The event $N_1=0,N_2\ge2$
adds positive probability to the first crossing.

For the strict upper bound use any $J\ge2$ and write $K$ for the
largest rank $j\le J$ at which $1+\sum_{i\le j}N_i\ge j$.
Then
\begin{equation}
 P_r\left(\exists j\le J:\sum_{i\le j}N_i\ge j\right)
            =\E_r\!\left[\frac{r_K}{1+\sum_{i\le K}N_i}\right]
            \le\E_r[r_K/K].
 \label{eq:poissonloo}
\end{equation}
Indeed on a crossing, give each point through the largest crossing
rank the reciprocal of the \emph{number} of points through that rank.
For ranks below $J$ this number equals the rank, but at $J$ it can
be larger. Thus the rank denominator gives an upper bound when the
list is truncated. To state the argument exactly, for a point added in
bin $i$, it is included precisely when $i\le K$, and the number then
included is $1+\sum_{j\le K}N_j$. Summing over added points uses
$\E[N_i h(N)]=(r_i-r_{i-1})\E[h(N+e_i)]$ by shifting the Poisson
series. This proves both assertions in \eqref{eq:poissonloo}.

For clarity, the rank bound is at most $\lambda$. It has uniform
slack. Choose an integer $J_0\ge3$ large and consider $J\ge J_0$.
Conditional on no points up through $J_0$, or precisely one point
in bin one and no others through $J_0$, the counts in later bins
are unchanged. The chance of any later crossing with the added
point is at most $1/2$ for sufficiently large $J_0$, by summing
the exponential bounds for a Poisson variable of mean at most
$\lambda j$ reaching $j-2$. Explicitly, tilt by a small $\theta>0$
with $\lambda(e^\theta-1)<\theta$ to obtain a convergent geometric
tail. Hence
\[
      P_r(K=1)\ge e^{-\lambda J_0}/2,\qquad
      P_r(K=2)\ge r_1 e^{-\lambda J_0}/2 .
\]
Approaching $\lambda$ in \eqref{eq:poissonloo} would first force
$r_1\to\lambda>0$ and then $r_2\to2\lambda$. This contradicts the
constraint for direction $(1,1)$ by \eqref{eq:incompat}.
\end{proof}

\secpage{Verifying a fixed intervention date}\label{app:fixed}
\subsection{The original midpoint enclosure}\label{app:mid}
\hd{Enclosing the integral.}
Take $3\le u\le6$, $7/10\le h\le14/10$ with cell widths $1/40$ and
$1/100$, respectively. The omitted probability in $U\ge3$ is less than
$10^{-9}$, checked by beta integrals. The integral of the second term
over the rectangle lies between zero and
\[
     2T_n(3)T_n\!\left(x\sqrt{1+(0.7/r)^2}+3(0.7/r)\right).
\]
The conditional sum of both terms on the omitted set is at most one.

For each cell, evaluate the first term $F(u,h)$ at the two conditional
means and multiply by the cell probability. All masses and means are
beta integrals. In detail, with $C_n=f_n(0)$,
\[
 \E[U\ind\{U\ge u\}]=\frac{2C_n n}{n-1}
                         (1-u^2/n)^{(n-1)/2}.
\]
The first moment of $h$ below a cutoff $a$ equals the regularized beta
integral at $a^2/(1+a^2)$ with parameters $(150+1/2,150-1/2)$, times
$\Gamma(150+1/2)\Gamma(150-1/2)/\Gamma(150)^2$.
These formulas follow by a single integration and by multiplying the beta
density by the square root of the odds, respectively.

For $n=300$, $C_n<2/5$ and $\sup |f'_n|<1/4$, the latter evaluated at
$w^2=n/(n-4)$ by differentiation. Put $L=x\sqrt{1+(h/r)^2}-hu/r$.
The chain rule gives
\[
  |F_{uu}|\le(h/r)^2/4,\qquad
  |F_{hh}|\le (L_h)^2/4+(2/5)L_{hh}.
\]
Here $L_h$ increases in $h$ and decreases in $u$, while $L_{hh}$
decreases in $h$. Endpoint bounds suffice. Apply Taylor's formula about
the conditional mean in each variable in turn. Independence on a
rectangular cell and the bound $\Var(Y)\le (\text{width})^2/4$ for a
bounded variable give conditional absolute error at most
\[
     \left\{\sup|F_{uu}|/40^2+\sup|F_{hh}|/100^2\right\}/8 .
\]
The variance bound follows by measuring squared distance from the midpoint.

The accompanying \texttt{certify\_volatility.py} implements exactly these
bounds using Arb \cite{Arb}. It brackets each cutoff by 115 bisections
from $[3,5]$ with strict endpoint tests. Unresolved inequalities cause
failure. It checks the probability outside the rectangle, the derivative
bounds, every cell mass and mean, and both final enclosures. Negative
controls include the no-switch calculation and a claim of twice the
target level. The reproducible calculation completes the proof.
\hfill$\square$

\subpage{Remainders for the full grid}\label{app:grid}
We describe the second enclosure in \texttt{certify\_volatility.py}.
This calculation uses the original null probabilities, including the
mass of paths that never change scale. Put $N=600-n$, $C_s=f_s(0)$
and $a=1/r$. The length ratio $h$ has density
\[
  g(h)=\frac{2h^{n-1}}{\mathrm B(n/2,N/2)(1+h^2)^{300}},
   \qquad h>0 ,
\]
by the beta change of variable. For $x=x(p)$ with $2T_{600}(x)=p$,
the aligned integrand in $J(r)$ is
\[
  2 f_n(u)g(h)T_N(L),\qquad
  L=x\sqrt{1+t^2}-tu,\qquad t=ah.
\]
The first calculation chooses the policy. The second calculates
$F(jq/500)$ at the first 14 ranks for each selected policy and the
original midpoint. The same second calculation applies to the smaller
probabilities in the fitted-rule proof.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Calculation & $u$ range & $h/\sqrt{n/N}$ range & Error budget per integral\\
\midrule
Grid selection & $[k,6.7]$ & $[.62,1.45]$ & $10^{-14}$\\
Reported values & $[k,7.6]$ & $[.60,1.55]$ & $10^{-17}$\\
\bottomrule
\end{tabular}
\end{center}
On the grid, split the $u$ interval at all larger candidate cutoffs and
accumulate the integrals from the right. Write $u_*$ for the upper
endpoint and $I$ for the retained interval of $h$. A bound on the omitted
mass for either sign together is
\[
           2T_n(u_*)+2T_n(k)\Pr(h\notin I).
\]
For the opposite sign within the rectangle partition $I$ into 64 equal
subintervals. On one of mass $w$ starting at $l$, set
$z=x\sqrt{1+(al)^2}+alk$. Its contribution is at most
$2T_n(k)wD_N\phi(z)/z$, where
\[
            D_s=\max_y f_s(y)/\phi(y)=f_s(\sqrt3)/\phi(\sqrt3).
\]
The maximum follows by logarithmic differentiation. The integral
bound uses the normal tail inequality $\bar\Phi(z)\le\phi(z)/z$.

\hd{Bounding late BH crossings.}
Condition on $h$. In the cut branch allow all first-block directions.
The normalized projection has norm one in the two signed angular
coordinates. Dominate their joint density by $D_nD_N$ times two
independent normal densities. Including the unaltered branch gives
$F(p)\le p+2D_nD_N\bar\Phi(x(p))$. For $x>\sqrt3$ the density ratio
$\phi(x)/f_T(x)$ increases, hence so does $\bar\Phi(x)/T_T(x)$ by
tail integration, including the normal mass beyond the support.
The script checks $x(.05)>\sqrt3$ and uses the resulting bound on
$F(p)/p$ at $p=15q/500$ for all higher ranks in the subset sum.
At $p=.05/500$ the same elementary envelope, inserted into $L(.05)$,
already gives less than 10\% for every split on our grid, without
invoking the sharper general comparison in Section~\ref{sec:bhfinite}.

\subpage{Analytic error bounds for the two integrations}
For a real interval of length $w$ use the ellipse obtained by mapping
$(z+z^{-1})/2$, $|z|=\rho>1$, from the scale of $[-1,1]$ to that
interval. If the integrand is analytic on and inside it and bounded by
$M$, the $s$-node Gauss--Legendre error is at most
\begin{equation}
             4w M\rho^{-2s}/(1-\rho^{-1}).
    \label{eq:analyticgauss}
\end{equation}
Indeed Laurent expansion after the substitution pairs the coefficients
of orders $\pm j$. Cauchy's formula bounds each by $M\rho^{-j}$.
Each pair is a polynomial of degree $j$ on the real interval, by the
cosine recurrence. The rule integrates through degree $2s-1$ exactly,
has positive weights of total mass $w$, and so charges at most twice
$w$ times the remaining uniform error. For completeness, orthogonality
against lower degrees forces the degree-$s$ Legendre polynomial to have
$s$ interior sign changes (otherwise multiply by the product of its
sign-change factors). Divide by this polynomial and integrate the
interpolated remainder at its roots. This proves exactness, and applying
it to the squares of the cardinal polynomials proves positivity.

\hd{Complex arguments.}
For $z=y+iv$, $y^2<j$ and $y^2+2v^2<2j$ give
$|1-z^2/j|^2\le(1+v^2/j)^2$ by expansion. Use the analytic branch in
$|\Re z|<\sqrt j$. Thus $|f_j(z)|\le C_j e^{v^2/2}$ and
$|T_j(z)|\le1+|v|C_j e^{v^2/2}$ by integration from $y$ vertically.
For the $u$ ellipse take $\rho=16$ on the short grid pieces and $9/5$
otherwise. Keep $h$ real. If $|\Im u|\le v$, then $|\Im L|\le t v$.

For the $h$ ellipse take $\rho=8/5$ and keep $u$ real. Write $l_0>0$
for the leftmost real part and $v_0$ for the imaginary semiaxis. Then
\[
 |g(h)|\le
 g\left(\sqrt{(n-1)/(N+1)}\right)
 \left(1-\frac{4v_0^2}{(1+l_0^2)^2}\right)^{-150}
\]
by maximizing $g(|h|)$ and expanding $|1+h^2|^2$.
Here $|\Im t|<1$, so $\Re t\le\Re\sqrt{1+t^2}\le\sqrt{1+(\Re t)^2}$.
The imaginary part of the square root is
$(\Re t)(\Im t)/\Re\sqrt{1+t^2}$. Thus $|\Im L|\le av_0\max(x,u)$.
For either ellipse let $0\le\Re t\le t_*$ and
$u_-\le\Re u\le u_+$. The real part of $L$ lies in
\[
 [t_*\min(0,x-u_+),\quad x+t_*\max(0,x-u_-)].
\]
The code checks the domain inequalities for both ellipses. It applies
\eqref{eq:analyticgauss} first to the $u$ integral with the factor
$2f_n$, then to the $h$ integral with $g$. The first error is integrated
against mass at most one. The second is summed with positive discrete
$2f_n$ weights whose total is checked below one on each piece.

\subpage{Ball arithmetic and the endpoint checks}
For speed the inner survival function at real quadrature nodes uses
the integrated binomial series
\[
 T_N(y)=\tfrac12-C_N y\sum_{i=0}^{\infty}
     \frac{(-1)^i}{2i+1}\binom{(N-3)/2}{i}(y^2/N)^i .
\]
On $|y|\le8.1$ keep terms $0$ to $119$. Write $a=(N-3)/2$.
The absolute ratio of successive terms from the first omitted index
is bounded above by
\[
     (8.1)^2\max\{1,a/121\}/N<1 .
\]
This follows from $|a-i|/(i+1)\le\max\{1,a/(i+1)\}$.
The first omitted absolute term at $8.1$, including the prefactor,
divided by one minus this ratio bounds the remainder. The code checks
it is below $10^{-24}$. For $y>8$ one can instead use $[0,T_N(8)]$,
with reflection for negative arguments. The slack between 8 and 8.1
allows for a ball straddling the comparison.

\hd{What is verified.}
All probability endpoints, nodes, weights, beta integrals and error
charges are computed from integers with Arb balls \cite{Arb}. The grid
and rank cutoffs use 115 bisections from $[3,5]$. Each sign comparison
must resolve and the two ends are tested again. The fitted comparison
uses its own bracket stated in Section~\ref{sec:lines}.
A higher precision replay reduces each analytic error budget by a factor
of a thousand. No printed precision is inferred from agreement between
two calculations.

For each policy the program verifies the ordering of the first 14
marginal probabilities. It checks the first-rank result against
Bonferroni and the first two ranks against the disjoint event of at least
two observations in bin two and none in bin one, added to the first hit.
As a negative control, setting $F_j=jq/m$ gives an enclosure containing
the exact BH probability $q$ by Theorem~\ref{thm:ind}'s forced-rank
calculation. An assertion of strict inflation must fail.

The displayed lower and upper endpoints of Table~\ref{tab:ladder} are
consecutive multiples of $10^{-4}$ percentage points. Both are tested
against the full ball, including the remaining BH crossing bound.
The same code requires strict separation in the finite search.
Neither simulation nor an assumption about favorable rounding enters
these comparisons.

\secpage{Certifying the flexible date}\label{app:review}
This appendix proves the numerical inequalities used in
\eqref{eq:uncut}--\eqref{eq:pay}. The script
\texttt{certify\_review.py} carries lower bounds on the density of
paths still eligible to change scale. The crucial point is that a
positive integration rule can propagate these bounds without
differentiating an approximate density.

\subsection{The uncut transition}
Keep $d=24$, set $\ell=(d-3)/2$ and let $C_s=f_s(0)$.
For the transition from $n$ to $n+d$, given $Y_n=u$, write $t=\sqrt a$
in \eqref{eq:uncut}. The beta density of $a$ and the scaled density of
$W$ give
\begin{equation}
 K_n(y\mid u)=\frac{2C_d}{\mathrm B(n/2,d/2)}
    \int_0^1 t^{n-1}\big\{1-t^2-(y-tu)^2/d\big\}_+^\ell\dd t .
 \label{eq:kn}
\end{equation}
The factor $1/\sqrt{1-t^2}$ from scaling $W$ leaves power $\ell$
on $1-t^2$, which cancels the same denominator in $f_d$.

All ordinates used for this integral satisfy $|y|\le4.88<\sqrt d$.
Put
\[
 A=1-y^2/d,\quad g=1+u^2/d,\quad
 t_+=\frac{uy/d+\sqrt{g-y^2/d}}{g},\quad
 H=g t_+^2,\qquad z=H/(A+H).
\]
The quadratic in braces is positive at zero and nonpositive at one.
Its unique positive root is $t_+$. With $t=t_+s$ it becomes
$(1-s)(A+Hs)$. The integral in \eqref{eq:kn} is therefore
\[
 t_+^n(A+H)^\ell\,\mathrm B(n,\ell+1)\,
   \E(1-zX)^\ell,\qquad X\sim{\rm Beta}(\ell+1,n).
\]
For $0\le z\le1$ the binomial expansion has coefficients
$e_j=(-1)^j\binom{\ell}{j}\E X^j$ and
\[
 e_0=1,\qquad e_j=e_{j-1}
     \frac{j-1-\ell}{j}\frac{\ell+j}{n+\ell+j}.
\]
From $j=11$ all coefficients are negative. When $j>\ell$ the
remainder after degree $j-1$ has absolute value at most
$|e_j|j/\ell$. Indeed $\E X^k\le\E X^j$ for $k\ge j$, and the
remaining absolute binomial coefficients sum to
$|\binom{\ell-1}{j-1}|$ by Pascal's identity and telescoping.
The final boundary term tends to zero by the coefficient recurrence.
Subtract this error once it is below $10^{-19}$.

\subpage{Derivative bounds and positive integration}
Let $D_{s,j}$ denote an upper bound on $\sup|f_s^{(j)}|$ on the real
line, including the zero extension. For $\nu=(s-3)/2$ and $j<\nu$,
one may take
\[
 D_{s,j}=\frac{C_s j!}{s^{j/2}}\!
 \sum_{i=\lceil j/2\rceil}^{j}\!
 \binom{\nu}{i}\binom{i}{j-i}2^{2i-j}
 \max_{0\le v\le1} v^{i-j/2}(1-v)^{\nu-i}.
\]
Expand $f_s(w+h)$ in $-2wh/s-h^2/s$ and take the coefficient of
$h^j$, with $v=w^2/s$. The maximum is at
$v=(2i-j)/(2\nu-j)$ with $0^0=1$ here. These derivatives vanish at
the support boundary. All orders through ten exist even for $s=24$.

For $a\sim {\rm Beta}(n/2,d/2)$ use the conditional density in
\eqref{eq:uncut} before integrating $a$. The next display gives bounds
uniform in $u,y$.
\[
 \begin{split}
 M_{n+d,j}:=D_{d,j}\E(1-a)^{-(j+1)/2}
      &\ \ge\ \sup|h_{n+d}^{(j)}|,\\
 L_{n,j}:=D_{d,j}\E\{a^{j/2}(1-a)^{-(j+1)/2}\}
      &\ \ge\ \sup|\partial_u^j K_n(y\mid u)|.
 \end{split}
\]
Use $M_{d,j}=D_{d,j}$. The first bound integrates against a
subprobability. For $N=T-n$ use $P_{n,0}=1$ and
$P_{n,j}=3^jD_{N,j-1}\E H^j$ for $1\le j\le10$ to bound the
derivatives of $G_n$. This follows by differentiating the tail and using
$B\le3$. All moments here are ratios of beta integrals with strictly
positive arguments. In particular these majorants justify each
differentiation under the integral.

\hd{The error charged per integral.}
For $s$ Gauss--Legendre nodes on a panel of length $w$, with
$2s$th derivative bounded by $M$, the error is at most
\[
             \frac{M w^{2s+1}(s!)^4}{(2s+1)((2s)!)^3}.
\]
Indeed interpolate values and first derivatives at the nodes. Repeated
Rolle's theorem bounds the remainder by $M/(2s)!$ times the square of
the monic nodal polynomial. Integrate and use polynomial exactness.
On $[0,1]$ this monic polynomial is $\frac{s!}{(2s)!}$
times the $s$th derivative of $t^s(t-1)^s$, by integration by parts
against lower degrees. Integrating its square by parts $s$ times
reduces to $(s!)^2\mathrm B(s+1,s+1)/(2s)!$.
Rescaling gives the displayed bound.

\subpage{A lower sum that survives every review}
Use $s=5$ and equal panels until the sum of the panel errors is less
than $\epsilon=10^{-10}$. For \eqref{eq:uncut} use the tenth derivative
bound
\[
      2\sum_{j=0}^{10}\binom{10}{j} M_{n,10-j} L_{n,j}.
\]
On the same nodes also cover $M_{n,10}$ for the integral of $h_n$ alone.
For the hit and miss integrals at a cut, replace $2L_{n,j}$ by
$2P_{n,j}$ to cover both signs, including the trivial order-zero
bound. Use $M_{T,10}$ on terminal intervals. These bounds apply the
product rule to the \emph{true} densities and probabilities.

Start with $f_d$. At any next node evaluate the positive rule for
\eqref{eq:uncut} with stored lower bounds on $h_n$ and the enclosed
transition kernel. Take the lower endpoint, subtract $\epsilon$ and
truncate below at zero. This is a lower bound by induction, since each
weight and each true kernel is nonnegative. The introduction of a new
set of nodes does not require interpolation of the stored bounds.
At the final review twice the uncut density integral on $[0,c_{576}]$
bounds the probability of no cut from below, using the same error
subtraction before doubling. This proves the bounds on the chance and
expected count of cuts by complementation and linearity.

\hd{The tail at a hit.}
For $N=T-n$, retain $k$ length-ratio bins with endpoints
\[
 h_j=\sqrt{n/N}\exp\{(10j/k-5)\sqrt{T/(2nN)}\},
                   \quad 0\le j\le k .
\]
Use $k=48$ at the two Bonferroni cutoffs and $16$ elsewhere.
Use beta masses and conditional means as in Appendix~\ref{app:mid},
with parameters $n/2,N/2$ and shifts $+1/2,-1/2$ for the first moment.
On $[l,r]$ let $A(h)=x\sqrt{1+B^2h^2}-Bhu$ and let $L$ be its secant.
By convexity $A\le L$. With $\bar h$ the conditional mean,
\[
  \E[T_N(A(H))\mid l\le H\le r]\ \ge\
        T_N(L(\bar h))-\frac{(A(r)-A(l))^2}{32}.
\]
Indeed the tail decreases, $D_{N,1}<1/4$ is checked, and the variance
of $L(H)$ is bounded by one quarter of its squared range. The code
sums that quadratic cost using the first three weighted moments of
$u$. Multiplying by lower bounds on $h_n$ remains safe even if an
individual lower estimate is negative, since the true integrand is
nonnegative.

For $|y|\le4.51$ use the integrated series of Appendix~\ref{app:fixed}
with its geometric remainder below $10^{-16}$. Beyond $4.5$ use zero
on the right and $1-T_N(4.5)$ on the left as lower bounds.
Write $Q_N$ for this lower estimate, subtracting the series error
on the central interval. For every argument the shortfall is at most
$\tau_N=\max\{T_N(4.5),2\cdot10^{-16}\}$, apart from ball rounding
which is also enclosed.

\subpage{Bounding nonrejection and counting every rank}
By computing a second lower bound on the same surviving paths, we
can bound the missing mass without assigning a conditional distribution
to large overshoots. Use the notation of the preceding page. For
$u\in[c_n,b]$, set
\[
 C(h,u)=x\sqrt{1+B^2h^2}+Bhu,\qquad
 \Delta=\frac{x B^2(r-l)^2}{8(1+B^2 l^2)^{3/2}},\qquad
 E=\frac{(A(r)-A(l))^2}{32}.
\]
The interpolation error gives $0\le L(h)-A(h)\le\Delta$ on $[l,r]$.
Indeed the maximum second derivative occurs at $l$ and the deviation
from the secant is at most this derivative times $(h-l)(r-h)/2$.
The survival function has Lipschitz constant $f_N(0)$. Using also
the other side of the same Taylor bound as on the preceding page gives
\[
 \E[T_N(A(H))\mid l\le H\le r]
 \le Q_N(L(\bar h))+\tau_N+E+f_N(0)\Delta.
\]
The opposite tail is at most $T_N(C(l,c_n))$ by monotonicity. Hence
a lower bound for the conditional probability of missing both tails is
\[
      Q_N(-C(l,c_n))-Q_N(L(\bar h))-\tau_N-E-f_N(0)\Delta .
\]
We used symmetry for the first term. Multiply by the retained bin
masses and the lower density weights as before. For both the rejection
and the nonrejection lower sums discard unretained bins. Exclude
$u>b$ from both. This charges every omitted case to the uncertainty
between the two bounds.

\hd{Terminal mass.}
Split $[0,b]$ at every distinct $x(jq/m)$ for both levels and
$1\le j\le14$. Use the lower rule on each interval for $h_T$.
Sum below a given cutoff for a miss and above it for a hit. For all
terminal and first-hit integrals we subtract $\epsilon$ per integral,
truncate each lower bound at zero, then double by symmetry. Adding
the disjoint contributions gives a lower bound for $F_j$ and,
by subtracting the miss bound from one, an upper bound.

\hd{Rank selection.}
Both sequences of endpoints are increasing, as checked by the script.
The crossing probability through rank 14 increases in each cumulative
probability. Indeed generate each path's bin by comparing one independent
uniform to the successive cumulative probabilities. Raising any such
sequence coordinatewise can only move paths to earlier bins. Apply
Section~\ref{sec:bhfinite} at both endpoint sequences.
For $j>14$ a rejection at the marginal cutoff requires either an
unchanged-path hit at that cutoff or a volatility cut. Thus
$F_j\le jq/m+s_*$, where $s_*<.0045$ is the computed upper bound
on the probability of a cut. Independence and the subset bound give
an additional upper charge
$\sum_{j=15}^{500}\binom{500}{j}(jq/m+s_*)^j<1.2\cdot10^{-5}$,
checked with integers and Arb.

At 288 bits the replay doubles the radial bin counts and takes
$\epsilon=10^{-11}$. Both runs test the uncut spherical convolution.
At $B=1$ all marginal intervals contain their nominal probabilities,
and the two BH intervals contain $q$.

\secpage{The conditional-symmetry ceiling in Figure~\ref{fig:swing}}\label{app:kernel}
We give the comparison test and its proof so that the line in the figure
can be read without a companion paper. Conditional on the panel past,
each null return must be symmetric about zero. This holds in both
experiments. There is no conditioning on future magnitudes.

For a bounded nonnegative payoff $f$ let
$H_f(s,v)=\E f(s+\sqrt v Z)$ for standard normal $Z$.
Start each column at $(S,V,A)=(0,1,0)$. Choose $b\ge0$ finite using
only the panel past and that column's current magnitude, with $b=0$
at zero. For its return $X$ update
\[
 V'=V/(1+b),\qquad S'=S+\operatorname{sign}(X)\sqrt{bV'},
 \qquad A'=A+b^2/2.
\]
Then $e^{-A}H_f(S,V)$ is a nonnegative supermartingale. Indeed the
two signs are equally likely at any positive magnitude, almost surely.
At displacement $y$ the log density ratio for the two equally weighted
new Gaussian kernels relative to the old one, with $w=y\sqrt{b/V'}$,
is
\[
    \tfrac12[\log(1+b)-b]+\log\cosh w-w^2/[2(1+b)] .
\]
Set $u=\tanh w$, $t=u^2$. The identity
$\log\cosh w=wu-\int_0^u\operatorname{arctanh}z\dd z$,
the first three terms of the integrated series and maximization of
$wu-w^2/[2(1+b)]$ bound this by
\[
 \tfrac12[\log(1+b)-b]+bt/2-t^2/12-t^3/30 .
\]
For $b\le1/2$, use $\log(1+b)\le b-b^2/2+b^3/3$.
If $t\ge2b$, the last cubic pays for $b^3/6$ and the quadratic is
at most $3b^2/4$. If $t\le2b$, the quadratic is at most $2b^2/3$.
Both give $b^2/2$. For $b\ge1/2$ the quadratic is largest at $t=1$,
giving $\log(1+b)/2-1/12\le b^2/2$ by the same cubic bound at
$1/2$ and comparison of derivatives. Integrate against $f$.

Choose $f$ with $\E f(Z)=1$, for example a two-sided tail indicator
divided by its normal probability. A pilot can change the payoff
provided its value at the current state is preserved. Conditional on
the pilot the proof restarts, also separately for two one-sided
payoffs. Thus the terminal values $E_i$ have null means at most one.
For fixed e-BH use Section~\ref{sec:multiple}. Alternatively put
$c_i=qE_i/m$ and release $i$ if one shared independent uniform is below
$\min(1,\sum_j\min(c_i,c_j))$ \cite{BR,BB}. In decreasing order of
$c$, append zero. Successive inclusion probabilities differ by at most
$k(c_k-c_{k+1})$ at rank $k$. Divide by $k$ and sum from rank $i$
to bound label $i$'s expected FDP contribution given the evidence by
$c_i$. Summing over nulls gives $\FDR\le q m_0/m\le q$, with $m_0$
the number of true nulls. This exact ceiling applies for every $B$.

\section*{AI assistance and review status}
\addcontentsline{toc}{section}{AI assistance and review status}
Erdit Hoxha selected and directed the project. OpenAI Codex (GPT-6),
including parallel agents, developed the arguments, manuscript and
verification code, and conducted the computational analyses and internal
checks. Independent human review is pending. The internal audits and
interval certificates do not constitute peer review.

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup
\end{document}